\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\ve}{\varepsilon}
\newcommand{\bL}{\overline L}

\newcommand{\ep}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\id}{\mathbf 1}

\newcommand{\cH}{\mathcal H}

\newcommand{\Bell}{\operatorname{Bell}}

\definecolor{sea}{HTML}{147A78}
\definecolor{clay}{HTML}{B64927}
\hypersetup{pdftitle={Radial series and the logarithmic stress partner in critical percolation},pdfauthor={Yan Ru Pei},pdfkeywords={percolation, logarithmic conformal field theory, annuli, Virasoro algebra, Riemann surfaces}}
\title{\bfseries Radial series and the logarithmic \\stress partner in critical percolation}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25773157}{\nolinkurl{https://doi.org/10.5281/zenodo.25773157}}}
\date{December 2026\releaseDOI}
\begin{document}
\maketitle
\begin{abstract}
In critical triangular site percolation we determine the logarithmic term at radial order two and spin two across a separating circle. When the marked clusters on each side are required to stay distinct from those on the other side, the coefficient factors through the two stress variations, with constant $2/5$. This gives the bulk coupling $b=-5$ on the full private coefficient space, with arbitrary genus on both sides. The proof uses a four-switch boundary equation at the percolation parameter. We also show that the radial orders on finite sewing graphs are rational, bound the logarithmic degrees, and estimate the error from a sharp truncation during degeneration. We prove absolute convergence with a bounded number of switches and give a count-dependent bound for distinct connections across the annulus.
\end{abstract}

\section{A logarithm in a connection probability}

On a long cylinder the first angular dependence of a measurement
can be much smaller than the measurement itself. Even after one
takes a Fourier coefficient, the answer need not be a sum of pure
exponentials in the cylinder length. We compute the coefficient
multiplying the length at spin two and radial order two. In a
plumbing coordinate $q$ this is the term
$q^2\log(1/|q|)$. The calculation will use two ingredients. A
local equation with four switches fixes the numerical constant.
A separate comparison identifies what multiplies this constant
when the surfaces attached to the cylinder have handles.

\subsection{Marks on the two pieces}

We use the intrinsic densities of \cite[Section~1 and Appendix~A]{Surface}.
Sites on triangular meshes are open independently with probability
$1/2$. For an exact partition all marked sites must be open and
two of them must be connected precisely when they belong to the
same block. There are at least two marks per block. Divide the
probability once per mark by the plane one-arm probability
$\pi_\delta(1)$ at mesh $\delta$. For a mark with prescribed
coordinate $z$ in a flat mesh chart $w$ include the frame factor
$|dw/dz|^{5/48}$. The empty density is one. Always take the mesh
limit with the geometry fixed, before allowing a surface to
degenerate.

Let $X,Y$ specify two closed Riemann surfaces, marked as above,
with disjointness of the clusters prescribed across the two lists.
We call this the private sector. Each surface has a parametrized
unit disk extending a little farther, clear of all the marks.
Include positive collar lengths on the two sides, with corresponding
scales $\alpha,\beta$ in $(0,1)$. Using the two disk coordinates,
sew by
\[
 zz'=\alpha\beta q,\qquad q=\exp(-T+\ii\theta).
\]
The resulting density $F_{X,Y}$ has coefficients for the terms
$\exp(-\lambda T+\ii s\theta)T^j$, with nonnegative real
$\lambda$, integral $s$ and nonnegative integral $j$
\cite{Surface,Sewing}.

Use the symmetric bilinear pairing $B$ of
\cite[Section~5]{Hidden} on the finite radial grades and denote by
$[X]_{\lambda,s}$ the projection of the piece with its collar.
Let $\Omega$ denote the vacuum and $\tau=L_{-2}\Omega$. The
functional $J(X)=B(\tau,[X]_{2,2})$ measures a variation of
the capped surface. Our main identity is
\begin{equation}\label{intro:factor}
 [q^2 T] F_{X,Y}=\frac25 J(X)J(Y),\qquad
 [q^2 T^j] F_{X,Y}=0\quad(j>1).
\end{equation}
We use the displayed monomials as coefficient labels. The opposite
spin follows by reflection. In particular, if $2I+N$ is the
radial generator on the private grade $(2,2)$, then
\[
 -Nv=\tfrac25 B(\tau,v)\tau .
\]
This fixes the nilpotent on the entire grade. It leaves room for
additional eigenvectors. The normalization of the logarithmic
partner $t_{\rm log}$ is
\[
 (L_0-2)t_{\rm log}=\overline L_0t_{\rm log}=\tau,\qquad
 L_2t_{\rm log}=-5\Omega .
\]
Thus $B(\tau,t_{\rm log})=-5$. Section~\ref{sec:partner} constructs
the partner from a private pair of marks. The assertion concerns
a finite-dimensional coefficient state. Identifying it with an
independently regularized microscopic observable would require an
additional comparison.

The value $-5$ was predicted for the bulk in \cite{V}. Compare
also the logarithm in \cite[Section~2 and Appendix~B]{HeSaleur},
where $\log|q|^2=-2T$ in our depth variable.
Gandolfi \cite[Lemma~10.4 and Proposition~10.5]{Gand} obtains
this coupling for triangular sites in the plane. For the
square-bond problem under separate inputs see
\cite[Theorem~1.1]{Perc} and \cite[Proposition~12.1]{Sphere}.
Here we compute the bilinear coefficient on arbitrary compact
sides by a boundary calculation in the triangular site model.
We use only the indicated analytic arguments of \cite{Sphere}.

\subsection{The annulus experiment}

We use the full terminal law of \cite[Sections~2--4]{Sewing}.
On a round cylinder of circumference $2\pi$ and height $M>0$
specify $n$ switches on one rim and $m$ on the other, each list of
even size. Set $N=n+m$. Consecutive intervals have alternating
colors. A rim without switches has one prescribed color. The
incident faces are fair. Each open interval wires its incident
open faces to a terminal.
 Write $F(M,x)$ for the expectation of
a test of absolute value at most one on the resulting partition
of the open terminals. Here $x$ lists angles increasing in the
same horizontal direction on both rims. Arbitrary prescribed
identifications can be made after the experiment. An isolated
collision deletes the two switches. A vanishing open interval is
isolated, and a vanishing closed interval joins the adjacent
open intervals. In the last pair the other color fills the rim.
These reductions usually supply nonzero data for the problem
at the next count.

We also use the capped geometry of \cite[Sections~2 and 6]{Sewing}.
The two simply connected ends in disk coordinates contain disks
of radii $u_i$ and lie in disks of radii $R_i$. For a fixed
scale $b>0$ we plumb by $b\exp(-T+\ii\theta)$ with
$b\exp(-T)<u_1u_2$. Throughout the annulus estimates $b$ in this
expression denotes the geometric scale. The round height $M$ and
the maps carrying the terminal positions to the round rims can
all vary with the plumbing. In the round calculation write
$W$ for the sum of the logarithms of same-rim chord distances over
unordered pairs, $h=\exp(-W/3)$ and $U=hF$.

Sections~\ref{sec:round}--\ref{sec:maps} give an ordinary,
absolutely convergent expansion at bounded $N$. The estimates
allow arbitrarily small gaps between switches. To extract
\eqref{intro:factor} after averaging over unbounded counts we
use the independent uniform estimate of Section~\ref{sec:small}.
Section~\ref{sec:resonance} differentiates a family of auxiliary
differential equations to compute the resonance. All probability
laws used in the argument remain at the percolation parameter.

\subsection{Restrictions on the series}

For exact marked partitions on any finite sewing graph,
Section~\ref{sec:arithmetic} gives rational radial orders. In each
variable the denominator of $\lambda$ is $O(1+\lambda)$, the spin
satisfies $|s|\le\lambda+1/12$ and the logarithmic degree is
$O(\sqrt{1+\lambda})$. The restrictions pass to the coefficients
of the full measurement because an individual coefficient can be
tested using one fixed smooth cutoff.

Sections~\ref{sec:vertical} and \ref{sec:through} improve the
control at large imaginary lengths and give absolute bounds for
tests that vanish after every single deletion. One can take, for
example, a prescribed bijection of all $r\ge2$ open runs on each rim across
the annulus, with no further identifications.
Finally, for $0<p<1/6$, a sharp cutoff at
$\lfloor\exp(pT)\rfloor$ in the actual graph expansion has error
$O(\exp(-c\exp(pT)))$ as $T\to\infty$. The estimate also holds
in trace norm in the reconstruction of \cite[Section~3]{Hidden}.
Section~\ref{sec:sharpness} gives the proof and an abstract
obstruction to deducing convergence at fixed depth from a subset
of these estimates. Ordinary convergence for the unrestricted
physical law at fixed depth remains undecided by our results.
\section{The round annulus with an independent logarithm}\label{sec:round}

The angular evolution on a round annulus couples different numbers of
switches at collisions. Even at a fixed count its regular drift can
produce repeated radial exponents. A repeated exponent gives a power of
the modulus $M$ in the expansion. We will allow this factor to have its
own complex argument $Z$. The main estimate controls how often a sequence
of angular modes can return to a prescribed radial exponent.

Fix an integer $K\ge 0$. Take the terminal expectation $F(M,x)$ for
critical triangular site percolation with even counts $n,m$,
$N=n+m\le K$, and any test of norm at most one, including any fixed
exterior joins. We include the reduced tests after all successive losses
of adjacent pairs. On a rim with $k>0$ switches we use the chamber
$x_1<\dots<x_k<x_1+2\pi$ modulo simultaneous translation by $2\pi$.
Both lists increase in the real coordinate of the cylinder. Write
$i\sim j$ for membership in the same list and put
\[
 d(x,y)=|\ep^{\ii x}-\ep^{\ii y}|,\qquad
 W=\sum_{\substack{i<j\\i\sim j}}\log d(x_i,x_j),\qquad
 h=\ep^{-W/3},\qquad \dd\nu=\ep^{4W/3}\dd^N x.
\]
We work in $\cH=L^2(\nu)$ on the product of the chambers. An empty
rim gives a point of unit mass. The real solution $U=hF$ belongs to
$\cH$ since $h^2\dd\nu=\ep^{2W/3}\dd^N x$.

\begin{theorem}[Expansion on the round annulus]\label{round:lift}
For an integer $L=L(K)$ divisible by $48$ the real solution has a
unique holomorphic $\cH$-valued lift to $|\xi|<1$, $Z\in\C$ with
the following properties. Its series and diagonal values are
\begin{equation}\label{round:series}
 U(\xi,Z)=\sum_{\lambda\in L^{-1}\Z_{\ge0}}
            \xi^{L\lambda}P_\lambda(Z),\qquad
 U(\ep^{-M/L},M)=hF(M,\cdot)\quad(M>0).
\end{equation}
Each $P_\lambda$ is a polynomial of degree at most
$\lfloor\lambda\rfloor+\lfloor K/2\rfloor$. It has finite Fourier
support under independent rotations of the two lists and is invariant
under common rotation. For $0<r<1$ and every $\ve>0$,
\begin{equation}\label{round:growth}
 \sup_{|\xi|\le r}\|U(\xi,Z)\|_2
       \le C_{K,r,\ve}\ep^{\ve|Z|}.
\end{equation}
The series converges normally on compact sets, also with any fixed
derivatives in $\xi,Z$. In the weak angular equations one can compare
coefficients with $q=\ep^{-M}$ replaced by $\xi^L$ and $\partial_M$
replaced by
\begin{equation}\label{round:derivative}
 D=-\frac{\xi}{L}\partial_\xi+\partial_Z .
\end{equation}
\end{theorem}

The bounds are in the angular norm over the entire chamber. We first
prove the theorem in this norm and later treat evaluation at particular
angles. We write $F(\xi,Z)=h^{-1}U(\xi,Z)$ for the corresponding lift.

\subsection{The last crossing and the angular equations}

For $N=0$ there is a choice of partition only when both rims are open.
If $A_0,A_1$ are the values for separate and joined wires, then
$F=A_0+(A_1-A_0)p(M)$ by \cite[Lemma~4.5]{Sewing}. Joining the wires
amounts to a free crossing, since one can keep the part of the path
between its last visit to the first wire and its first subsequent visit
to the second. For $\alpha=M/(2\pi)$, Sun, Xu and Zhuang
\cite[Theorem~1.1, (1.2)--(1.3)]{SXZ} give
\begin{align}
 p(M)&=\sqrt{\frac32}\,
      \frac{\eta(6\ii\alpha)\eta(3\ii\alpha/2)}
           {\eta(2\ii\alpha)\eta(3\ii\alpha)}
      =\sqrt{\frac32}\,\ep^{-5M/48}\mathcal A(\ep^{-M/2}),
       \label{round:free}\\
 \mathcal A(w)&=\prod_{j\ge1}
   \frac{(1-w^{12j})(1-w^{3j})}{(1-w^{4j})(1-w^{6j})}.
       \notag
\end{align}
Indeed the leading eta powers give $(6+3/2-2-3)/24=5/48$.
Both the numerator and reciprocal denominator products converge
normally for $|w|<1$. Thus the crossing lifts to
$\sqrt{3/2}\,\xi^{5L/48}\mathcal A(\xi^{L/2})$, independent of $Z$.
The possible initial orders at zero count are $0$ and $5/48+j/2$
for $j\in\Z_{\ge0}$.

For $N>0$ we recall the real equations from
\cite[Propositions~4.1 and 4.4, \S5.1]{Sewing}. With $q=\ep^{-M}$ put
\begin{align}
 K_{ij}(M,z)&=\id_{\{i\sim j\}}\cot(z/2)+K^0_{ij}(M,z),\notag\\
 K^0_{ij}(M,z)&=4\sum_{l\ge1}\frac{\sin(lz)}{1-q^{2l}}
       \begin{cases}
         q^{2l}& i\sim j,\\
         q^l & i\not\sim j .
       \end{cases}\label{round:kernels}
\end{align}
The same-rim kernel has Zhan's normalization
\cite[\S1.2, (1.1)]{ZhanAnn}. For four-interface transmission see
\cite[Proposition~4.1]{OAVoronoi}, and for the averaged equation
for cyclic matching characters see Gandolfi
\cite[proof of Lemma~12.3]{Gand}. In the interior each switch
$i$ gives
\begin{equation}\label{round:individual}
 \partial_M F=3\partial_i^2 F+
       \sum_{j\ne i}K_{ij}(M,x_j-x_i)\partial_j F .
\end{equation}
On averaging, the same-rim cotangents give $2\nabla W/N$ as the
singular part of the drift. Write $b$ locally for the regular
drift and set
\begin{align}
 a&=\frac3N,\qquad \beta=\frac43,\qquad
 A=\frac{n(n^2-1)+m(m^2-1)}{12N},\notag\\
 H&=-a(\Delta+\beta\nabla W\cdot\nabla)+A,\qquad
 b_j=\frac1N\sum_{i\ne j} K^0_{ij}(M,x_j-x_i),\label{round:H}\\
 B_b&=b\cdot\nabla+\tfrac13 b\cdot\nabla W,\qquad
 B_b^*=-b\cdot\nabla-(\operatorname{div}b+b\cdot\nabla W).\notag
\end{align}
The star denotes bilinear transpose in the indicated measures. We
use the positive self-adjoint spectral realization of $H$ described
below. For a single rim of size $k$ write $H_k$ for the operator at
counts $(k,0)$. On the product, $H=(n/N)H_n+(m/N)H_m$ with empty
summands omitted.

After conjugating by $h$, the averaged equation including collisions
reads
\begin{equation}\label{round:loss}
 (\partial_M+H)U=B_bU+\sum_i C_iU_i .
\end{equation}
Here $i$ in the sum denotes a cyclic gap, and $U_i=h_{\rm low}F_i$
uses the test after deletion of its endpoints. A disappearing open
run is isolated before exterior joins. A disappearing closed run joins
its two open neighbors. The last pair leaves the surviving color.
For surviving angles $u$, let $I_i(u)$ be the interval for reinserting
a coincident pair in gap $i$, and write $\iota_i(u,y)$ for the
insertion at $y$ with the prescribed cyclic labels. Then
\begin{equation}\label{round:slot}
 (C_i^*v)(u)=\frac2N\int_{I_i(u)}
       v(\iota_i(u,y))\prod_j d(y,u_j)^2\,\dd y ,
\end{equation}
where $j$ runs over the survivors on that rim. At count two on one
rim there are two such faces, each with the whole circle as interval.
The two reduced tests can differ. The formula also shows that $C_i$
intertwines rotations on each rim, using the trivial action on an
empty rim.

To specify the weak meaning of \eqref{round:loss}, let
$\mathcal G=\operatorname{Dom}H$ have norm $\|Hv\|_2$, and let
$\mathcal G^*$ be its dual relative to $\cH$. On the core, the
one-rim absolute trace bound of \cite[Lemma~5.5]{Sphere} at
$\kappa=6$ controls the norm of $C_i^*|v|$ at $N=k$ by
$\ep^{C_\gamma k}\|H_k^\gamma v\|_2$ for $7/12<\gamma<1$.
The formula has the extra factor $k/N$ in the product space.
Integrate in the other angles and use $H_k\ge(k^2-1)/12$ and
$\|(k/N)H_k v\|_2\le\|Hv\|_2$ to obtain
\[
 \|C_i^*|v|\|_{2,{\rm low}}\le C_K\|Hv\|_2 .
\]
In particular one can insert any bounded multiplier in
\eqref{round:slot} at the cost of its supremum. Likewise
$\|B_b^*v\|_2\le C_{K,r}\|Hv\|_2$ for $|q|\le r<1$, by the energy
identity $a\|\nabla v\|_2^2=\langle v,(H-A)v\rangle$ with the
Hilbert inner product, and by pairing the cotangents in
$b\cdot\nabla W$ with the differences $b_i-b_j$.
This gives \eqref{round:loss} in $\mathcal G^*$ weakly in $M$.
The physical $U$ is continuous in $\cH$ for $M>0$ by interior
continuity and domination by $h$.

\subsection{A bounded potential in place of the regular drift}

Write $G_{ij}(M,z)$ for the even periodic primitive of $K^0_{ij}$
with mean zero. Set
\[
 \phi=\frac16\sum_{i<j}G_{ij}(M,x_j-x_i),\qquad Y=\ep^\phi U.
\]
The two endpoints of each pair contribute opposite derivatives, so
$b=2a\nabla\phi$. By \eqref{round:kernels}, $\phi$ is analytic
in $|q|<1$ in every fixed smooth norm on the real torus. It vanishes
at $q=0$, and each coefficient of $q^k$ has coordinate frequencies
at most $k$ in absolute value.

Conjugating \eqref{round:loss} gives
\begin{align}
 (\partial_M+H)Y&=VY+\sum_i\widetilde C_iY_i,\qquad
       \widetilde C_i=\ep^\phi C_i\ep^{-\phi_{\rm low}},
       \label{round:gauge}\\
 V&=\partial_M\phi-a\bigl(\Delta\phi+
       \nabla\phi\cdot\nabla\phi+\tfrac23\nabla W\cdot\nabla\phi\bigr).
       \notag
\end{align}
Indeed the derivative on $U$ from the Laplacian cancels $b\cdot\nabla U$,
and the coefficient of $\nabla W\cdot\nabla\phi$ becomes
$-a(\beta-2/3)$. The computation applies first to weak tests.
The smooth symmetric multipliers $\ep^{\pm\phi}$ preserve
$\mathcal G$ by the product rule and the gradient bound above.
In the remaining singular term each same-rim cotangent multiplies a
derivative difference vanishing at coincidence. One can approximate
the multipliers in smooth norms by symmetric Fourier polynomials to
pass from the core to the graph. The absolute trace bound gives
analyticity of $\widetilde C_i$ from $\cH_{\rm low}$ to
$\mathcal G^*$ throughout $|q|<1$.

The multiplier $V$ is analytic in the supremum norm and starts in
degree one. Its coefficient of $q^k$ is a symmetric trigonometric
polynomial on each rim with coordinate frequencies bounded by $C_K k$.
For the cotangent term, put $z_j=\ep^{\ii x_j}$ and divide the
antisymmetric derivative difference by $z_i-z_j$. The quotient is a
Laurent polynomial, since on a pair of interchanged monomials this
division just fills the integer interval between their exponents.
Multiplication by $z_i+z_j$ therefore preserves the stated bound.

\subsection{Angular frequencies and multiplication}

On a nonempty rim of size $k$, the cyclic change of first label sends
$(x_1,\ldots,x_k)$ to $(x_2,\ldots,x_k,x_1+2\pi)$. In its character
$\ell$, $0\le\ell<k$, remove the factor
$\ep^{\ii\ell\sum_j x_j/k}$. What remains descends to unordered
points on the circle. The symmetric Laurent polynomials, with the
phase restored, are dense in this character. The spectral core
consists of the finite sums of their products on the two rims.

A frequency label $p$ is weakly decreasing on each rim separately.
On a rim as above its entries belong to $\Z+\ell/k$.
Dominance compares labels in a character at fixed total on each
rim by the partial sums of their decreasing lists. Lower sets are
finite. We use the one-rim differential calculation of
\cite[proof of Lemma~5.2]{Sphere} at $\kappa=6$. In the orbit sums
of monomials the operator $H$ is triangular in dominance, with
diagonal
\begin{equation}\label{round:energy}
 \mu(p)=A+\frac3N|p|^2+
       \frac2N\sum_{\substack{i<j\\i\sim j}}(p_i-p_j).
\end{equation}
Indeed the cotangent times a difference of interchanged powers
gives endpoint terms and internal transfers, each internal transfer
strictly decreasing dominance after sorting. The operator is
symmetric by integration by parts since the weight vanishes on the
faces. Its spectral closure on this core is the one used in
\eqref{round:H}.

We need an orthogonal basis triangular in this \emph{partial} order.
An arbitrary rotation of two eigenvectors of equal energy could mix
incomparable labels, losing control of the partial sums.

\begin{lemma}[Frequency shifts]\label{round:band}
There is an orthonormal eigenbasis indexed by $p$ with eigenvalues
\eqref{round:energy}, each vector supported on its own and lower
orbit sums. In this basis a nonzero matrix entry of multiplication
by the $q^k$ coefficient of $V$ requires
\[
 |p'-p|\le C_K k .
\]
Each row and each column has at most $C_K(1+k)^K$ possible entries.
\end{lemma}

\begin{proof}
We give the orthogonality argument using the first Macdonald
difference operator and its Jack limit
\cite[Ch.~VI, \S\S3, 9--10]{Macdonald}. Work on a single rim of
size $n$ with the phase removed. For $0<r<1$ set $t=r^{2/3}$ and
write $(u;r)_\infty=\prod_{j\ge0}(1-r^ju)$. Use
\begin{align*}
 (\mathcal M_r f)(z)&=\sum_{i=1}^n a_i(z)
       f(z_1,\ldots,r z_i,\ldots,z_n),\qquad
 a_i(z)=\prod_{j\ne i}\frac{t z_i-z_j}{z_i-z_j},\\
 \omega_r(z)&=\prod_{i\ne j}
        \frac{(z_i/z_j;r)_\infty}{(t z_i/z_j;r)_\infty}.
\end{align*}
On symmetric Laurent polynomials the apparent diagonal poles cancel
between interchanged terms. In the region
$|z_1|\gg\cdots\gg|z_n|$, the expansion of each $a_i$ transfers powers
only from earlier to later variables. Thus the operator is triangular,
with diagonal $\sum_i r^{p_i}t^{n-i}$ for integer labels.
For different labels these functions of $r$ differ, since the exponents
$p_i+2(n-i)/3$ are strictly decreasing. We may take $r$ tending to one
outside the countable set of ties.

For clarity, integrate on the unit torus with weight $\omega_r$ and
Haar measure. In term $i$ change the shifted variable to $z_i'=r z_i$.
Dropping the prime, the identity
\[
 \left.(a_i\omega_r)\right|_{z_i\mapsto z_i/r}
       =a_i(z^{-1})\omega_r(z)
\]
follows by canceling the first factors of the products. The second
polynomial in the inner product, written with conjugated coefficients
at inverse variables, now has argument $r/z_i$ in that coordinate.
We move the contour back from radius $r$ to one. The factor
$(z_i-tz_j)/(z_i-z_j)$ cancels the possible pole at $z_i=t z_j$,
the weight cancels the diagonal pole, and the next inner pole has
radius $rt<r$. This proves symmetry. Hence for generic $r$ the
monic triangular eigenpolynomials are mutually orthogonal. The
argument includes Laurent labels, since one can shift all powers
by a common integer.

On the unit torus $\omega_r$ converges in $L^1$ to $\ep^{4W/3}$
for this rim. For an unordered pair with angle difference $x\ne0$
modulo $2\pi$, its log contribution is
\[
 -2\sum_{j\ge1}\cos(jx)\frac{1-t^j}{j(1-r^j)} .
\]
The positive factors decrease to zero, as $(1-t^j)/j$ decreases
and $1-r^j$ increases. They are at most $1/j$, so summation by parts
bounds the tail after $J$ by $C/(J|\sin(x/2)|)$. Taking $r$ to one
at fixed $x$ gives $(4/3)\log|1-\ep^{\ii x}|$. Near $x=0$, take
$J=\lfloor 1/|x|\rfloor$ in the shortest lift. The initial terms
are nonpositive and the tail is bounded. Away from zero the same
tail estimate with $J=1$ suffices. This proves uniform upper
domination for the weights and hence convergence of all finite
Gram matrices.

The monic eigenpolynomial for $p$ subtracts from its orbit sum the
orthogonal projection onto all strictly lower orbit sums. This
projection converges by finiteness and positivity of the limiting
Gram matrix. The resulting triangular polynomials remain mutually
orthogonal. By symmetry and triangularity the differential operator
acts diagonally on them, since its action preserves the strictly
lower space and its orthogonal complement. Restoring the phase
changes the diagonal by a term depending only on the total and the
character. The torus and chamber inner products in each character
differ by a constant factor. Take the normalized products on the
two rims.

Finally, a symmetric multiplier preserves each character. For every
monomial in the product of the vector at $p$ with the indicated
coefficient of $V$, the sum of the largest $j$ powers on either rim
is at most the corresponding sum for $p$ plus $C_K k$. This follows
by taking the maximum over subsets of size $j$. Inverting the
triangular basis change preserves all these upper bounds, separately
at every resulting total. Applying the same argument to the adjoint
gives the reverse bounds for any nonzero entry. Subtract consecutive
partial sums to obtain the coordinate bounds. Counting lattice
points gives the final assertion.
\end{proof}

Two consequences of \eqref{round:energy} will be useful. First, if
$d_{n,m}$ is the least common multiple of the nonempty rim sizes,
we may take $L$ to be the least common multiple of $48$ and all
$12N d_{n,m}^2$ for $0<N\le K$ with even counts. Then all energies,
the zero-count orders and their integer translates lie in
$L^{-1}\Z$. Second, at fixed counts we have
\begin{equation}\label{round:square}
 \mu(p)=a|p+\delta|^2+\text{constant},\qquad
 \delta_j=(k+1-2j)/3
\end{equation}
in the local numbering $1\le j\le k$ of each rim. The linear term
in \eqref{round:energy} is nonnegative, so each bounded energy
interval contains only finitely many labels.

\subsection{Sparse returns to a moving energy window}

Each occurrence of a potential coefficient of order $k$ shifts the
radial exponent by $k$ and changes the frequency label by at most
$C_K k$. The next lemma rules out spending a positive fraction of a
long sequence near resonance at bounded mean cost.

\begin{lemma}\label{round:window}
Fix the positive total count and the two rim sizes. Suppose
$p_0,\ldots,p_l$ are labels and $k_j$ are positive integers with
$|p_j-p_{j-1}|\le C k_j$. For fixed $B,C,D_0>0$, uniformly over
these choices with $\sum_{j=1}^l k_j\le D_0 l$ and over $R\in\R$,
\[
 \frac1l\#\left\{1\le j\le l:
       \left|\mu(p_j)-\sum_{i=1}^j k_i-R\right|\le B\right\}
       \longrightarrow 0\qquad(l\to\infty).
\]
\end{lemma}

\begin{proof}
Suppose along a sequence of paths that the displayed fraction stays
above a fixed positive number. Retain just the indices in the window,
in order. At these indices write $P=p+\delta$ and let $e$ be the
signed error in the window. Between two successive retained indices
let $c$ be the sum of the intervening costs and $v$ the increment in
$P$. The mean of $c$ stays bounded, $c\ge1$, $|v|\le Cc$, $|e|\le B$,
and by \eqref{round:square},
\[
 a(|P+v|^2-|P|^2)=c+e_{\rm next}-e .
\]

Choose a root uniformly among retained indices other than the last.
View the triples $(v_j,c_j,e_j)$ relative to this root as a sequence
on $\Z$, extending by zeros outside the finite list of steps.
Each fixed coordinate is tight by the mean cost bound. Choosing
compact sets with summable error tolerances gives tightness in the
product space. A subsequential limit is stationary under shifts,
since shifting the root by any fixed number changes only a vanishing
fraction of endpoints. Almost surely $c_j\ge1$ for every $j$, and
the increments belong to a fixed discrete lattice.

The positions $P$ may escape to infinity. We recover their projections
from the stationary sequence itself. Set $S_0=0$ and
$S_{j+1}-S_j=v_j$ on $\Z$. The desired initial position solves
\begin{equation}\label{round:projection}
 2P_0\cdot v_j
    =(c_j+e_{j+1}-e_j)/a-|v_j|^2-2S_j\cdot v_j .
\end{equation}
Every finite subsystem is consistent almost surely. Indeed the finite
paths satisfy it except when the chosen indices meet the ends, and
consistency is closed for a fixed matrix of rows. Discreteness of the
increments makes those rows locally constant. Intersect over the
countably many finite subsystems.

There is a unique solution in the span of all $v_j$. Select a basis
of rows by keeping successive independent rows in a fixed enumeration
of $\Z$. There are at most $N$ such rows. Solving on their span gives
a measurable function of the sequence, and finite consistency gives
all remaining equations. The span is unchanged by a shift. By
\eqref{round:projection} and uniqueness, shifting the root one step
takes this solution to $P_0+v_0$. Consequently the finite random
variable $a|P_0|^2-e_0$ has a stationary law and increases by $c_0\ge1$
at each shift. Applying a bounded strictly increasing function and
taking expectations gives a contradiction.
\end{proof}

\subsection{Repeated exponents and the contour expansion}

Fix $s_0>0$ and write $s=M-s_0$. Expand the coefficients of
\eqref{round:gauge} as
\[
 V=\sum_{k\ge1}\ep^{-ks}V_k,\qquad
 \widetilde C_i=\sum_{k\ge0}\ep^{-ks}\widetilde C_{i,k}.
\]
Cauchy's estimate in $q$ on a circle of radius between $\ep^{-s_0}$
and one gives bounds $C\ep^{-ck}$ for $V_k$ on $\cH$ and for
$\widetilde C_{i,k}$ from $\cH_{\rm low}$ to $\mathcal G^*$, with
$c>0$. Constants here may depend on $K,s_0$. The frequency bounds of
Lemma~\ref{round:band} apply unchanged.

First project each positive-count space onto finitely many angular
eigenvectors. Use the actual projected value $Y(s_0)$ as initial
value at that count. At zero count truncate the series
\eqref{round:free} and use one scalar evolution per order $\mu$,
with initial amplitude equal to its coefficient times
$\ep^{-\mu s_0}$. The absolute sum of these amplitudes is bounded
independently of truncation. Iterate variation of constants at the
positive counts. A term follows a chain of $l$ insertions
$E_1,\ldots,E_l$ in time order. Each $E_j$ is a potential $V_{k_j}$
at unchanged count or a face term $\widetilde C_{i,k_j}$ increasing
the count by two. Thus there are at most $\lfloor K/2\rfloor$ face
terms. The starting value can come from the original test or any
of its reductions.

Write $H^{(j)}$ for the free operator at vertex $j$ of this chain,
using the scalar $\mu$ at a zero-count start. Put
\[
 S_j=\sum_{i>j} k_i,\qquad R_j(w)=(H^{(j)}+S_j-w)^{-1},\qquad 0\le j\le l.
\]
For $0<\rho<1/(3L)$ take the circles $|w-\lambda|=\rho$ positively
oriented around $\lambda\in L^{-1}\Z_{\ge0}$. The contribution of the
chain with initial value $y$ is the sum over $\lambda$ of
\begin{equation}\label{round:contour}
 -\frac{\ep^{-\lambda s}}{2\pi\ii}
  \oint_{|w-\lambda|=\rho}
  \ep^{-(w-\lambda)(Z-s_0)}
  R_l(w)E_l\cdots R_1(w)E_1R_0(w)y\,\dd w ,
\end{equation}
evaluated at $Z=M$. To see this, express the ordered insertion times
as partial sums of the $l+1$ successive time intervals. The factor
$\ep^{-k_i s_i}$ at time $s_i$ contributes $k_i$ to the decay rate
on every earlier interval, giving exactly $S_j$. The Laplace transform
of the convolution is therefore the displayed resolvent product at
$w$ equal to minus the transform variable. Partial fractions give
\eqref{round:contour}, including the sign since the resolvent is
$(H^{(j)}+S_j-w)^{-1}$. A pole of order $d+1$ produces a polynomial in
$Z-s_0$ of degree at most $d$. For instance, the convolution of
$\ep^{-\lambda s}$ with itself gives $s\ep^{-\lambda s}$, lifted here
to $(Z-s_0)\ep^{-\lambda s}$.

A pole at vertex $j$ requires $S_j\le\lambda$. After the first such
vertex there can be at most $\lfloor\lambda\rfloor$ potential steps
and at most $\lfloor K/2\rfloor$ face steps. Each resolvent has only
simple poles. This proves the degree bound of
Theorem~\ref{round:lift} for each contribution separately.

\begin{lemma}[Summation at one order]\label{round:sums}
Uniformly in the projections, the sum of the norms of
\eqref{round:contour} over all chains at fixed $\lambda$ is at most
\[
 C_{\rho,K,s_0}(1+\lambda)^{\lfloor K/2\rfloor}
       \ep^{-\lambda\Re s+\rho|Z-s_0|}.
\]
The chains admit summable majorants independent of the projections.
\end{lemma}

\begin{proof}
The initial resolvent has norm at most $1/\rho$. Each face insertion
followed by its resolvent has norm at most
$C_\rho(1+\lambda)\ep^{-ck_j}$. Indeed on the graph dual the required
resolvent norm is $\|R_j(w)H^{(j)}\|$, bounded by
$1+|w|/\rho$ because $S_j\ge0$ and
$\operatorname{dist}(w,\operatorname{spec}(H^{(j)}+S_j))\ge\rho$.

Consider a run of $d$ successive potential factors $R_j(w)V_{k_j}$
between face insertions, or at an end of the chain. For $0<c'<c$
its operator norm is bounded by
\begin{equation}\label{round:run}
 C_1^d\ep^{-c'\sum k_j}
   \max_{\text{allowed paths}}\prod_j
         |\mu(p_j)+S_j-w|^{-1},
\end{equation}
with sums and products restricted to the run. Indeed every entry of
$V_{k_j}$ is bounded by $C\ep^{-ck_j}$. Starting at either end,
Lemma~\ref{round:band} bounds the number of choices per step by
$C_K(1+k_j)^K$. Absorb these factors into the exponential and apply
the row and column sum bound on $\ell^2$.

Reserve half the exponential in \eqref{round:run} to sum the individual
choices of positive $k_j$, at cost at most
$(\sum_{k\ge1}\ep^{-c'k/2})^d$. If $\sum k_j>D_0d$, the remaining
exponential gains $\ep^{-c'D_0d/2}$ and the product is at most
$\rho^{-d}$. Choose $D_0$ large enough that the resulting geometric
series converges.

For $\sum k_j\le D_0d$, the $d$th root of the maximum product tends
uniformly to zero. In fact $S_j$ is a fixed constant minus the
accumulated costs through $j$ in this run. For any $B>1$,
Lemma~\ref{round:window} with $R$ equal to $\Re w$ minus that constant
shows that only $o(d)$ denominators have real part in $[-B,B]$.
For these factors we use $1/\rho$ and for all others $1/B$.
The upper limit of the
$d$th root is at most $1/B$ for every $B$. This sums the lengths
$d$ even after the exponential cost of the choices of $k_j$.

There are at most $1+\lfloor K/2\rfloor$ runs. The face choices at
fixed counts are finite and their $k_j$ sums converge, including
degree zero. Sum the initial amplitudes and integrate over the circle
to obtain the bound.
\end{proof}

\subsection{Recovering the physical law}

For each finite system, iteration of the real integral equation
converges on bounded time intervals by the simplex bound for bounded
matrices. The coefficient expansions of the insertions converge
absolutely there. Lemma~\ref{round:sums} allows regrouping the
result by contours for $s>0$. As the projections increase to the
identity, every fixed product on a contour converges strongly on its
initial vector. In the eigenbasis the projections converge strongly
also in the graph dual, and $R_j$ maps this dual continuously to
$\cH$ at positive count. The uniform majorants thus give convergence
of the regrouped series locally uniformly for $\Re s>0$, $Z\in\C$.

To check the initial condition we compare in time norm, which avoids
any need for contour estimates at $s=0$. On a bounded time interval
let
\[
 (\mathcal T f)(s)=\int_0^s\ep^{-(s-t)H}f(t)\,\dd t .
\]
In the norm $L^2(\dd s)$ with weight $\ep^{-D_0s}$ multiplying the
function, $\mathcal T$ maps $\mathcal G^*$-valued functions to
$\cH$-valued functions with norm at most one. On an eigenspace of
energy $\mu>0$ the scalar convolution acting on $H^{-1}f$ has kernel
$\mu\ep^{-(\mu+D_0)s}$ on $s\ge0$, of mass at most one. Squaring
and summing the scalar bounds proves the assertion. From $\cH$ to
$\cH$ the same argument gives norm at most $1/D_0$ for $D_0>0$.
Choose $D_0$ larger than twice the uniform potential norm. The map
$Y\mapsto\mathcal T(VY)$ is then a contraction with the same bound
in every projection.

The zero-count truncations converge uniformly on the interval.
Induct on the count. The lower terms converge in the weighted time
norm with values in $\mathcal G^*$ by the face bound and strong
projection convergence. Their convolutions therefore converge in the
$\cH$ time norm, as do the free evolutions of the initial data.
Applying the contraction estimate to the difference of the projected
and full integral equations proves convergence of the solutions,
since projecting the potential term of the fixed full solution
converges strongly as well. Testing the physical weak equation
\eqref{round:gauge} on each eigenvector gives this same integral
equation with initial trace $Y(s_0)$ by continuity. The contour
limit on $Z=M$ thus equals the physical solution almost everywhere
in $s>0$, hence everywhere there by continuity.

\begin{proof}[Completion of the proof of Theorem~\ref{round:lift}]
Replace $\ep^{-\lambda s}$ in \eqref{round:contour} by
$\xi^{L\lambda}\ep^{\lambda s_0}$. Lemma~\ref{round:sums} gives
normal convergence for $|\xi|<\ep^{-s_0/L}$ and arbitrary $Z$.
At fixed $\lambda$ the sums remain polynomials of the stated bounded
degree, by locally uniform convergence. Since $\rho$ can be arbitrarily
small without changing any residue, we obtain \eqref{round:growth}
on smaller disks. Multiplication by $\ep^{-\phi}$ at $q=\xi^L$
preserves these bounds and the degree assertion, since it involves
only nonnegative integer shifts in $\lambda$ and no $Z$.

For uniqueness consider a difference vanishing at
$(\xi,Z)=(\ep^{-M/L},M)$ for all sufficiently large real $M$.
On a fixed smaller circle of radius $r$, Cauchy's estimate bounds
the coefficients at index $j=L\lambda$ by
$C_{r,\ve}r^{-j}\ep^{\ve|Z|}$. After multiplication by
$\ep^{jM/L}$, the tail of indices above $j$ on the diagonal is
$O_{r,\ve,j}(\ep^{-(1/L-\ve)M})$. Take $\ve<1/L$.
Starting at $j=0$, each successive polynomial must tend to zero at
positive infinity and so vanish identically. Thus the lifts agree
on overlaps as $s_0$ decreases to zero. This gives the full disk,
and Cauchy's estimates on slightly larger compact sets give the
derivative assertions.

To see finite rotation support, expand the resolvents locally into
their pole and regular parts. Each nonzero residue has at least one
pole projection. At such a vertex the energy is at most $\lambda$,
so only finitely many rotation frequencies occur by
\eqref{round:energy}. The resolvents preserve both rotations.
Each subsequent degree-$k$ insertion shifts frequencies by at most
$C_K k$ on each rim. For the face terms use \eqref{round:slot} and
the Fourier support of the coefficients of both gauge factors.
The remaining total cost is at most $\lambda$. This bounds the
support uniformly over all chains at that order, including those
with repeated poles. Removing the gauge keeps the support finite.
Common rotation invariance follows from that of the real law and
diagonal uniqueness.

Finally \eqref{round:loss} with $\partial_M$ replaced by $D$ is
an identity of lifts in $\mathcal G^*$ by the same uniqueness
argument. Indeed all terms are analytic in the two variables, obey
\eqref{round:growth} on smaller disks by Cauchy's estimates, and
have polynomial coefficients. They agree on the real diagonal by
the chain rule. For \eqref{round:individual} one tests against smooth
functions compactly supported in the interior and moves the angular
derivatives to the tests. The same argument then applies. This proves
the claimed coefficient comparison.
\end{proof}
\section{Welding throughout the plumbing bidisk}\label{sec:lift}

To apply the round expansion of Section~\ref{sec:round} we need to
vary the depth and twist while keeping track of \emph{both} rims.
There are two issues. The round radial variable must stay in its
disk of convergence, and the complex angles on the rims must avoid
the poles of the angular equations. Both follow by doubling the
plumbed annulus. Green's identity on the two copies bounds the
modulus. The period map of the double then separates the rims.

\subsection{The two independent parameters}

We use the normalization of \cite[\S\S2.1--2.3]{Sewing}. Write
$\mathbb D$ for the unit disk and let
\[
 u_i\mathbb D\subseteq\Omega_i\subseteq R_i\mathbb D,\qquad
 0<u_i<R_i,\qquad i=1,2,
\]
where each cap $\Omega_i$ is simply connected. Its chart
$f_i:\Omega_i\to\mathbb D$ has $f_i(0)=0$, $f_i'(0)=c_i>0$,
and inverse $F_i$. The circle in the $w_i=f_i(z_i)$ chart
parametrizes the prime ends. This convention keeps the collar
smooth even for slit domains. Use the original caps for sign $+$
and their complex conjugates for sign $-$. Thus
$f_i^+=f_i$, $f_i^-(z)=\overline{f_i(\overline z)}$, with the
same convention for $\Omega_i^\sigma,F_i^\sigma$.

In copy $\sigma$ use $z_1z_2=t_\sigma$. We allow
\begin{equation}\label{lift:bidisk}
 (t_+,t_-)\in\mathcal B,\qquad
 \mathcal B=\{(t_+,t_-)\in\C^2:\max_\sigma|t_\sigma|<u_1u_2\}.
\end{equation}
The physical pair is $(t,\overline t)$. For nonzero parameters
we use log lifts
\begin{equation}\label{lift:logs}
 t_\pm=b\exp(-T\pm\ii\theta),\qquad b>0.
\end{equation}
Here $T,\theta$ can be complex. To form each annulus choose
$r_i<u_i$ with $r_1r_2>\max_\sigma|t_\sigma|$. Keep the part
$|z_i|>|t_\sigma|/r_j$ of cap $i$, where $j$ is the other
index, and identify the two charts on the overlap $|z_i|<r_i$.
We will extend the chart corrections to the coordinate axes of
$\mathcal B$ without using an annulus there.

\begin{proposition}[Modulus and rims]\label{lift:welding}
There are holomorphic functions $\log C,d_1,d_2$ of the two
parameters in~\eqref{lift:bidisk}. Here $d_i$ are periodic
displacements, analytic in the angle $x$ near the real circle.
With $C=\exp(\log C)$ they satisfy
\begin{equation}\label{lift:bound}
 |C|\le (u_1u_2)^{-1},\qquad
 \log C(0,0)=\log(c_1c_2),\qquad d_i\big|_{(0,0)}=0 .
\end{equation}
Set
\begin{equation}\label{lift:coordinates}
 \begin{aligned}
 M&=T-\log b-\log C,\\
 g_1(x)&=x+d_1(x),\qquad g_2(x)=\theta+x+d_2(x).
 \end{aligned}
\end{equation}
For real $T,\theta$ these give the round modulus and increasing
angular lifts with $w_1=\exp(\ii x)$ and $w_2=\exp(-\ii x)$.
For complex $T,\theta$ as in~\eqref{lift:logs} we have
\[
 \Re M\ge \log\frac{u_1u_2}{b\exp(-\Re T)}>0 .
\]
The two curves $g_1$ and $g_2+\ii M$ are disjoint embeddings
of the real circle, with nowhere vanishing derivatives, in
\begin{equation}\label{lift:torus}
 E_M=\C/\Lambda_M,\qquad
 \Lambda_M=2\pi\Z+2\ii M\Z .
\end{equation}

On each closed smaller bidisk the three holomorphic functions
are uniformly bounded over the caps, with a common strip for the
displacements. They vary continuously with the inverse charts in
the topology of locally uniform convergence, using the uniform
norm on any smaller strip for the displacements.
\end{proposition}

The reflected equations in \cite[\S2.5]{Sewing} give a local
continuation around physical parameters. To cover the entire
bidisk we prove injectivity of the corresponding linear system
at each pair of parameters. The next three subsections prove
Proposition~\ref{lift:welding}.

\subsection{The reflected collar equations}

Put
\[
 h_i^\sigma(z)=\log\frac{f_i^\sigma(z)}{c_i z},
 \qquad h_i^\sigma(0)=0 .
\]
This logarithm exists throughout the cap by univalence and simple
connectivity. For each $i,\sigma$ the unknown $p_i^\sigma$ belongs
to the disk algebra on $|z|\le r_i$ and vanishes at zero.
Use the maximum of the four uniform norms. Define the Laurent
coefficients and the holomorphic corrections by
\begin{equation}\label{lift:system}
 \begin{aligned}
 L_i^\sigma(w)
   &=p_j^\sigma\big(t_\sigma/F_i^\sigma(w)\big)
     =\sum_{k\in\Z} a_{i,k}^\sigma w^k,\\
 B_i&=\tfrac12(a_{i,0}^++a_{i,0}^-),\\
 b_i^\sigma(w)
   &= B_i+\sum_{k\ge1}
       (a_{i,k}^\sigma+a_{i,-k}^{-\sigma})w^k,\\
 p_i^\sigma(z)
   &=\ve h_i^\sigma(z)+b_i^\sigma(f_i^\sigma(z))-B_i .
 \end{aligned}
\end{equation}
We take $\ve=1$ for the chart problem and $\ve=0$ for its
homogeneous equation. The last line is a linear system for $p$
with right hand side $\ve h$. In particular, the coefficient
paired with $a_{i,k}^\sigma$ comes from the opposite copy, so
the system is complex linear in the unknowns.

By Schwarz's lemma,
\[
 |f_i^\sigma(z)|\le |z|/u_i\quad (|z|<u_i),\qquad
 |F_i^\sigma(w)|\ge u_i|w|\quad (|w|<1).
\]
For the second inequality apply the first when
$|F_i^\sigma(w)|<u_i$. Thus the Laurent annulus contains
$|t_\sigma|/(u_i r_j)<|w|<1$. For estimates on a closed bidisk
$\max_\sigma|t_\sigma|\le t_*<r_1r_2$, take
$r_i<r'_i<u_i$ and choose $\rho<1$ greater than all the numbers
$r'_i/u_i$ and $t_* /(u_i r_j)$. The arguments of $p_j^\sigma$
on $|w|=\rho$ stay strictly inside their disks. In particular
\begin{equation}\label{lift:coef}
 |a_{i,k}^\sigma|\le \|p\|\rho^{-k},\qquad
 |a_{i,-k}^\sigma|\le \|p\|\rho^k \qquad(k\ge0).
\end{equation}
Consequently $Kp=(b_i^\sigma\circ f_i^\sigma-B_i)_{i,\sigma}$
is bounded in terms of $\|p\|$ even on the enlarged disks of
radii $r'_i$. Restriction to the original disks makes $K$ compact.
The same contour with its strict margins gives holomorphy of $K$
in operator norm. Indeed all the evaluations of $p$ have uniform
Cauchy bounds on a neighborhood of their arguments, and the
output series converge geometrically on the enlarged disks.
These bounds also give norm continuity in the charts by kernel
convergence, uniformly on the unit ball of inputs.

For a solution, the last line of~\eqref{lift:system} extends
$p_i^\sigma$ to the entire cap, since the series for $b_i^\sigma$
converges on $\mathbb D$ by taking contours approaching the unit
circle. Near that circle the difference has the form
\begin{equation}\label{lift:reflection}
 \begin{aligned}
 D_i^\sigma(w)&= b_i^\sigma(w)-L_i^\sigma(w)\\
 &=B_i-a_{i,0}^\sigma+
   \sum_{k\ge1}\big(a_{i,-k}^{-\sigma}w^k
                   -a_{i,-k}^\sigma w^{-k}\big),\\
 D_i^+(w)&=-D_i^-(1/w).
 \end{aligned}
\end{equation}
In particular the difference continues across the circle to
$\rho<|w|<1/\rho$ by~\eqref{lift:coef}. This is the only
boundary regularity we need.

\subsection{Green's identity on the two copies}

Outside $|z|=r_i$ in cap $i$ consider the real part $V_i^\sigma$
of the local analytic function
\[
 v_i^\sigma(z)=\ve\log(c_i z)+B_i+p_i^\sigma(z)
                              -p_j^\sigma(t_\sigma/z).
\]
The real part is single valued and harmonic. In the outer collar,
\[
 v_i^\sigma(F_i^\sigma(w))
   =\ve\log w +D_i^\sigma(w)\pmod {2\pi\ii}.
\]
Thus at paired boundary points $w$ and $1/w$ the two values of
$V_i^\sigma$ are opposite. The two outward radial derivatives
agree, since inversion reverses the log radius. Green's identity
for the sum $\mathcal E$ of the four Dirichlet integrals therefore
has zero total contribution from the outer circles. We may use the
$w$ charts for those boundary integrals and $z$ for the inner ones
by conformal invariance.

Write $p_i^\sigma(z)=\sum_{k\ge1}p_{i,k}^\sigma z^k$. For a
fixed $k$ on $z=r_i\exp(\ii x)$ let
\[
 P=p_{i,k}^\sigma r_i^k,\qquad
 Q=p_{j,k}^\sigma(t_\sigma/r_i)^k .
\]
The corresponding real mode of the value is
$\Re((P-\overline Q)\exp(\ii kx))$. For the outward derivative
times $r_i$ it is $-k\Re((P+\overline Q)\exp(\ii kx))$,
because the outward normal points towards the center. Their
product integrates to $-\pi k(|P|^2-|Q|^2)$. The mean value
is $\ve\log(c_i r_i)+\Re B_i$ and the mean outward derivative
is $-\ve/r_i$. Summing by orthogonality and exchanging $i,j$
in the $|Q|^2$ terms gives
\begin{equation}\label{lift:green}
 \begin{aligned}
 \mathcal E={}&-\pi\sum_{i,\sigma}\sum_{k\ge1}k|p_{i,k}^\sigma|^2
    \left[r_i^{2k}
           -\left(\frac{|t_\sigma|}{r_j}\right)^{2k}\right]\\
 &-4\pi\ve\big[\log(c_1c_2 r_1 r_2)+\Re(B_1+B_2)\big].
 \end{aligned}
\end{equation}
All the brackets on the first line are strictly positive. For
$\ve=0$, nonnegativity of $\mathcal E$ forces $p=0$.
The Fredholm alternative for the compact operator $K$ now gives
invertibility of $I-K$. Its inverse is holomorphic locally at
every pair of parameters with the chosen strict overlap.
Thus~\eqref{lift:system} has a unique holomorphic solution for
$\ve=1$.

The extensions to the full caps agree for different auxiliary
radii. Indeed, the Laurent coefficients computed for an extended
solution agree on every common outer subannulus, so its restrictions
solve the equations at any other admissible radii. We can therefore
put
\begin{equation}\label{lift:corrections}
 \begin{aligned}
 \log C&=\log(c_1c_2)+B_1+B_2,\\
 d_1(x)&=-\ii D_1^+(\exp(\ii x)),\qquad
 d_2(x)=\ii D_2^+(\exp(-\ii x)).
 \end{aligned}
\end{equation}
Taking $r_i\uparrow u_i$ in the inequality
$\log(r_1r_2)+\Re\log C\le0$ from~\eqref{lift:green}
proves the bound in~\eqref{lift:bound}. At $(0,0)$ both Laurent
expressions vanish in each copy. This gives the indicated values
at the origin.

For uniformity, the normalized inverse charts form a compact
family as in \cite[\S2.4]{Sewing}. In fact they are bounded by
$R_i$, and $u_i\le (F_i^\sigma)'(0)\le R_i$, so a subsequential
limit is univalent. Kernel convergence preserves the protected
disk, gives convergence of the direct charts on compact subsets,
and hence preserves the normalized logarithms there. The outer
bound follows from the maximum principle. With $r_i$ fixed for a
closed smaller bidisk, the operators $I-K$ thus range over a
compact family of invertible operators. Continuity of inversion
bounds the solutions uniformly. Equations~\eqref{lift:coef}
and~\eqref{lift:reflection} give the required compactness on
smaller strips, including any fixed number of derivatives with
strip width to spare. In particular, near zero we have uniformly
\begin{equation}\label{lift:origin}
 |\log C-\log(c_1c_2)|+\|d_1\|+\|d_2\|
       =O(|t_+|+|t_-|)
\end{equation}
in such strip norms.

\subsection{The periods and the order of the two rims}

To finish Proposition~\ref{lift:welding}, take $t_+t_-\ne0$.
For $\ve=1$ the functions $H_i^\sigma=\exp(v_i^\sigma)$
extend up to the overlap of the two cap charts. The defining
expressions and~\eqref{lift:reflection} give
\begin{align}
 H_1^\sigma(z_1)H_2^\sigma(z_2)&=t_\sigma C
      &&(z_1z_2=t_\sigma),\label{lift:inner}\\
 H_i^+(F_i^+(w))H_i^-(F_i^-(1/w))&=1
      &&\text{across rim }i.\label{lift:outer}
\end{align}
In the second line the factors are continued in the collar
coordinates as $w\exp(D_i^+(w))$ and
$w^{-1}\exp(D_i^-(1/w))$. Hence the formula needs no extension of
$F_i^\sigma$ itself across the prime ends.

Glue the two annuli along both rims by $w^+w^-=1$. The collar
charts give a compact Riemann surface, topologically a torus.
Use~\eqref{lift:inner} to continue each $H_1^\sigma$ to the
whole of its annulus. Write the coordinates there as
\[
 Y^+=-\ii\log H_1^+,\qquad Y^-=\ii\log H_1^-
       \pmod{2\pi}.
\]
They agree at the first seam by~\eqref{lift:outer}. At the second
seam~\eqref{lift:inner} gives
\[
 \begin{aligned}
 Y^+&=\theta+\ii M+\ii\log H_2^+,\\
 Y^-&=\theta-\ii M-\ii\log H_2^- .
 \end{aligned}
\]
Their difference is $2\ii M$ modulo $2\pi$ by
\eqref{lift:outer}. The lower bound on $\Re M$ follows
from~\eqref{lift:bound} and ensures that~\eqref{lift:torus}
is a torus. The two coordinates now define a holomorphic map
from the glued surface to $E_M$.

A circuit of the first rim with $w^+=\exp(\ii x)$ contributes
exactly $2\pi$, by the periodicity of $D_1^+(\exp(\ii x))$.
For a second cycle take an arc from the first rim to the second
in the $+$ copy and return in the $-$ copy. The change of lift at
the second seam contributes $2\ii M$, up to orientation, and
winding can add a multiple of $2\pi$. These two cycles meet
once and give a homology basis. The determinant of the induced
map on first homology therefore has absolute value one. This is
the absolute degree for a map between tori, by the cup product
of the dual basis. A nonconstant holomorphic map of degree one is
a biholomorphism, since every fiber has total multiplicity one.
Thus the seam images are embedded, disjoint and regular.

On the first circle $Y^+=x-\ii D_1^+(\exp(\ii x))$.
On the second we take $w^+=\exp(-\ii x)$, giving
\[
 Y^+=\theta+\ii M+x+\ii D_2^+(\exp(-\ii x)).
\]
This gives precisely the pair $g_1,g_2+\ii M$ in the proposition.
We therefore read the second cap list in reverse cyclic order,
carrying all sector colors and labels along, as in
\cite[\S6.2]{Sewing}.

When $t_-=\overline{t_+}$, conjugation with interchange of
the two copies preserves~\eqref{lift:system}. Uniqueness gives
$p_i^-(z)=\overline{p_i^+(\overline z)}$, so $B_i$ are real
and the $D_i^+$ are purely imaginary on the circle by
\eqref{lift:reflection}. The $+$ equations reduce to the
harmonic extensions of \cite[\S2.2]{Sewing}. For real $T,\theta$
the modulus and the lifts therefore agree with the physical
uniformization of \cite[\S2.3]{Sewing}. In particular the two
real angular maps are increasing. This proves the proposition.
For example, if $\Omega_i=s_i\mathbb D$, then $h_i^\sigma=0$
and all the corrections vanish. We recover
$M=T-\log b+\log(s_1s_2)$ and $g_1(x)=x$, $g_2(x)=x+\theta$.

\subsection{Moving the curves at fixed modulus}

For the angular continuation in Section~\ref{sec:maps} we need
a path to the two curves while the round radial variable stays
fixed. A simple way to obtain it is to first vary the plumbing,
then identify every intermediate torus with the final one by
a real linear map.

Use a positive integer $L$ as in Section~\ref{sec:round}. Write
$X=\exp(-T/L)$ on the physical ray and allow an independent
logarithmic variable $Z$, equal to $T$ on that ray. Set
\begin{equation}\label{lift:substitution}
 \begin{aligned}
 t_\pm&=bX^L\exp(\pm\ii\theta),&
 b|X|^L\exp(|\Im\theta|)&<u_1u_2,\\
 \xi&=X\exp((\log b+\log C)/L),&
 Z'&=Z-\log b-\log C .
 \end{aligned}
\end{equation}
Then $|\xi|<1$ by~\eqref{lift:bound}. The pair $(\xi,Z')$
specializes to $(\exp(-M/L),M)$ on the physical ray.

For $0<|\xi|<1$, choose $M$ with $\exp(-M/L)=\xi$.
Call a pair of analytic lifts $g_i(x+2\pi)=g_i(x)+2\pi$
\emph{admissible at $\xi$} if both derivatives are nonzero along
the real circles and $g_1,g_2+\ii M$ give disjoint embeddings
there in $E_M$. The choice of $M$ is immaterial since its
possible changes are in $2\pi\ii L\Z$. At $\xi=0$ require regular
embeddings separately modulo $2\pi$. The endpoint in
\eqref{lift:coordinates} is admissible at the value of $\xi$
in~\eqref{lift:substitution} by Proposition~\ref{lift:welding},
including at $X=0$.

\begin{lemma}[Path at fixed radial variable]\label{lift:path}
There is a continuous path of admissible pairs at this same $\xi$
from $(x,x)$ to $(g_1(x),g_2(x))$. The path is real on the
physical ray for real twist. For fixed $L$ and radii, on compact
subsets of the domain in~\eqref{lift:substitution} with bounded
twist lifts, the paths vary continuously with the endpoints
$(X,\theta)$ and the cap charts. They form a compact family of
paths in the uniform norm of displacements on a common smaller
angular strip.
\end{lemma}

\begin{proof}
First rotate the second lift by $\Re\theta$ through real
rotations. For $X\ne0$ and $0<s\le1$ compute
$C_s,M_s,g_{s,i}$ by replacing $X,\theta$ in the plumbing by
\[
 X_s=sX,\qquad \theta_s=\Re\theta+\ii s\Im\theta,
 \qquad M_s=M-L\log s+\log C-\log C_s .
\]
This remains in the domain of~\eqref{lift:substitution}.
In using~\eqref{lift:logs} we may start with any lift
$T=-L\log X$. Only its real part and differences of moduli
will enter the construction. Define
\begin{equation}\label{lift:linear}
 \mathcal L_s(z)=z+\ii(M-M_s)\frac{\Im z}{\Re M_s}.
\end{equation}
This real linear map fixes the real line and sends $\ii M_s$
to $\ii M$. Its determinant is $\Re M/\Re M_s>0$, so it
induces a diffeomorphism $E_{M_s}\to E_M$. Thus
$(\mathcal L_s g_{s,1},\mathcal L_s g_{s,2})$ is admissible
at the terminal $\xi$, with the translation of the second
curve by $\ii M$ understood. At $s=1$ this is the prescribed pair.
On the physical ray with real twist, the angular lifts are real
and the real linear map leaves them unchanged.

To view these lifts on an angular strip, extend $\Im g_{s,i}$
from the real axis by
\[
 \frac{g_{s,i}(z)-\overline{g_{s,i}(\overline z)}}{2\ii}.
\]
In particular the identity part of a lift cancels. On the
compact ranges of the lemma, $\Re M$ is bounded below by a
positive constant for $X\ne0$, as is $\Re M_s$. The functions
$\log C_s$ are uniformly bounded, and the term $-L\log s$
in $M_s-M$ implies that $(M-M_s)/\Re M_s$ is bounded even as
$s\downarrow0$. Indeed the real part of $M_s$ grows by
$-L\log s$ up to a bounded error. By~\eqref{lift:origin}
the displayed extensions are $O(s)$ on a smaller strip,
including the contribution $s\Im\theta$ on the upper rim.
As $s\downarrow0$ the pair therefore tends uniformly to
$(x,x+\Re\theta)$, the end of the real rotation.

For $X=0$ use $(x,x+\theta_s)$. For $s$ bounded away from
zero, the ratio in~\eqref{lift:linear} tends to zero as
$X\to0$ because $\Re M_s\to\infty$ and $M-M_s$ stays bounded.
Together with the uniform limit at $s=0$, this gives joint
continuity also at the corner. All differences of moduli in
the construction are independent of the log lift. Compactness
follows from the continuous dependence in
Proposition~\ref{lift:welding} and compactness of the inverse
charts.
\end{proof}

Admissibility is open in the $C^1$ topology of the lifts. Local
injectivity follows uniformly from the nonzero derivatives, and
pairs of separated points on each circle, as well as the two
different rims, have positive separation in the torus. Near
$\xi=0$ the vertical spacing tends to infinity, so only the
separate horizontal identifications remain on bounded sets.
Thus the paths admit sufficiently fine polygonal approximations
with the same endpoints inside the admissible set. The path
itself only needs to depend continuously on $X,\theta$.
The endpoint data in~\eqref{lift:coordinates} and
\eqref{lift:substitution}, with the modulus represented by
$\xi,Z'$, depend holomorphically on $X,\theta,Z$.
In particular the Taylor coefficients of $\log C,d_1,d_2$
in $X$ have finite twist support. A monomial $t_+^p t_-^q$
contributes exactly the power $X^{L(p+q)}$ and frequency $p-q$.

\subsection{The two full open rims}

For a terminal test with no switches the chart estimate already
gives the entire expansion. If both rims are open, let $A,B$
be the test values for separate and joined wires, including any
fixed exterior identifications. By the annular comparison and
the last deletion formula in
\cite[Proposition~3.1 and Lemma~4.5]{Sewing}, the answer at
physical parameters is $A+(B-A)p(M)$. With at most one open
rim the partition is deterministic. The round crossing formula
of Sun, Xu and Zhuang \cite[Theorem~1.1, (1.2)--(1.3)]{SXZ},
used in Section~\ref{sec:round}, gives, for $y=\exp(-T/2)$,
\begin{equation}\label{lift:zero}
 \begin{aligned}
 p(M)&=\sqrt{\frac32}\,\exp(-5T/48)
        (bC)^{5/48}\mathcal A\big(y(bC)^{1/2}\big),\\
 \mathcal A(w)&=\prod_{k\ge1}
     \frac{(1-w^{12k})(1-w^{3k})}{(1-w^{4k})(1-w^{6k})}.
 \end{aligned}
\end{equation}
Here $t_\pm=by^2\exp(\pm\ii\theta)$ and powers use
$\log b+\log C$. After extracting $\exp(-5T/48)$ the remaining
factor is holomorphic in $y,\theta$ on
\[
 b|y|^2\exp(|\Im\theta|)<u_1u_2 .
\]
Indeed $|y(bC)^{1/2}|<1$ by~\eqref{lift:bound}, and the
products and reciprocal products converge normally there.
On smaller closed disks and twist strips with strict clearance
the bound is uniform over the caps.

It follows that the nonconstant part has radial orders
$5/48+j/2$, $j\ge0$, with no powers of the logarithm.
At degree $j$ in $y$ the twist frequencies satisfy
$|m|\le\lfloor j/2\rfloor$, since each extra factor
$t_\pm$ costs two powers of $y$. On a compact real depth
interval with strict clearance take a $y$ circle of radius
$R>\max\exp(-T/2)$ and a twist strip of width $\eta>0$ so that
$bR^2\exp(\eta)<u_1u_2$. Cauchy's formula and a shift of the
Fourier contour bound the coefficients by a common constant
times $R^{-j}\exp(-\eta|m|)$ for sup-unit tests. This gives
absolute normal convergence with exponential tails in the
separate indices, also after any fixed depth and twist
derivatives by shrinking the two margins.
\section{Transport of the angular law and absolute convergence}
\label{sec:maps}

The angles on the round annulus change as the caps are sewn.
To sum the radial series we must follow these changes even when
the sewing parameters are complex. We will use the individual
switch equations to keep the second order operator fixed throughout
the motion. This also keeps the flux at a disappearing interval
fixed, so the same argument works down to the last pair of switches.

\begin{theorem}[Bounded numbers of switches]\label{maps:sums}
Fix $0<u_i<R_i$ for the two caps of Section~\ref{sec:lift}, $b>0$
and an integer $K\ge0$. Let $\omega$ specify the caps, the colors,
at most $K$ switches in total, distinct on each rim, and a test of
supremum norm at most one on partitions of the open terminals.
The test may include any fixed exterior joins. For the limiting
critical triangular site law under the approximation hypotheses
of \cite[\S3]{Sewing}, at
$t=b\ep^{-T+\ii\theta}$ with $b\ep^{-T}<u_1u_2$, its expectation is
\begin{equation}\label{maps:series}
 f_\omega(T,\theta)=
 \sum_{\lambda\in L^{-1}\Z_{\ge0}}\ \sum_{j\ge0}\ \sum_{p\in\Z}
 c_{\lambda j p}(\omega)\,\ep^{-\lambda T}T^j\ep^{\ii p\theta}.
\end{equation}
Here $L$ is the common denominator of Section~\ref{sec:round}
for the count bound $K$, with $L=48$ sufficient for $K=0$.
At each $\lambda$ only finitely many
$(j,p)$ occur, uniformly in $\omega$.

On every compact real interval $I$ with $b\ep^{-\min I}<u_1u_2$
and for all real twists, the series converges absolutely and normally
with the three indices separated. More precisely, for each pair
of nonnegative integers $r,s$ there is $c>0$ such that
\begin{equation}\label{maps:tails}
 \sum_{\lambda,j,p} \ep^{c(\lambda+|p|)}
 \sup_{\omega,\,T\in I,\,\theta\in\R}
 \left|c_{\lambda j p}(\omega)\,
 \partial_T^r\partial_\theta^s
    \big(\ep^{-\lambda T}T^j\ep^{\ii p\theta}\big)\right|<\infty .
\end{equation}
No positive lower bound on the gaps is required. The expansion and its
derivatives may therefore be integrated termwise against any
fixed finite measure of these records, independent of $T,\theta$.
In particular this applies to the part of the separating-seam
measure with bounded initial counts, including at $T=0$ when
$b=1/4$ and the collars are chosen as below.
The mesh limit is always taken at fixed nonzero plumbing parameter.
\end{theorem}

For two rims without switches, Section~\ref{sec:lift} gives the
theorem directly. Indeed on two open wires a test has expectation
equal to its value on the separated pair plus the crossing probability
times the change in value on joining. If either rim is closed the
answer is constant. We keep this scalar level in the equations for
positive counts. We first prove a continuation result in the
angular space, then pass to prescribed angles by averaging over
short evolutions in the two disks.

\subsection{Admissible changes of coordinate}

Write $x$ for the two ordered lists in the cylinder convention.
Use the space $L^2(\nu)$, the weight $h=\ep^{-W/3}$, the operator
$H$ and the loss operators $C_i$ of Section~\ref{sec:round}.
In particular $\dd\nu=\ep^{\beta W}\dd^N x$ with $\beta=4/3$.
We use the lift $U(\xi,Z)$ there, with $\xi=\ep^{-M/L}$ and the
logarithmic argument $Z$ independent. Put
\[
 \mathcal D=-\frac{\xi}{L}\partial_\xi+\partial_Z .
\]
This is differentiation in $M$ on the physical diagonal $Z=M$.

Let $g=(g_1,g_2)$ be a pair of analytic lifts satisfying
$g_\ell(x+2\pi)=g_\ell(x)+2\pi$. For $0<|\xi|<1$ take
$M=-L\log\xi$. Call $(\xi,g)$ \emph{admissible} if the derivatives
on the real circles never vanish and the curves
\[
 g_1,\qquad g_2+\ii M
 \quad\text{are disjoint embeddings in}\quad
 \C/(2\pi\Z+2\ii M\Z).
\]
At $\xi=0$ require nonvanishing derivatives and separate embeddings
modulo $2\pi$. A change of logarithm leaves the condition unchanged.
We measure differences of lifts in $C^6$ on the two real circles.
For real increasing maps define
\begin{equation}\label{maps:pullback}
 U_g(\xi,Z)(x)=\frac{h(x)}{h(gx)}U(\xi,Z)(gx).
\end{equation}
This pullback acts boundedly on $L^2(\nu)$, locally uniformly
in the real maps. Both the Jacobians and the ratios of the
corresponding chord lengths are bounded above and away from zero,
by divided differences at a coincidence.

\begin{proposition}[Continuation at fixed modulus]\label{maps:transport}
For fixed $|\xi|<1$, \eqref{maps:pullback} continues in $L^2(\nu)$
along every continuous path of admissible maps from the identity.
Along the path it is locally holomorphic in $\xi,Z$ and every
finite-dimensional family of analytic map perturbations.
A common $C^6$ neighborhood gives bounds independent of the
number of directions. Nearby paths select the same local branch
by continuation in overlapping neighborhoods. For fixed compact
families of such paths the local bounds on fixed-radius disks
about $Z_0$ are $C_\ve\ep^{\ve|Z_0|}$ for every $\ve>0$.
\end{proposition}

\paragraph{The kernels.}
Write $i\sim j$ for switches on the same rim. For the two kernels
$K_{ij}$ of \cite[Proposition~4.1]{Sewing} put
\[
 P_a(M,z)=
 \cot\frac{z+\ii aM}{2}+\cot\frac{z-\ii aM}{2},
 \qquad a\ge1.
\]
Using the symmetric annulus normalization of Zhan
\cite[\S1.2, (1.1)]{ZhanAnn} on the same rim, we have
\[
 K_{ij}(M,z)=
 \begin{cases}
 \displaystyle\cot(z/2)+\sum_{\ell\ge1}P_{2\ell}(M,z),
                    & i\sim j,\\[2mm]
 \displaystyle\sum_{\ell\ge0}P_{2\ell+1}(M,z),& i\not\sim j .
 \end{cases}
\]
Indeed the constant terms cancel in a pair and its series for
$|\Im z|<a\Re M$ is $4\sum_{k\ge1}\ep^{-kaM}\sin(kz)$.
This proves the formulas near real angles and gives normal
convergence of the paired tails on bounded sets of angles.
The possible poles are the period lattice on one rim and its
translate by $\ii M$ between rims. The formulas are independent
of the logarithm lift and analytic in $\xi$ through zero away from
the remaining cotangent poles. In particular admissibility excludes
every pole except at same-rim coincidences of the input angles.

\paragraph{The two weak equations.}
For $N>0$ let $y_j=g(x_j)$ and $a_j=g'(x_j)$, using the map
of the indicated rim. Set
\begin{align}
 A&=\frac1N\sum_i a_i^2,\qquad
 B_w=w\cdot\nabla+\tfrac13(w\cdot\nabla W),\label{maps:operators}\\
 r_j&=-\frac3N\frac{g''(x_j)}{a_j}
 +\frac1N\sum_{i\ne j}
 \left(\frac{a_i^2}{a_j}K_{ij}(M,y_j-y_i)
             -\id_{\{i\sim j\}}\cot\frac{x_j-x_i}{2}\right).
 \label{maps:remainder}
\end{align}
The last cotangent is omitted on opposite rims.
For a motion $g=g(s)$ put $v_j=(\partial_s g)(x_j)/a_j$.
On smooth tests in the angular core we claim
\begin{align}
 H U_g&=B_r U_g-A\mathcal D U_g+\sum_i C_i U_{g,i},
      \label{maps:elliptic}\\
 \partial_s U_g&=B_v U_g .\label{maps:velocity}
\end{align}
Here $i$ in the source sum denotes a cyclic gap and $U_{g,i}$
is the transported state after its loss. All transposes are
bilinear with respect to the reference measures. In particular
\begin{equation}\label{maps:transpose}
 B_w^*=-w\cdot\nabla-(\operatorname{div}w+w\cdot\nabla W).
\end{equation}
The coefficient of $w\cdot\nabla W$ is $1/3-\beta=-1$.

To prove \eqref{maps:elliptic}, take real increasing $g$ and
physical $M$. Multiply the equation at switch $i$ in
\cite[Proposition~4.1]{Sewing} by $a_i^2/N$ and add. In the
$x$ coordinates $a_i^2\partial_{y_i}^2$ becomes
$\partial_{x_i}^2-(g''(x_i)/a_i)\partial_{x_i}$.
At $x_j=x_i$ on the same rim, the transformed kernel has residue
two in $x_j-x_i$. Removing the cotangent leaves precisely
\eqref{maps:remainder}. Thus the principal part and singular drift
are the original equal-speed ones. Multiplication by $h(x)$ gives
\eqref{maps:elliptic} in the interior.

For the boundary calculation use the gap cutoffs of
\cite[\S5.1]{Sewing}. In these coordinates the leading measure
$h\,\dd\nu$ at an isolated gap $\ell$ of midpoint $y$ and survivors
$u$ is
\[
 \ell\,\dd\ell\,\dd y\,h_{\rm low}(u)\,\dd\nu_{\rm low}(u)
       \prod_{j\ \mathrm{on\ the\ affected\ rim}}
            |\ep^{\ii y}-\ep^{\ii u_j}|^2 .
\]
The product is over survivors. With a smooth cutoff $\chi(\ell/\ve)$
rising from zero to one on $1<\ell/\ve<2$, the singular derivatives
integrate to
\[
 \frac6N\int_1^2\big(z\chi''(z)+\beta\chi'(z)\big)\,\dd z
       =\frac2N .
\]
The term $A$ multiplies only the time derivative, and regular
first derivatives of the cutoff have vanishing contribution.
On a differentiated slab the second order terms cost
$O_N(\ve^{-2})$, absorbed by the gap measure. A second gap
below $\rho$ gains $O_N(\rho)$ by omitting a largest gap on each
rim in the gap coordinates. At two switches the two slabs are
disjoint for small $\ve$. We may thus pass first to the limit in
$\ve$ and then in $\rho$. The isolated value is the reduced test
in the transported survivor coordinates by
\cite[Proposition~4.4]{Sewing}. Consequently each source is
exactly $C_i U_{g,i}$ with the original insertion interval and
measure, including the two full-circle insertions when a rim has
two switches. No Jacobian of $g$ occurs in this flux.

For a real motion, differentiating \eqref{maps:pullback} gives
\eqref{maps:velocity} for independent $\xi,Z$. One may change
variables to the fixed $y$ chambers before differentiating against
a smooth test. The velocity is tangent to every collision face.
For real $g$ the coefficients in \eqref{maps:elliptic} are analytic
for $|\xi|<1$. Testing that equation on the physical diagonal
therefore proves it for independent $\xi,Z$ by the diagonal
uniqueness of Section~\ref{sec:round}. Indeed each side has
polynomial coefficients in $Z$ and the arbitrary-$\ve$ exponential
bound there, also after $\mathcal D$ by Cauchy's estimate.

Throughout an admissible neighborhood the subtraction in
\eqref{maps:remainder} is regular by Taylor division in $x_j-x_i$,
using $g'\ne0$ and a shortest lift at the cyclic seam. Off these
diagonals use compactness and avoidance of the other poles.
The vector fields $r,v$ are equivariant under relabelling within
each rim, so coincident components agree. Pairing the cotangents
in $w\cdot\nabla W$ thus gives bounded divided differences for
$w=r,v$, also after one spatial derivative. A common $C^6$ bound
with an admissibility margin suffices for these estimates and
for two derivatives of the vector fields. All these coefficients
depend holomorphically on the map parameters.

\subsection{A line estimate for the continuation}

\begin{proof}[Proof of Proposition~\ref{maps:transport}]
Consider a line $g(s)=g(0)+s\,\dot g$. Rescale so the closed unit
disk in $s$ with a slightly larger disk as margin is admissible
for $\xi$ in a neighborhood. We estimate the Taylor coefficients
of $U_g$ using only a bound at the center and a positive margin
in $(\xi,Z)$. The radius obtained in $s$ will be at least one
however small that margin is.

Write $U_k$ for the coefficient at $s^k$ in the current state
and use a subscript $k$ on the operators in the same way.
We begin with an existing germ, or at a real map with weak
derivatives along a real line. In the latter case all derivatives
against smooth tests exist by the change of variables in
\eqref{maps:pullback}. The relative Jacobian and the ratios
of chords are smooth through the diagonals. Construct the
starting germs by induction on the count, with the empty level
constant in the maps. Thus each lower level already has a strong
$L^2$ germ at a real start. In differentiating $C_i U_{g,i}$
we use this germ and the graph trace bound. This avoids any
smooth extension requirement on $C_i^*f$ across survivor faces,
where the choice of the insertion interval singles out a slot.
Equation~\eqref{maps:velocity} gives
\begin{equation}\label{maps:jets}
 k U_k=\sum_{j=0}^{k-1}(B_v)_j U_{k-1-j},\qquad k\ge1.
\end{equation}

\paragraph{Resolvent bounds.}
Put $R=(H+\Lambda)^{-1}$ with $\Lambda\ge1$ on a positive level.
We use the two integrations by parts of
\cite[proof of Lemma~5.7]{Sphere} in their two-rim form
\cite[\S5.2]{Sewing}. With
$\operatorname{div}_\nu X=\operatorname{div}X+\beta\nabla W\cdot X$,
on the eigenpolynomial core they give
\[
 \|\operatorname{div}_\nu\nabla f\|_2^2
 =\|\nabla^2 f\|_2^2+
 \beta\int\sum_{\substack{i<j\\i\sim j}}
 \frac{|\partial_i f-\partial_j f|^2}
      {|\ep^{\ii x_i}-\ep^{\ii x_j}|^2}\,\dd\nu .
\]
Here the Hessian includes the mixed derivatives between rims,
whereas $W$ has no such derivatives. The boundary terms vanish
since the core derivative differences vanish linearly at same-rim
coincidences and the weight vanishes there. The nonnegative
second term and the energy identity, with the factor $3/N$
in $H$, yield
\begin{equation}\label{maps:derivatives}
 \|Rf\|_2\le\Lambda^{-1}\|f\|_2,\qquad
 \|\nabla Rf\|_2\le C\sqrt{N/\Lambda}\,\|f\|_2,\qquad
 \|\nabla^2 Rf\|_2\le C N\|f\|_2 .
\end{equation}
We use Euclidean and Hilbert--Schmidt sums for the last two norms.

With a constant now allowed to depend on $K$, we obtain for
$w=r,v$ and some $\sigma<1$
\begin{equation}\label{maps:bounds}
 \begin{aligned}
 \|R(B_w)_j\|&\le C\sigma^j/\sqrt\Lambda,
 &\quad \|R(B_r)_0(B_v)_j\|&\le C\sigma^j,\\
 \|R A_0(B_v)_j\|&\le C\sigma^j/\sqrt\Lambda,
 &\quad \|R A_j\|&\le C\sigma^j/\Lambda .
 \end{aligned}
\end{equation}
These are angular operator norms. For example, apply
$(B_v)_j^*(B_r)_0^*$ to $Rf$ by \eqref{maps:transpose}.
It uses at most the second derivatives in
\eqref{maps:derivatives} and one derivative of each lower order
coefficient. For $R A_0(B_v)_j$ only first derivatives of
$A_0 Rf$ enter. The factor $\sigma^j$ follows by Cauchy on the
larger motion disk. Also $\|R C_i\|\le C$ from the lower space
to the current one by the absolute trace of
\cite[\S5.1]{Sewing} and $\|H R\|\le1$.

\paragraph{Control of the coefficients.}
Fix a target order $d\ge1$. Use nested closed bidisks
$E_0\supset\cdots\supset E_d$ in $(\xi,Z)$ between a larger
and a smaller bidisk in the parameter neighborhood. Take equal
margins of size at least $c_0/d$. By Cauchy a derivative
$\mathcal D$ from a preceding bidisk costs at most $C d$.
Write $\|U_k\|_{E_k}$ for the supremum of the angular norm there.

In the coefficient of order $k$ in \eqref{maps:elliptic} add
$\Lambda U_k$ to both sides and apply $R$. The unknown at this
order now occurs on the right in
\[
 R\big(\Lambda+(B_r)_0-A_0\mathcal D\big)U_k .
\]
Insert \eqref{maps:jets}. Since $v$ is independent of $\xi,Z$,
the derivative in the last term acts on $U_{k-1-j}$. The three
terms together cost at most
\[
 \frac{C}{k}\big(\sqrt\Lambda+1+d/\sqrt\Lambda\big)
       \sum_{j<k}\sigma^j\|U_{k-1-j}\|_{E_{k-1-j}}
\]
by \eqref{maps:bounds}. Terms from $(B_r)_j$ and $A_j$ with
$j\ge1$ cost at most
\[
 C\big(\Lambda^{-1/2}+d/\Lambda\big)
         \sum_{j=1}^k\sigma^j\|U_{k-j}\|_{E_{k-j}} .
\]
The remaining cost is $C$ times the sum of the norms of the
order-$k$ coefficients of the lower states on $E_k$.

These estimates also construct the $L^2$ coefficients from the
weak derivatives at a real center. Indeed, induct on $k$ and
test the order-$k$ equation on $Rf$ for finite eigenpolynomial
sums $f$. Use \eqref{maps:jets} against the transformed smooth
tests wherever $U_k$ occurs on the right. The preceding bounds
give an $L^2$ representative on the core by duality. It agrees
with the weak derivative on smooth tests symmetric through the
faces after removal of the cyclic phases. To see this, in each
character approximate the phase-stripped test by symmetric
Fourier polynomials in every smooth norm, then restore the phase.
The weak derivative is continuous on these tests by the real
change of variables. The same-level transposes preserve this
test class by equivariance of $v,r$ and symmetry of $A$.
Lower-level sources were already differentiated in norm.
The representatives are holomorphic in $\xi,Z$ by the weak
formulas and local boundedness.

Sum the norms on $E_k$ over the finite collection of states
obtained by all deletions, giving a state at count $N$ weight
$\delta^N$. Call the sum $X_k$. With $\delta>0$ small enough
the lower terms at order $k$ are absorbed on the left, since
they lose two switches and the multiplicities are bounded in
terms of $K$. For $\Lambda=D_0d$ and $1\le k\le d$ we obtain
\begin{equation}\label{maps:recursion}
 X_k\le\frac{C\sqrt d}{k}\sum_{j<k}\sigma^j X_{k-1-j}
               +\eta\sum_{j=1}^k\sigma^j X_{k-j}.
\end{equation}
Here $\eta\le C(D_0^{-1/2}+D_0^{-1})$ with this $C$ independent
of $D_0$. Choose $D_0$ large enough that
$\eta\sum_{j\ge1}\sigma^j<1/2$. Thus the running maximum through
$k$ increases by at most a factor $1+C'\sqrt d/k$. In particular
\[
 X_d\le X_0\exp\!\big(C''\sqrt d\log(d+1)\big).
\]
This is subexponential in $d$ for \emph{every} fixed positive
parameter margin.

\paragraph{From lines to paths.}
At a real start the bounds hold at all nearby real centers.
Taylor's formula on core tests therefore identifies the local
series on real lines with \eqref{maps:pullback}. In a finite
span of directions, enlarged to include the conjugates, the weak
derivatives at real centers give homogeneous polynomials of the
direction. Complexify the identities for these polynomials first
and apply the line estimates to the complex directions themselves.
The constants depend only on the common $C^6$ bounds and margins.
The series therefore gives a holomorphic germ on this finite span.
Equations~\eqref{maps:elliptic} and \eqref{maps:velocity} persist
by continuation, the latter in every direction of the span.
Restriction to a smaller span gives its original germ by uniqueness.

The estimate permits a finite succession of motion disks along
any admissible polygonal path, dividing the available parameter
margin among them. The argument applies with new directions
adjoined at any step by including them from the start. On
overlapping smaller balls along the path, nearby paths give
the same germ by uniqueness on each successive overlap.
Thus sufficiently fine polygonal approximations define the
continuation along a continuous path. A compact family of paths
uses only finitely many such chains. We only identify branches
along these overlaps. Finally one may use disks of fixed radii
about an arbitrary $Z_0$, since $\mathcal D$ involves only
$\partial_Z$ in that variable. The dependence on $Z_0$ comes
solely from the bound in Section~\ref{sec:round} at the start.
\end{proof}

\subsection{Evaluation at the angles of the two disks}

\begin{proof}[Proof of Theorem~\ref{maps:sums}]
Write $X=\ep^{-T/L}$ and reserve $x$ for angles. For a compact
interval $I$ as in the theorem choose $u_i'<u_i$ with
$b\ep^{-\min I}<u_1'u_2'$. Run the two independent disk clocks
of \cite[\S\S6.1--6.2]{Sewing} for one common short time
$0<S\le1$ preserving these smaller disks. Such a time is uniform
in the angles. Indeed the initial chart radii on the protected
disks are at most $u_i'/u_i$ and the radial velocities in the disk
satisfy $|\dot w|\le |w|(1+|w|)/(1-|w|)$.

For clarity, with $k>0$ remaining switches on a disk, each
driver has speed $1/k$ in the radial equation and its angle obeys
\[
 \dd x_i=\sqrt{6/k}\,\dd B_i+
 \frac1k\sum_{j\ne i}\cot\frac{x_i-x_j}{2}\,\dd s
\]
with independent Brownian motions on that disk. At a loss reduce
the partition test and restart, freezing each exhausted disk.
The second list is reversed with its colors and labels, as in
Section~\ref{sec:lift}. The histories, terminal maps and angles,
and updated test $J$ have a joint law independent of $T,\theta$.
By \cite[Lemma~6.3]{Sewing} the physical value is
\begin{equation}\label{maps:clock}
 f_\omega(T,\theta)=\mathbb E\big[F_J(M,gx)\big],
\end{equation}
where the welding uses the terminal caps and $x$ denotes the
surviving angles. This identity uses the individual switch
equations up to each isolated collision and the reduced test
at restart. The same clocks work for every $T\ge\min I$.

A history specifies the slots lost in each disk, including
their interleaving if needed. Its angular marginal before the
maps are observed is $h\,p\,\dd\nu$. With $N_0$ the total initial
count, \cite[Lemma~6.2 and \S6.3]{Sewing} give
\begin{equation}\label{maps:marginal}
 \sum_{\text{histories}}\|p\|_2
          \le C\exp(C N_0^2/S).
\end{equation}
Indeed the two disk marginals multiply. For a specified
interleaving the measure is dominated by their product, and
there are at most $2^{N_0/2}$ interleavings. An exhausted rim
uses a point of mass one, $h=1$ on that factor, and its history
probability for the corresponding density.

\paragraph{The parameters after welding.}
Keep $Z$ independent of $X$ and put
\begin{equation}\label{maps:substitution}
 \begin{aligned}
 t_\pm&=bX^L\ep^{\pm\ii\theta},
 & b|X|^L\ep^{|\Im\theta|}&<u_1'u_2',\\
 \xi&=X\exp\big((\log b+\log C)/L\big),
 & Z'&=Z-\log b-\log C .
 \end{aligned}
\end{equation}
Here $C$ and its logarithm are those of Section~\ref{sec:lift}
for the terminal caps. The Green bound gives $|\xi|<1$ and the
doubled torus supplies an admissible endpoint $g$. Use the paths
of that section, which keep the \emph{terminal} $\xi$ fixed
while moving the maps from the identity. On compact subranges
with bounded real lifts of the twist these paths form a compact
family on a common angular strip, also at $X=0$. The endpoints
$\xi,Z',g$ depend holomorphically on $X,Z,\theta$. By
Proposition~\ref{maps:transport} the paths select compatible
local branches of $U_{g,J}(\xi,Z')$. Only continuity of the
choice of paths is needed for this assertion. On physical data
the motion is real and $Z'=M$ when $Z=T$.

\paragraph{A common majorant.}
To insert the sampled $x$ in $U_{g,J}$ we need an angular
$L^2$ bound on the pointwise supremum over the possible maps.
We give the details for these continued branches, following
the argument for real centers in \cite[\S5.4]{Sewing} and the
clock averaging in \cite[\S5.8]{Disk} and
\cite[\S6.3]{Sewing}.

Use finitely many endpoint neighborhoods with the branches
just specified. At a center $g_0$ expand $g-g_0$ on each rim
in constants, sines and cosines with complex coefficients.
On a small analytic neighborhood their absolute values are
bounded at frequency $k$ by $\epsilon\ep^{-\tau k}$ for fixed
$\tau>0$ and arbitrarily small $\epsilon>0$. The larger
coordinate disks of radii $\epsilon_0\ep^{-\tau k/2}$ fit
simultaneously into the $C^6$ neighborhood for small fixed
$\epsilon_0$, since
$\sum_{k\ge0}(1+k)^6\ep^{-\tau k/2}<\infty$.
Take also disks in $\xi,Z'$ inside the available neighborhoods.

Apply Cauchy's estimate in each finite set of coordinates and
use half the two scalar radii. For $\epsilon<\epsilon_0$ the
sum of the angular norms of the Taylor coefficients multiplied
by the smaller polyradii to the corresponding powers is bounded
by the larger neighborhood bound times
\begin{equation}\label{maps:product}
 4\prod_{k\ge0}
 \left(1-\frac{\epsilon}{\epsilon_0}\ep^{-\tau k/2}\right)^{-4}
 <\infty .
\end{equation}
There are at most four map coordinates at each frequency.
The coefficients for any finitely supported multiindex agree
under enlargement of the coordinate list. Choose measurable
versions of all these countably many coefficients. The sum of
the absolute majorants belongs to $L^2(\nu)$, giving a pointwise
bound $B(x)$ on the patch and normal convergence outside one
angular null set. The series represents the continued state
for each map. Indeed Fourier truncation converges on a narrower
strip, and the uniform line bounds give continuity in the
$C^6$ norm on smaller neighborhoods by Cauchy along the difference
of two maps.

On overlaps used by the paths, first impose equality on a
countable dense set by $L^2$ agreement, then use continuity.
One can index these overlaps by the caps and scalar parameters
with their selected paths. The parameter space is separable
in the topology of compact convergence of inverse charts and
the narrower strip topology of the maps. The same argument
on the real slice gives equality with $h(x)F_J(M,gx)$
simultaneously by interior continuity. Countably many compact
ranges suffice. Thus the exceptional angular set is fixed
before we substitute the random maps. The series and a measurable
choice of the first applicable patch give measurable evaluations.
At bounded count it suffices to do this for the finitely many
partition indicators and use linearity for the tests.

Define the lifted expectation $\mathcal F_\omega(X,Z,\theta)$
by averaging $U_{g,J}(\xi,Z')(x)/h(x)$ with the substitution
\eqref{maps:substitution}. On any part of a history using the
given patch the expected absolute contribution is at most
\begin{equation}\label{maps:averaging}
 \int \frac{B(x)}{h(x)}h(x)p(x)\,\dd\nu(x)
   \le \|B\|_2\|p\|_2 .
\end{equation}
The inequality uses only domination by the angular marginal
of the history. Together with \eqref{maps:marginal} it justifies
Cauchy's formula under the expectation and gives holomorphy
throughout \eqref{maps:substitution} with $Z$ entire. On each
compact range of $X,\theta$ we have uniformly in the records
\begin{equation}\label{maps:type}
 |\mathcal F_\omega(X,Z,\theta)|\le C_\ve\ep^{\ve|Z|}
 \qquad(\ve>0).
\end{equation}
Indeed the shift $Z'-Z$ is uniformly bounded there. Fixed-radius
disks about varying centers in $Z'$ use the same motion estimates
and the same product \eqref{maps:product}. By \eqref{maps:clock}
the diagonal $X=\ep^{-T/L},\,Z=T$ gives the prescribed value.

\paragraph{Separating radial powers, logarithms and spins.}

For real $\theta$ the maps at $X=0$ are the rotation pair
$(\mathrm{id},\mathrm{id}+\theta)$. At this pair each coefficient
of the round series is polynomial in $Z'$ with finite rotational
support by Section~\ref{sec:round}. From the holomorphic
dependence on $t_+,t_-$ in Section~\ref{sec:lift}, each
positive-order coefficient of the map displacement and of
$\log C$ in $X$ has finite twist support. In fact a monomial
$t_+^{k_+}t_-^{k_-}$ has radial order $k_++k_-$ and spin $k_+-k_-$.

Only finitely many map derivatives enter any fixed power of $X$.
At the rotation pair we can compute them by repeated weak
differentiation of \eqref{maps:velocity}. Since $g'=1$ there,
differentiating $(\partial_s g)/g'$ gives products of the
directions and their ordinary angular derivatives. Thus each
coefficient is obtained by angular differentiation and
multiplication by the indicated perturbations, which add only
their own twist frequencies. The weak identities hold in
$L^2$ by Proposition~\ref{maps:transport}. Substitution of
$\xi,Z'$ in \eqref{maps:substitution} can shift radial orders
only by nonnegative integers and cannot increase the logarithmic
degree of the term being substituted. In particular the degree
at order $\lambda$ is at most $\lfloor\lambda\rfloor+K/2$.
All frequency and degree bounds at a fixed order are uniform
for counts through $K$.

These support statements persist at the correlated angles.
For example, for each radial coefficient reconstruct its
polynomial in $Z$ and trigonometric polynomial in $\theta$
by interpolation on a finite grid large enough for those
bounds. The reconstruction agrees in $L^2$ at every fixed
choice of the terminal caps and parameters. The simultaneous
versions above, using Cauchy in $X$ on small circles, give
agreement outside a common null set by taking a countable
dense set and then using continuity. This argument works
for all radial orders by countability. The interpolation
therefore commutes with the expectation in
\eqref{maps:averaging}. It gives finite support for each
$X^{L\lambda}$ coefficient of $\mathcal F_\omega$ and
$2\pi$-periodicity in $\theta$, first near zero in $X$ and
then throughout the domain by holomorphy.

Choose $R>\ep^{-\min I/L}$ and $\alpha>0$ such that
$bR^L\ep^\alpha<u_1'u_2'$, and $P>\max_{T\in I}|T|$ positive.
Cauchy on the $X,Z$ circles of radii $R,P$ and a Fourier
contour shift to $\Im\theta=\pm\alpha$ give
\[
 |c_{\lambda j p}(\omega)|
    \le C R^{-L\lambda}P^{-j}\ep^{-\alpha|p|}.
\]
On the physical diagonal the slack gives three geometric
majorants. They persist on a small complex neighborhood of
$I$ and of the real twist circle, so Cauchy on a smaller
neighborhood gives \eqref{maps:tails} with all fixed derivatives.
In particular the tail above radial order $A$ is $O(\ep^{-cA})$.

Different choices of clocks give the same coefficients for a
fixed record. Both represent the physical law on a common later
ray. For each real twist, \eqref{maps:type} and Cauchy on a
fixed $X$ circle bound the tail beyond $X^k$, on the diagonal
as $T\to\infty$, by $O(\ep^{-(k+1)T/L+\ve T})$.
Taking $\ve<1/L$ identifies successive polynomial coefficients
as in Section~\ref{sec:round}. Fourier uniqueness separates the
spins. This proves \eqref{maps:series} and permits termwise
integration against the stated fixed measures.
\end{proof}

\paragraph{Restriction by the initial counts.}
For two fixed marked pieces at one separating seam use the
positive measure constructed in \cite[\S\S7.2--7.3]{Sewing}.
Its records include the exterior joins for the prescribed exact
partition without singleton blocks. In the construction by
subsequences at fixed pairs of first counts, retain these counts
as labels. They are measured after the first exposure on each
side, before restarts. Successful restarts can only reduce the
counts and the limiting kept records have distinct switches.
Thus restriction to a first total count at most $K$ gives a
finite measure to which Theorem~\ref{maps:sums} applies.

For $b=1/4$ the full ray $T\ge0$ has clearance in the unit ends.
One can use the compact-range collars of \cite[\S7.2]{Sewing}
with depth $\log 4+T$ and lower bound $\log 4$. They protect
the same overlaps throughout the ray. In the construction of
\cite[\S7.3]{Sewing} take the dense real list on that ray times
the twist circle. Each comparison still involves only finitely
many nonzero parameters, with the same Gaussian tail bound on
the weighted mass at large initial counts. The resulting integral agrees everywhere
by continuity and bounded convergence. In particular the same
restriction works on every compact subinterval, including ones
starting at zero. Its coefficients refer to that chosen
submeasure. The construction requires no uniqueness of the
record measure, and the constants in \eqref{maps:tails} depend
on $K$. The initial count tail alone does not justify removing
this cutoff in the absolute sum.
\section{Private terminal tests through spin two}\label{sec:small}

The angular spectrum permits a term of order one and spin one when
each rim has two switches. As a closed sector shrinks to length
$\ve$, this mode vanishes like $\ve^{1/3}$. Cardy's formula for
an open crossing from the sector to a fixed semicircle gives
the same power.
The extra condition we shall use is that the path must escape
\emph{without meeting the old wire}. We first turn the resulting
gain in probability into a gain for each radial coefficient. We
then determine the equation at order two and spin two.

\subsection{Private data and a uniform estimate}

We use one separating circle and the private sector of
\cite[\S\S1.1 and 5.1]{Hidden}. Either side may have arbitrary
genus and several components. Every prescribed block of marks
belongs to one side and has size at least two. The final partition
is exact, so even a merger of two blocks from opposite sides
is forbidden. In the original node charts we write
\[
 z z'=\alpha\beta q,\qquad q=\ep^{-T+\ii\theta},
 \qquad 0<|\alpha|,|\beta|<1 .
\]
Here $q$ is the additional parameter denoted by $b$ in Section~\ref{sec:partner}, and
$-\log|\alpha|,-\log|\beta|$ are fixed positive offsets.
We always take the mesh limit at fixed geometry first.

Fix the exterior data at the two rims as in the partition test
of \cite[\S7.2]{Sewing}, specialized to a separating cut.
On each side a record
consists of a capped domain $\Omega_i$ between radii $u_i,R_i$
as in Section~\ref{sec:lift}, its finite alternating list of
sectors in the normalized disk chart, and the following exterior
information. Each open sector carries one labelled wire, with a
single wire for a wholly open rim. We allow arbitrary joins of
the wires on that side. A class can be flagged as carrying marks
of a given private block. Several classes may still have to join
to complete one block. A class already cut off from all terminals
may complete a block on its own. Any incompatible requirement
makes the test zero. On the sampled partition take all the
exterior joins, require equality within each prescribed block
and keep distinct blocks separate. We denote the probability of
this verdict by $F$, with the records understood. All the faces
incident to a wire are fair, and only the incident open faces
are wired to it.

\begin{lemma}[Uniformity over terminal records]\label{small:minor}
Fix the four radii and $0<d<\min(u_1,u_2)$. Use $zz'=d^2q$.
Through any real order $L_0\ge0$ there is an expansion
\begin{equation}\label{small:expansion}
 F=\sum_{\Re\rho\le L_0}
       \ep^{-\rho T+\ii\ell\theta} T^j c_{\rho,\ell,j}
       +O\bigl(\ep^{-(L_0+\eta)T}\bigr),\qquad \eta>0 .
\end{equation}
The sum is over a common finite list of triples with
$\Re\rho\ge0$, $\ell\in\Z$, $j\in\Z_{\ge0}$. On a sufficiently
late ray the coefficient bounds and error bound are uniform over
all such records, with no bound on their finite counts. The
coefficients are continuous for fixed combinatorial data, distinct
switches and locally uniform convergence of the inverse disk
charts with convergence of the marked ends. Coefficient extraction
commutes with integration against a fixed finite measure on pairs
of records.
\end{lemma}

\begin{proof}
We verify the hypotheses of the translated matrix argument
of \cite[Proposition~4.1, especially (4.2)]{Surface} for rows
and columns with arbitrarily many wired arcs. Fix a step
$\sigma>0$ and an integer $k\ge1$.
Allow independent row shifts $(a,\psi)$ and column shifts
$(a',\psi')$, with $a,a'\ge0$. For
$T=k\sigma+a+a'$ and $\theta=\psi+\psi'$ the common planar
coordinate is
\[
 w=\frac{d\ep^{-a+\ii\psi}}{z}
   =\frac{\ep^{k\sigma+a'-\ii\psi'}}{d}\,z' .
\]
The first rim lies strictly inside $|w|=1$ and the second strictly
outside $|w|=\ep^{k\sigma}$. For smooth caps approximate the two
rims of each entry in a finite matrix by simple honeycomb polygons
on the same grid. Take converging parametrizations and mid-edge
switches. One polygon depends only on the row and the other only
on the column. Proposition~3.1 of \cite{Sewing} applies in this
planar development, including the inverted first collar.

Use the middle third in logarithmic radius of each of the $k$
steps as a layer. We recall why the norms in the transfer
argument are independent of the ends. This uses the conditioning
on entire bands of Gandolfi \cite[\S\S4.1 and 5]{Gand} and
the cluster partitions of Jacobsen and Saleur
\cite[Appendix~A.1]{JS} as in \cite[\S4.1]{Surface}.
Given the layer configuration, let $K$ count open components
touching both frontiers of the layer. Retain their partition by
connections through the past, flag the classes carrying demands,
and partition those flags according to the equalities still
required. Components meeting only the outgoing frontier have
no past connection. Reject a merger of distinct demands. A
flagged class may disappear only when it contains its entire
demand, which must be checked before discarding any classes.
All row terminals have already been processed at the first
layer. The names of its private blocks can therefore be dropped
once the equality information is recorded. At the other end
we apply the full column data, including rejection of a merger
between row and column demands.

For fixed layer colors there are at most $2^K\Bell(K)^2$
such records. The mesh bound
$\mathbb P(K\ge p)\le C_\sigma\ep^{-c_\sigma p^2}$
from \cite[\S4.1, (4.1)]{Surface}, based on the crossing
estimate of Aizenman \cite[\S3]{Aiz}, gives bounded mass for
the layer law times counting measure on its records. The
transition density to each next record, obtained by averaging
over the gap, is bounded by one. Thus each intermediate map
has Hilbert--Schmidt norm at most $B_\sigma$. The initial
density and the final test are also bounded by one. Neither
has a point normalization.

Taking exterior powers of the $k-1$ intermediate maps and
then the mesh limit gives, for any $s$ rows and columns,
\begin{equation}\label{small:det}
 \left|\det\big[F_{ij}(k\sigma+a_i+a'_j,\psi_i+\psi'_j)
              \big]_{i,j=1}^s\right|
 \le C_\sigma^s
       \left(\frac{B_\sigma}{\sqrt s}\right)^{(k-1)s}.
\end{equation}
Indeed the product of the first $s$ singular values is bounded
by the $s$th power of their root mean square. For general
caps take the domains $F_i(r\mathbb D)$, where $F_i$ is the
inverse disk chart and $r\uparrow1$. Their normalized inverses
$F_i(r\,\cdot)$ converge on compacta. A fixed closed disk of
radius strictly between $d$ and $u_i$ is eventually contained
in the approximating domain. The chart continuity and annular
comparison of \cite[\S2.4 and Proposition~3.1]{Sewing}
therefore pass \eqref{small:det} to the limit entry by entry.

The remainder of the proof of \cite[Proposition~4.1]{Surface}
after its (4.2) applies to this bounded continuous array.
In particular, the extra shifts in \eqref{small:det} give
the Hankel minor bound for every scalar pairing by two
$\ell^1$ mixtures. The common pole bound and uniform boundedness
give an exponential remainder in the entry supremum norm on
the grid. The translated minors give finite translation span
in the residual time and twist, hence a finite list of
continuous exponential polynomials through each prescribed
order. This argument uses unit costs at both ends here.
It gives \eqref{small:expansion} and continuity of its
coefficients. Integrating the uniform remainder proves the
last assertion, including for a measure that correlates the
two records.
\end{proof}

\subsection{Closing a short gap in a single wire}

\begin{lemma}\label{small:gap}
Take round unit disks with $d<1/4$. On the first rim let one
open wire cover the complement of a closed sector of angular
length $\ve$. Write $F_{\ve}$ for the answer and $F_0$ for
the answer with the same wire covering the whole circle,
keeping the joins and flags fixed. For some $c>0$, every
fixed coefficient of $F_{\ve}-F_0$ in \eqref{small:expansion}
is $O(\ve^{1/3+c})$, uniformly in the other record.
\end{lemma}

\begin{proof}
Use the same fair faces in the two experiments on the common
$w$ grid. The first circle has radius $d\ep^{-a}$. In coordinates
rescaled by this radius we may work in a fixed small neighborhood
of the gap midpoint, entirely before the first layer. All changes
of contact occur in an interval of length $O(\ve)$ for sufficiently
fine mesh at fixed $\ve$.

A change at the first layer requires a path of fair open faces
from a changed contact out of this neighborhood in a component
which misses the old wire. Indeed the only added joins attach
components to that wire. Any component already touching it
produces no change, and the others confined to the neighborhood
reach neither the frontier nor another terminal. The same
reasoning applies to the flags and to a verdict decided already
at the row. There is only one terminal on the first rim.

Take a conformal half-disk at the gap midpoint, with a fixed
outer semicircle. The probability of an open arm from the
gap to this semicircle has mesh upper limit $O(\ve^{1/3})$.
To see this, enlarge the interval slightly and use it and the
semicircle as opposite sides of a quadrilateral. The sides
are approximated with the fair boundary convention of
\cite[\S3.2]{Sewing}, using the crossing theorem of Khristoforov
and Smirnov \cite[Theorem~1, Definition~7 and Assumption~2]{KS}.
At fixed $\ve$ these are Jordan approximations with four
distinct marked ends. Reflection across the smooth boundary
at the midpoint gives a finite nonzero chart derivative there,
so the small cross ratio is $O(\ve)$. Cardy's integral with
integrand proportional to $[x(1-x)]^{-2/3}$ gives the bound.

A path escaping in a component disjoint from the old wire
also rules out an open crosscut around the gap with both
ends on the unchanged arc. Such a crosscut would force contact
by planarity. Place separated half-annuli of fixed ratio between
a constant multiple of $\ve$ and the outer semicircle. In each
one an open crossing from one boundary interval on the old
wire to the other makes such a crosscut. For example, the
rectangle construction in the proof of \cite[Lemma~3.3]{Sewing}
gives a probability bounded below by a fixed positive constant.
The bands have disjoint sites for sufficiently fine mesh.
There are at least $c_1\log(1/\ve)-C_1$ trials, so the
probability of no crosscut is $O(\ve^c)$ for some $c>0$.
The arm event is increasing and the exclusions are decreasing.
Harris association bounds their intersection by the product
of the two probabilities.

For each fixed gap there are only finitely many scales. All
tests just used are independent of the first layer colors.
Consequently, for each specified first layer configuration,
the absolute difference of the two initial densities at
\emph{each} output record is bounded by the same disagreement
probability. Its mesh upper limit is $O(\ve^{1/3+c})$ with
a common constant after rescaling and rotation. The mesh may
be chosen sufficiently fine for any given finite matrix.
Include the differences divided by $\ve^{1/3+c}$ as additional
rows. They have bounded initial norms and bounded scalar
answers, and all intermediate maps are unchanged. Thus
\eqref{small:det} holds for the enlarged array with an adjusted
constant. Applying the matrix argument of Lemma~\ref{small:minor}
to this array gives the claim by uniqueness of the coefficients.
\end{proof}

\subsection{The disk law and the weak equations}

For the round calculations take $T=M$, the modulus itself,
and absorb any fixed offsets by translation. In particular,
$zz'=d^2q$ on unit disks replaces the round time by $T-2\log d$.
This fixed change of variable and its inverse preserve the
bounds of Lemmas~\ref{small:minor} and~\ref{small:gap} at any
given order. With the radii now fixed, use $u_j$ for a switch
angle. Take increasing angles $u=(u_1,\ldots,u_n)$,
$v=(v_1,\ldots,v_m)$ in the \emph{two disk charts}. In the
cylinder the lists are
\[
                    u,\qquad \theta-v .
\]
The second list is read in reverse cyclic order with the labels
carried along, as in \cite[\S2.1]{Sewing}. Call the frequency
$\ell$ of $\ep^{\ii\ell\theta}$ the spin. Its coefficient has
rotation frequency $-\ell$ on each disk. Indeed rotating either
list in its own chart by $s$ has the effect of replacing
$\theta$ by $\theta-s$, by common rotation invariance on the
cylinder. A rim with no switches permits only spin zero.

Denote by $g(u)$ the probability of the private verdict for
the first record filled by its disk alone, retaining all exterior
joins. Write $g(v)$ for the corresponding answer on the other
disk. To construct the law on a disk, first cut out a concentric
disk of radius $r$ and put a wholly closed rim there. At fixed
$r$ the terminal law has a limit by
\cite[Proposition~3.1]{Sewing}. A change of the filling inside
that circle can affect the partition only if an open arm of
fair faces runs from a terminal to the cut. Closed circuits
in disjoint annuli between radii $2r$ and $1/2$ bound the mesh
upper limit of this probability by a quantity tending to zero
with $r$, by RSW. This gives existence and continuity at
distinct switches by uniform approximation. For $T$ large
enough the two truncated disks use disjoint sets of sites.
On the complement of the same arm events the private test is
the product of their individual tests. First let $T\to\infty$
and then $r\downarrow0$. We obtain
\begin{equation}\label{small:constant}
                  F\longrightarrow g(u)g(v).
\end{equation}
By uniqueness this is the entire term of real order zero.
With at most two switches on a disk there is at most one open
terminal, so $g$ is constant in its angles.

We set out the coefficient equations in the normalization of
Section~\ref{sec:round}. Throughout, deleting two switches
isolates a disappearing open sector, or joins the neighbors
of a disappearing closed sector, before applying the exterior
data. For the last two switches retain the color of the
surviving sector on the whole rim. Both possible deletions
must be included.

For $N=n+m>0$ let $W$ be the sum of the logarithms of same-rim
chord lengths, $h=\ep^{-W/3}$ and $\dd\nu=\ep^{4W/3}\dd^N x$.
Write $H_n$ for the single-rim operator and $H$ for the
operator on the two rims, so that
\[
 H_n=-\frac3n\left(\Delta+\frac43\nabla W_n\cdot\nabla\right)
             +\frac{n^2-1}{12},
 \qquad
 H=\frac nN H_n+\frac mN H_m ,
\]
where the two terms act on their respective factors and empty
rims are omitted. With $U=hF$ use the identity
\begin{equation}\label{small:weak}
   (\partial_T+H)U=B_{\mathbf b}U+\sum_i C_i U_i,\qquad
   B_{\mathbf b}=\mathbf b\cdot\nabla+
                     \tfrac13\mathbf b\cdot\nabla W .
\end{equation}
Here $\mathbf b$ is the regular part of the averaged angular
drift and $U_i=h_{\rm low}F_i^{\rm low}$ uses the test after
the $i$th deletion. These identities and the absolute trace
bound are from \cite[Proposition~4.1 and \S5.1]{Sewing}.
Specifically, the bilinear transpose of the source for a cyclic
gap acts on a test $\varphi$ by
\begin{equation}\label{small:slot}
 (C_i^*\varphi)(w)=\frac2N
   \int_{I_i(w)}\varphi(\iota_i(w,t))
          \prod_j|\ep^{\ii t}-\ep^{\ii w_j}|^2\,\dd t .
\end{equation}
Here $w$ denotes the survivors, the product runs over those
on the affected rim, and $\iota_i$ inserts the repeated angle
in the interval $I_i(w)$ fixed by the labels. At count two
each of the two gaps uses the whole circle. Relative to the
single-rim convention, a source on the first rim thus has
weight $n/N$ and one on the second has weight $m/N$.

Equation~\eqref{small:weak} holds in the dual of
$\operatorname{Dom}H$ with graph norm $\|H\varphi\|_2$.
Each $C_i$ maps the lower $L^2$ into that dual and intertwines
the rotations of the two disks. For the drift one uses
\[
 B_{\mathbf b}^*\varphi
  =-\mathbf b\cdot\nabla\varphi
     -(\operatorname{div}\mathbf b+\mathbf b\cdot\nabla W)\varphi .
\]
The same-rim differences of $\mathbf b$ cancel the cotangent
poles, giving the graph to $L^2$ estimate of
\cite[\S5.1]{Sewing}. At fixed counts the lift of
Section~\ref{sec:round} therefore permits coefficient comparison
in \eqref{small:weak}, including time differentiation. Its
diagonal coefficients agree with those in
\eqref{small:expansion} after multiplication by $h$. Indeed
the uniform remainder there gives an $L^2(\nu)$ remainder
since $h\in L^2(\nu)$, and the two expansions are unique.
In particular the round orders are real. We can compare
coefficients in the Hilbert space and recover continuous
identities at distinct angles.

\subsection{Two derivatives of the disk test}

On the first disk write
\begin{equation}\label{small:notation}
 y_j=\ep^{-\ii u_j},\qquad
 D_r=\ii\sum_j y_j^r\partial_{u_j},\qquad
 J_u=D_2g(u),\qquad S_u=\sum_j y_j^2 .
\end{equation}
Use the corresponding definitions with $v$ on the second
disk. Empty sums vanish. The subscript of $J_u$ identifies
the whole list and its record.

\begin{lemma}\label{small:disk}
At distinct switches $g$ is smooth and satisfies
\begin{equation}\label{small:tip}
 A_i g=0,\qquad
 A_i=3\partial_{u_i}^2+
     \sum_{j\ne i}\cot\!\left(\frac{u_j-u_i}{2}\right)
                              \partial_{u_j}.
\end{equation}
We have $D_1 g=0$. For $n>0$ we have $hJ_u\in L^2(\nu_n)$
and, with single-rim normalization,
\begin{equation}\label{small:J}
       (H_n-2)hJ_u=\sum_i C_i h_{\rm low}J_{\rm low}
\end{equation}
in the graph dual. The lower functions use the deleted records.
\end{lemma}

\begin{proof}
Leave the opposite rim wholly closed and unmarked. The individual
switch equations of \cite[Proposition~4.1]{Sewing} give
\eqref{small:tip} in distributions. Indeed test in the interior
of the chamber and integrate in time against a translate of a
smooth compactly supported function of integral one. Move
all derivatives onto the tests. As the translate goes to
infinity, \eqref{small:constant} makes the time derivative
vanish, and the regular kernels tend to zero. Interior elliptic
regularity for the sum of the $A_i$ gives smoothness.

We need derivatives that also control the sources on collision
faces. For a near-identity analytic change of angle $\chi$ put
$G_\chi=h\,g(\chi(u))$, with the same map at every switch.
At order zero the transported weak equation of
Section~\ref{sec:maps} reads
\begin{equation}\label{small:motion}
 H_n G_\chi=B_{\mathbf r}G_\chi+\sum_i C_iG_{\chi,{\rm low}} .
\end{equation}
The time operator kills the constant coefficient, and the only
kernel remaining is the cotangent. More explicitly, if
$a_i=\chi'(u_i)$, the regular vector in this equation is
\[
 r_j=-\frac3n\frac{\chi''(u_j)}{a_j}
 +\frac1n\sum_{i\ne j}
 \left[
 \frac{a_i^2}{a_j}\cot\!\left(\frac{\chi(u_j)-\chi(u_i)}2\right)
       -\cot\!\left(\frac{u_j-u_i}2\right)\right].
\]
The map identity and its strong $L^2$ differentiability apply
at the origin of the lift, for the full list and for every
deletion, since the identity circle has an admissible
neighborhood there. In particular we can differentiate the
lower data before applying $C_i$.

Take the velocity $\ii\ep^{-\ii r u}$ for $r=1,2$ by complex
linearity from two real motions. The derivative of $G_\chi$
is $hD_rg$ in $L^2$, as is seen first on compact subsets of
the interior. At the identity $\mathbf r=0$ and its derivatives
in the two directions are
\begin{align*}
 \dot r_j^{(1)}
   &=\ii\left(y_j+\frac2n\sum_i y_i\right),\\
 \dot r_j^{(2)}
   &=\ii\left(2y_j^2+\frac6n y_j\sum_i y_i
                           +\frac4n\sum_i y_i^2\right).
\end{align*}
Indeed $\cot((u_j-u_i)/2)=\ii(y_i+y_j)/(y_i-y_j)$.
The off-diagonal summands after differentiation, without
$\ii/n$, are $2y_i+y_j$ and $4y_i^2+6y_i y_j+2y_j^2$.
Their diagonal continuations are exactly the contributions
$3r^2y_j^r$ of the $\chi''$ term.

For a field $\mathbf w$ acting by a common change of angle,
$B_{\mathbf w}(hg)$ is the weak derivative of this pullback.
A common rotation kills $g$. The first variation of
\eqref{small:motion} thus gives
\[
 (H_n-1)hD_1g=\sum_i C_i h_{\rm low}D_1g_{\rm low}.
\]
By the angular spectrum of Section~\ref{sec:round}
the lowest eigenvalue of $H_n$ at rotation frequency $-\ell$
is
\begin{equation}\label{small:energy}
                 E_n(\ell)=\frac{n^2-1}{12}+\frac{3\ell^2}{n^2}.
\end{equation}
In fact, for descending frequencies $p_j$ with sum $-\ell$,
the quadratic term is $(3/n)\sum p_j^2$ and the remaining
frequency term $(2/n)\sum_{i<j}(p_i-p_j)$ is nonnegative.
Equality in the lower bound requires every $p_j=-\ell/n$.
This choice is allowed on the labelled chamber, in the
corresponding cyclic character, and gives the single eigenline
spanned by $\exp(-\ii\ell\sum_j u_j/n)$.

Since $D_1g$ has frequency $-1$, $E_n(1)>1$ for $n\ge4$
and the lower functions vanish at counts zero and two,
induction gives $D_1g=0$. Here and below a homogeneous
graph-dual equation can be tested against every eigenfunction
of $H_n$. For the velocity with $r=2$ the term
proportional to $y_j\sum_i y_i$ now vanishes as well.
Indeed multiplying a vector field by a smooth symmetric
factor multiplies its weak derivative operator $B$ on the
left by that factor, by the transpose formula. The remaining
term is $2hD_2g$, giving \eqref{small:J}.
\end{proof}

\subsection{Excluding spin one at order one and forcing spin two}

\begin{proposition}\label{small:spin}
For the round private test, every term of order $\lambda\le2$
has $|\ell|\le\lambda$. The order-one terms of spin $\pm1$
vanish. Write the entire term of order two and spin $+2$ as
$\ep^{-2T+2\ii\theta}P(T)$, so $P$ is a polynomial with
angular coefficients. It is zero for an empty list on either
rim. For $N>0$ it satisfies
\begin{align}
 (\partial_T+H-2)hP
     &= h\,\mathcal R+\sum_i C_i h_{\rm low}P_{\rm low},
                                             \label{small:P}\\
 \mathcal R
     &=\frac2N\bigl(S_u g(u)J_v+J_u S_v g(v)\bigr).
                                             \label{small:force}
\end{align}
Here $\partial_T$ acts on the polynomial and the lower
polynomials are for the same order and spin after deletion.
The opposite spin obeys the complex conjugate equation.
\end{proposition}

\begin{proof}
With two nonempty lists the lowest energy at spin $\ell$ is
\[
           \frac nN E_n(\ell)+\frac mN E_m(\ell).
\]
Over positive even counts this is at least one for $|\ell|=1$,
with equality only at $n=m=2$. For $|\ell|=2$ it is at least
two, with equality only at $n=m=4$. Both statements follow
from \eqref{small:energy} by checking counts two and four,
since the constant part is already greater than two at count
six and above. The energy is strictly greater than two for
$|\ell|>2$.

The same-rim regular kernel is independent of the twist.
The opposite-rim kernel of \cite[\S4, (4.1)--(4.3)]{Sewing} is
\[
      2\sum_{k\ge1}\frac{\sin(kx)}{\sinh(kT)}
       =4\sum_{k\ge1}\sum_{a\ge0}
                        \ep^{-(2a+1)kT}\sin(kx).
\]
Thus a drift term of integer order $j\ge1$ changes spin by
at most $j$. Start with the zero-switch law, which is independent
of twist. Induct over the locally finite orders through two
and, at a given order, over the counts including all deletions.
For $|\ell|>\lambda$ the induction kills every source in
\eqref{small:weak}. If there were a nonzero polynomial its
highest coefficient after multiplication by $h$ would be an
eigenvector of $H$ of energy $\lambda$ at that spin, excluded
by the lower bounds. This proves the first assertion.

To track the sign and size of the remaining sources, consider
one opposite pair $u_i,v_j$. A tip at $u_i$ sees the derivative
$-\partial_{v_j}$ on the upper rim. A tip there sees the
negative of the same kernel and the derivative $\partial_{u_i}$.
Consequently at order $k$ and spin $k$ the pair contributes,
before multiplication by $h$, the operator
\[
          \frac{2\ii}{N}\ep^{-\ii k(u_i+v_j)}
                         (\partial_{u_i}+\partial_{v_j}).
\]
This uses the $\ep^{\ii k\theta}$ part of
$-4\sin(k(\theta-v_j-u_i))/N$.

At order one and spin one the only possible drift source is
this operator with $k=1$ summed over pairs and applied to
$g(u)g(v)$. It vanishes by $D_1g=0$ on each disk. At
$n=m=2$ the deleted tests have no spin one. A polynomial
solution of the homogeneous equation after conjugation must
be constant in $T$ and take values in the energy-one
eigenspace. Indeed projection on each eigenline gives a
scalar first-order equation with constant coefficient. Thus
the unweighted coefficient has the form
\begin{equation}\label{small:apparent}
     C\exp\left(-\frac{\ii}{2}
                   \left(\sum_i u_i+\sum_j v_j\right)\right)
       \ep^{W/3}.
\end{equation}
This identity holds at every distinct configuration by
Lemma~\ref{small:minor}. Keep the second rim fixed and shrink
the closed gap of the first. The modulus in
\eqref{small:apparent} is comparable to $|C|\ve^{1/3}$.
The all-open comparison has no spin one, so
Lemma~\ref{small:gap} implies $C=0$. At higher counts the
same induction removes the lower sources and the energy
is strictly greater than one. Conjugation gives the other sign.

Finally a shift of order one into spin two at order two
would require spin at least one at order one. Those terms
are now absent. The only remaining drift source comes from
$k=2$ acting on the constant term. Summing the displayed
pair operator gives precisely \eqref{small:force}.
Substitution in \eqref{small:weak}, differentiating also the
factor $\ep^{-2T}$, gives \eqref{small:P}.
\end{proof}
\section{The spin-two resonance at four switches}\label{sec:resonance}

For the round annulus write \(T\) for the modulus itself. We use the
disk angles \(u,v\) of Section~\ref{sec:small}, so the cylinder angles
are \(u,\theta-v\). Denote by \(P(T)\) the polynomial multiplying
\(\ep^{-2T+2\ii\theta}\) in the expansion of the terminal probability
\(F\). Its coefficients depend on the two records and their angles.
Recall the single-disk quantities
\[
 y_j=\ep^{-\ii u_j},\qquad
 S_u=\sum_j y_j^2,\qquad
 J_u=D_2g(u)=\ii\sum_j y_j^2\partial_{u_j}g(u)
\]
and use the same convention on the other disk. On a rim without
switches we put \(J=0\).

\begin{proposition}[Round logarithmic coefficient]\label{resonance:round}
For every pair of private terminal records of Section~\ref{sec:small}
with distinct switches on each rim,
\begin{equation}\label{resonance:slope}
 P(T)=P(0)+\frac25 T J_u J_v .
\end{equation}
Here \(P(0)\) means the constant coefficient of the polynomial.
For real tests the polynomial multiplying \(\ep^{-2T-2\ii\theta}\)
is \(\overline{P(T)}\). There is an absolute bound on \(|J_u|\) over the disk
records, independent of the number and separation of their switches.
\end{proposition}

The only pair of positive counts at which the homogeneous equation
can have energy two in this spin is \((4,4)\). We will construct a
particular solution on the entire range \(n,m\le4\). Its boundary
values at smaller counts are essential. Even a disk with just two
switches contributes to the forcing on the other disk. At four
switches we obtain the required correction by differentiating two
functions which coincide at a parameter value, but whose degrees
of homogeneity have different derivatives there. The parameter
occurs only in an auxiliary differential equation. The percolation
law stays fixed throughout.

\subsection{A correction on one disk}

For a switch \(i\) let
\[
 A_i=3\partial_{u_i}^2+
     \sum_{j\ne i}\cot\!\left(\frac{u_j-u_i}{2}\right)\partial_{u_j}.
\]
The disk equation \(A_i g=0\) is the constant-order equation from
Section~\ref{sec:small}, using the individual evolutions of
\cite[Proposition~4.1]{Sewing}.

\begin{lemma}\label{resonance:correction}
For \(n=2,4\) there is a bounded function \(p(u)\), smooth at distinct
switches, with \(p(u+\phi)=\ep^{-2\ii\phi}p(u)\) under common rotation,
such that for each \(i\)
\begin{equation}\label{resonance:tip}
 (A_i+2)p=\frac25 J_u-2y_i^2g,\qquad (A_i+2)J_u=0 .
\end{equation}
At each isolated collision, both \(p\) and \(J_u\) have the values
of the corresponding functions of the reduced test, with \(p=0\)
at zero switches.
\end{lemma}

\begin{proof}
Write \(\partial_i\) for differentiation in \(y_i\), so that
\(\partial_{u_i}=-\ii y_i\partial_i\), and put
\(E=\sum_j y_j\partial_j\), \(R=\sum_j\partial_j\).
For \(a\) near zero let \(k=6/(1+2a)\) and define
\begin{align*}
 B_i(a)&=\frac{k}{2}\partial_i^2+
   \sum_{j\ne i}\left(\frac{2}{y_j-y_i}\partial_j-
                      \frac{2a}{(y_j-y_i)^2}\right),\\
 D(a)&=\sum_j(y_j^3\partial_j+3a y_j^2).
\end{align*}
In particular \(D(0)g=J_u\). Substitution of the cotangent gives
\begin{equation}\label{resonance:A}
 A_i=-E-2y_i R-y_i^2 B_i(0).
\end{equation}
These identities first make sense on the real chamber by the chain
rule. We use local holomorphic extensions below.

Set \(d_{ij}=y_i-y_j\) within this calculation, a complex difference.
At two switches \(g\) is constant and \(J_u=0\). Take
\[
 p=\tfrac15 d_{12}^2 g.
\]
In \(B_i(0)d_{12}^2\) the second derivative gives \(6\) and the drift
gives \(4\). Thus \eqref{resonance:A} proves \eqref{resonance:tip}.
The square tends to zero at both faces of the two-switch chamber.

\paragraph{The four-point equation.}
Label the four switches cyclically and put
\[
 B=d_{13}d_{24},\qquad x=\frac{d_{12}d_{34}}{B},\qquad
 1-x=\frac{d_{14}d_{23}}{B}.
\]
Here \(0<x<1\). Rotation invariance and \(D_1 g=0\) from
Section~\ref{sec:small}, together with the conjugate identity for
the real function \(g\), give invariance under the disk M\"obius
group. Indeed the constant, sine and cosine angular fields span
its real Lie algebra. The first three boundary points fix a M\"obius
coordinate and the fourth is determined by \(x\), so \(g=f_0(x)\).

Let \(g_0,g_1\) be the disk verdicts for the two possible partitions
of the open terminals, indexed by the respective limits \(x=0,1\).
To identify them, shrink one gap with the other gaps bounded below.
A disappearing open run is isolated, since a connection requires a
fair arm to fixed distance. Across a disappearing closed run, open
crossings of disjoint half-annuli join the two neighbours with
probability tending to one. These are the local estimates of
\cite[Lemma~3.3]{Sewing}, applied in a disk collar. Make the exterior
identifications after this update, as in
\cite[Proposition~4.4]{Sewing}. The two opposite gaps \(12,34\)
give the same verdict \(g_0\), and \(23,14\) give \(g_1\).
Since \(g\) depends only on \(x\), these are the limits of \(f_0\)
at the endpoints.

With consistent local powers put
\[
 V=(d_{12}d_{34})^{-2a},\qquad G_a=V f_a(x).
\]
We choose \(f_a\) to solve
\begin{equation}\label{resonance:ode}
 \frac{k}{2}f_a''+
 \left(\frac{2-2ka}{x}-\frac{2}{1-x}\right)f_a'
 -\frac{2a}{(1-x)^2}f_a=0 .
\end{equation}
Then \(B_i(a)G_a=0\) at every tip. To see the reduction, divide
\(B_1(a)(V f)\) by \(V(\partial_1x)^2\). We have
\begin{align*}
 \partial_1 x&=\frac{x d_{23}}{d_{12}d_{13}},\qquad
 \partial_1^2 x=-\frac{2\partial_1x}{d_{13}},\\
 \frac{B_1(a)V}{V}
 &=\frac{a[k(1+2a)-6]}{d_{12}^2}
    -\frac{2a d_{34}^2}{d_{13}^2d_{14}^2}.
\end{align*}
The first fraction in the last expression vanishes and
\(\partial_1x=(1-x)d_{34}/(d_{13}d_{14})\).
For the coefficient of \(f'\) the other-site drift gives
\[
 \frac{1}{(\partial_1x)^2}\sum_{j\ne1}\frac{2\partial_jx}{y_j-y_1}
 =\frac2x-\frac2{1-x}+\frac{6d_{12}}{x d_{23}} .
\]
The terms involving \(\partial_1^2 x\) and \(\partial_1 V\) add
\(-k(d_{12}+2a d_{13})/(x d_{23})\), leaving the indicated
first derivative in \eqref{resonance:ode}. The double transpositions
preserve \(x\) and preserve the prefactor up to a constant phase.
They send \(1\) to each of the other three indices.

At \(a=0\) we have \(Rg=Eg=0\) by the cross ratio formula. Hence
\(A_i g=0\) and \eqref{resonance:A} give precisely
\eqref{resonance:ode} for \(f_0\), with
\begin{equation}\label{resonance:cardy}
 f_0'(x)=K[x(1-x)]^{-2/3},\qquad
 K=\frac{g_1-g_0}{\int_0^1 [s(1-s)]^{-2/3}\,\dd s}.
\end{equation}
In particular \(f_0\) extends analytically about each interior point.
For nearby \(a\) prescribe \(f_a,f_a'\) at \(1/2\) to agree with
\(f_0,f_0'\) there. Analytic dependence for linear ordinary
differential equations gives the family on \(0<x<1\).

\paragraph{Two functions agreeing at \(a=0\).}
Set \(J_a=D(a)G_a\). The four-point equation implies
\begin{equation}\label{resonance:comm}
 B_i(a)J_a=(3k-8)aG_a .
\end{equation}
In fact the three operators
\(\sum_j (w(y_j)\partial_j+a w'(y_j))\), for \(w=1,y,y^2\),
annihilate \(G_a\). The cross ratio is invariant under all three
vector fields, and differentiating \(V\) cancels the multiplication
terms. Translate the coordinates by a fixed constant so that
\(y_i=0\) at the evaluation point. The change in \(D(a)\) is a
linear combination of those three annihilators, and \(B_i(a)\)
is translation invariant. In \([B_i(a),D(a)]\) at this point the
second derivative contributes \(3ka\) from \(3ay_i^2\).
For \(j\ne i\) the commutator at site \(j\) is
\[
 \left[\frac2{y_j}\partial_j-\frac{2a}{y_j^2},
                     y_j^3\partial_j+3a y_j^2\right]
 =8(y_j\partial_j+a).
\]
Terms from differentiating the drift and potential by \(y_i^3\partial_i\)
vanish at \(y_i=0\). The dilation identity on \(G_a\) makes the sum
of the other-site contributions \(-8aG_a\), proving
\eqref{resonance:comm}. Also \(RJ_a=0\), since \([R,D(a)]\)
is three times the annihilator for \(w=y^2\).

For the second function use
\[
 \Delta=\prod_{i<j}d_{ij}=B^3x(1-x),\qquad
 B_i(a)\Delta^{2/k}=0 .
\]
Indeed, after dividing \(B_i(a)\Delta^\lambda\) by \(\Delta^\lambda\),
the coefficient of each \(d_{ij}^{-2}\) is
\((k/2)\lambda(\lambda-1)+2\lambda-2a\).
For each unordered pair \(j,l\ne i\), \(j\ne l\), that of
\(1/(d_{ij}d_{il})\) is \(k\lambda^2-2\lambda\).
Both vanish for \(\lambda=2/k\).

Direct differentiation gives
\begin{equation}\label{resonance:J}
 J_a=V\left[a(d_{12}^2+d_{34}^2)f_a+
                      Bx(1-x)f_a'\right].
\end{equation}
Here \(\sum_j y_j^3\partial_j x=x d_{14}d_{23}\), while each pair
in the prefactor contributes
\(a[3(y_i^2+y_j^2)-2(y_i^2+y_i y_j+y_j^2)]=a d_{ij}^2\).
By \eqref{resonance:cardy},
\[
 J_0=J_u=KB[x(1-x)]^{1/3}=K\Delta^{1/3}.
\]
We choose \(\log(d_{12}d_{34})=\log B+\log x\) and
\(\log\Delta=3\log B+\log(x(1-x))\), using the real logarithms
of the positive factors. It follows from \eqref{resonance:A}
and \eqref{resonance:comm} that \((A_i+2)J_u=0\), since
\(J_u\) is translation invariant and homogeneous of degree two.

\paragraph{Normalization of the derivative.}
Define
\begin{equation}\label{resonance:p}
 P_*=\frac15\left.\partial_a\big(J_a-K\Delta^{2/k}\big)\right|_{a=0},
 \qquad
 p=P_*+\frac25 J_u L,\qquad L=\sum_j\log y_j .
\end{equation}
Choose the local logarithms so that \(L=2\ii\arg B\) on the
circle. This is possible since \(B^2/\prod_j y_j\) is positive
there. The equality at zero cancels the derivative of the operator
\(B_i(a)\) when we differentiate the difference of its two equations.
As \(3k-8=10\) at zero, \eqref{resonance:comm} gives
\[
 B_i(0)P_*=2g,\qquad RP_*=0,\qquad
 EP_*=2P_*-\frac85 J_u .
\]
The last formula uses the degrees \(2-4a\) of \(J_a\) and
\(12/k=2+4a\) of \(\Delta^{2/k}\). Since \(EL=4\), the second
term of \(p\) restores degree two. By \eqref{resonance:A},
\[
 (A_i+2)P_*=\frac85 J_u-2y_i^2g .
\]
The correction contributes through
\begin{align*}
 (A_i+2)(J_u L)
 &=J_u\sum_{j\ne i}\frac{y_i+y_j}{y_i-y_j}
                         -6y_i\partial_i J_u\\
 &=J_u\sum_{j\ne i}\frac{y_i+y_j-2y_i}{y_i-y_j}=-3J_u ,
\end{align*}
where the second line uses \(J_u=K\Delta^{1/3}\).
The coefficient of \(J_u\) is therefore \(8/5-6/5=2/5\),
as in \eqref{resonance:tip}.

\paragraph{Boundedness and all four traces.}
On the real chamber \eqref{resonance:p} becomes
\begin{equation}\label{resonance:explicit}
\begin{aligned}
 5p={}&(d_{12}^2+d_{34}^2)g+
       Bx(1-x)\left.\partial_a f_a'(x)\right|_{a=0}\\
     &+J_u\left[-4\log|B|-2\log x-\frac23\log(x(1-x))\right].
\end{aligned}
\end{equation}
Indeed the imaginary part of \(-4\log B\) cancels \(2L\).
This expression is single valued and has the claimed rotation
character. The logarithmic terms are bounded even when \(B\)
and \(x(1-x)\) both approach zero, by the factors \(B\) and
\([x(1-x)]^{1/3}\) in \(J_u\). At any isolated collision these
terms and \(J_u\) itself vanish in the limit.

The indicial powers of \eqref{resonance:ode} are
\(0,1-4/k+4a\) at \(x=0\) and \(-2a,2/k\) at \(x=1\).
For example at one the indicial equation is
\((k/2)\lambda(\lambda-1)+2\lambda-2a=0\).
Both differences stay away from integers for \(a\) near zero.
The two Frobenius solutions at each end are thus powers times
convergent series starting at \(1\), analytic in \(a\). Indeed the
recursion has nonzero denominators growing quadratically, uniformly
for small \(a\), and matching the two solutions to interior Cauchy
data gives analytic coefficients by the nonzero Wronskian.

At zero the positive power stays bounded away from zero, so the
extra logarithm upon differentiation is harmless. At one write
\(s=1-x\). The leading term is \(c(a)s^{-2a}(1+O(s))\) with
\(c(0)=g_1\). Differentiating its power in \(x\) gives
\(2a s^{-2a-1}\). The second power at this end stays positive.
Consequently
\[
 x(1-x)\left.\partial_a f_a'(x)\right|_{a=0}
   \longrightarrow
   \begin{cases}
    0 & (x\downarrow0),\\
    2g_1 & (x\uparrow1).
   \end{cases}
\]
This also bounds the middle term of \eqref{resonance:explicit}
at simultaneous collisions.

If \(d_{12}\) or \(d_{34}\) vanishes alone, the surviving square
in \eqref{resonance:explicit} multiplies \(g_0\).
On either of the other faces the derivative contributes \(2Bg_1\),
and
\[
 d_{12}^2+d_{34}^2+2B=
 \begin{cases}
 d_{14}^2 & (y_2=y_3),\\
 d_{23}^2 & (y_1=y_4).
 \end{cases}
\]
Thus on each face \(p\) agrees with the two-switch formula for the
reduced verdict. This proves the lemma.
\end{proof}

\subsection{The two-rim equation and its boundary terms}

We prove Proposition~\ref{resonance:round}. For positive \(N=n+m\)
write \(h=h_n h_m\) for the product weight and
\(H=(nH_n+mH_m)/N\) for the angular operator, omitting empty
factors. Use the coefficient equation from Section~\ref{sec:small},
\begin{align}
 (\partial_T+H-2)hP
  &=h\mathcal S+\sum_i C_i h_{\mathrm{low}} P_i,
       \label{resonance:weak}\\
 \mathcal S
  &=\frac{2}{N}\big(S_u g(u)J_v+J_u S_v g(v)\big).
       \label{resonance:source}
\end{align}
Here \(i\) ranges over cyclic gaps and \(P_i\) is the polynomial
of the reduced test. On an empty rim rotation excludes the spin
under consideration, so \(P=0\) whenever \(nm=0\).

For \(n,m\in\{0,2,4\}\) consider
\begin{equation}\label{resonance:particular}
 P^{\mathrm{part}}(T)=p(u)J_v+J_u p(v)+\frac25 T J_uJ_v .
\end{equation}
We first verify \eqref{resonance:weak} on this range for \(N>0\). In the
interior let \(A\) be the sum of the \(A_i\) over all tips of both
rims divided by \(N\). Before conjugation the equation reads
\(\partial_T P=(A+2)P+\mathcal S\).
By Lemma~\ref{resonance:correction} we have
\begin{align*}
 (A+2)(p(u)J_v)&=\frac{2n}{5N}J_uJ_v-\frac2N S_u g(u)J_v,\\
 (A+2)(J_u p(v))&=\frac{2m}{5N}J_uJ_v-\frac2N J_u S_v g(v),\\
 (A+2)(J_uJ_v)&=0 .
\end{align*}
The source cancels the two negative terms. The remaining sum
is \(+(2/5)J_uJ_v\), which fixes the sign of the \(T\)-term.
At an isolated collision \eqref{resonance:particular} reduces to
the same expression on the smaller chamber.

For completeness, these traces give the entire boundary term in
\eqref{resonance:weak}. We use the cutoff of
\cite[proof of Lemma~5.3]{Sphere} in the two-rim normalization of
\cite[\S5.1, (5.6)--(5.8)]{Sewing}.
On compact \(T\)-intervals both the unweighted particular solution
and its interior source are bounded. Multiply an angular core test
\(\varphi\) by a factor \(\chi(\delta/\ve)\) for each cyclic gap
\(\delta\), with \(\chi\) rising smoothly from zero to one between
\(1\) and \(2\). After moving \(H\) to the test, the leading terms
of \(-H\) on the cutoff at one isolated gap are
\[
 \frac6N\left(\frac{\chi''(\delta/\ve)}{\ve^2}
                 +\frac{4\chi'(\delta/\ve)}{3\ve\delta}\right).
\]
Write \(s\) for the midpoint and \(w\) for the survivors. The
leading measure \(h\,\dd\nu\) in these coordinates is
\[
 \delta\,\dd\delta\,\dd s\, h_{\mathrm{low}}\,\dd\nu_{\mathrm{low}}
 \prod_j |\ep^{\ii s}-\ep^{\ii w_j}|^2 ,
\]
with the product restricted to the affected rim. The midpoint
change has unit Jacobian. Integration in \(\delta\) gives
\((6/N)\int_0^\infty (r\chi''(r)+\frac43\chi'(r))\,\dd r=2/N\).
All other cutoff derivatives contribute \(O(\ve)\) away from
other faces. The trace is independent of \(s\), so the transpose
of the resulting slot operator is
\begin{equation}\label{resonance:slot}
 C_i^*\varphi(w)=\frac2N\int_{I_i(w)}
  \varphi(\iota_i(w,s))\prod_j|\ep^{\ii s}-\ep^{\ii w_j}|^2\,\dd s,
\end{equation}
where \(\iota_i\) inserts \(s\) twice in the prescribed interval
\(I_i(w)\). The two slots at count two each have the full circle
as insertion interval.

On a differentiated slab all other gaps are at least \(\ve\).
The second derivatives and singular drift cost \(O_N(\ve^{-2})\),
absorbed by the integral of \(\delta\,\dd\delta\). Requiring a
second gap at most \(\rho\) costs an additional factor \(O_N(\rho)\),
using gap coordinates with a largest gap omitted on each rim.
At two switches the two slabs are disjoint for small \(\ve\).
Taking \(\ve\downarrow0\) and then \(\rho\downarrow0\) proves the
weak identity without differentiating any boundary trace.

\subsection{Projection at resonance and extension to arbitrary counts}

Subtract \eqref{resonance:particular} from \(P\) for \(n,m\le4\).
The weighted particular solution lies in \(L^2(\nu)\) since
it is bounded before multiplication by \(h\) and
\(h^2\dd\nu=\ep^{2W/3}\dd^N x\) has finite mass at fixed counts.
Once all lower differences vanish, testing the weighted difference
against an eigenfunction of \(H\) of energy \(\lambda\) gives a
scalar polynomial \(c\) satisfying
\[
 c'(T)+(\lambda-2)c(T)=0.
\]
Thus only \(\lambda=2\) can contribute, and its coefficient is
constant in \(T\). By Section~\ref{sec:round} and the frequency
restriction of Section~\ref{sec:small}, the least energy of a
nonempty rim at angular frequency \(-2\) is
\[
 E_n(2)=\frac{n^2-1}{12}+\frac{12}{n^2}.
\]
It is \(13/4\) at two switches, \(2\) at four, and strictly greater
than \(2\) thereafter. The two-rim minimum is the weighted average.
For \((2,2)\), \((2,4)\) and \((4,2)\) the minimum exceeds two.
Starting from the empty-rim cases, induction in \(N\) and completeness
of the eigenbasis give \(P=P^{\mathrm{part}}\) at these three pairs.
At \((4,4)\) the weighted difference
may still contain a scalar multiple of
\(\exp(-\ii(\sum_j u_j+\sum_j v_j)/2)\), the product of the two
lowest characters. This freedom affects only \(P(0)\).

For the other count pairs with \(nm>0\), induct again in \(N\).
At least one count exceeds four. Thus \(H\) has no energy-two
eigenvector in this spin. The source \eqref{resonance:source} is
constant in \(T\), and each lower polynomial has degree at most
one by induction. A highest coefficient of degree greater than
one in \eqref{resonance:weak} would solve the homogeneous
energy-two equation and must vanish. Write \(P_1=[T]P\).
The only right-hand side for \((H-2)h P_1\) consists of the lower
linear coefficients with their slot operators.

To see that \(P_1=(2/5)J_uJ_v\) has exactly these data, recall
the single-rim weak identity from Section~\ref{sec:small},
\[
 (H_n-2)h_n J_u
   =\sum_{i\text{ on }u} C_i^{(n)}h_{n-2}J_{u,i},
\]
with \(J_{u,i}\) evaluated on the reduced test. Tensor it with
\(h_m J_v\) and multiply by \(n/N\). Add the corresponding identity
on \(v\) with weight \(m/N\). On tensor core tests the left side is
\((H-2)hJ_uJ_v\). On the right, \eqref{resonance:slot} gives
\(C_i=(n/N)C_i^{(n)}\) on the first factor and
\(C_i=(m/N)C_i^{(m)}\) on the second, with identity on the untouched
factor. After multiplication by \(2/5\) the right side therefore
agrees with that for \(P_1\). Testing the difference on every
eigenmode proves uniqueness. The identities hold pointwise at
distinct angles by coefficient continuity and interior smoothness
of the disk functions.

\paragraph{A fixed test for the uniform estimate.}
Fix four distinct switches on the second disk, with runs \(12\)
and \(34\) open. Flag these two terminals with a common private
demand that they connect, with no exterior join between them.
Then \(g_0=0\) and \(g_1=1\). By \eqref{resonance:cardy} and
\eqref{resonance:J}, \(J_v\ne0\). Pair any first record with this
fixed second record. For round unit disks take a fixed admissible
\(0<d<1\) in the uniform terminal estimate of
Section~\ref{sec:small}. A node product \(d^2\ep^{-T+\ii\theta}\)
replaces the round modulus by \(T-2\log d\). Hence the coefficient
of \(T\ep^{-2T+2\ii\theta}\) in that estimate is
\[
 d^4\,\frac25 J_uJ_v .
\]
Its uniform bound, divided by \(d^4(2/5)|J_v|\), gives the claimed
estimate for \(J_u\). This completes the proof of
Proposition~\ref{resonance:round}.
\section{The logarithmic partner at a separating circle}\label{sec:partner}

The coefficient computed in Section~\ref{sec:resonance} factors into
two derivatives with respect to terminal angles. We will identify
each operation with a change of the surface inside one of the two
caps. The terminal records are random, and their distribution must work for
two independently varied surfaces. Once we have such a distribution,
we can differentiate the product of the capped densities and read
off the nilpotent part of the dilation operator.

\subsection{The private coefficient and the stress}

Take two compact surfaces of arbitrary genus, possibly disconnected,
with one sewing disk on each side. Use critical independent triangular
sites and the intrinsic densities for framed marks. All blocks of
the prescribed exact partition are private and have at least two
marks. We include the empty partition. Write $X,Y$ for the two
pieces with their offsets $\alpha,\beta$, where
$0<|\alpha|,|\beta|<1$. With the marks clear of the extended closed
unit coordinate disks, write $K_b(X,Y)$ for the density at
\[
 zz'=t,\qquad t=\alpha\beta b,\qquad b=\ep^{-T+\ii\theta},\qquad T\ge0 .
\]
The mesh limit at each fixed smooth sewing precedes all variations
and limits in $T$. Write $g(X)$ for the density on the separately
capped surface, using the same mark frames.

We recall the one-circle conventions of
\cite[Theorems~4.1 and~5.1, \S\S5.1--5.2]{Hidden}. Let
$V_{\rho,\ell}$ be the finite private block of radial order $\rho$
and spin $\ell$, and $[X]_{\rho,\ell}$ the projection of $X$.
The coefficient of $\ep^{-\rho T+\ii\ell\theta}$, including its
polynomial in $T$, is
\begin{equation}\label{partner:polynomial}
 B\big(\exp(-T\mathcal N_{\rho,\ell})[X]_{\rho,\ell},
                         [Y]_{\rho,\ell}\big).
\end{equation}
Here $B$ is the perfect symmetric complex bilinear pairing given
by the constant coefficient of this polynomial. We pair different
grades orthogonally. The Virasoro modes have central charge zero,
$L_n^\top=L_{-n}$ and $\bL_n^\top=\bL_{-n}$. On this grade
\[
 H=L_0+\bL_0=\rho I+\mathcal N_{\rho,\ell},
 \qquad L_0-\bL_0=\ell I ,
\]
with $\mathcal N_{\rho,\ell}$ nilpotent. Projected physical caps
span each block. The pairing here allows every genus on both sides.

Let $\Omega$ be the empty spherical vacuum with $B(\Omega,\Omega)=1$
and put $\tau=L_{-2}\Omega$. Use the transition
\begin{equation}\label{partner:surgery}
 Z_s(z)=z(1-2s\alpha^2/z^2)^{1/2}
\end{equation}
on an empty ring in $X$, with the branch through the identity.
Keep the old exterior, and complete the inner side in the $Z_s$
coordinate. Denote the changed cap by $X_2(s)$. In the outward
coordinate $\zeta=\alpha/z$ this is the flow
$\zeta\mapsto\zeta(1-2s\zeta^2)^{-1/2}$ of
$\zeta^3\partial_\zeta$. On $Y$ use $\beta,z'$ and an independent
parameter $r$. Define
\begin{equation}\label{partner:ward}
 J(X)=\left.\partial_s g(X_2(s))\right|_{s=0}
      =B(\tau,[X]_{2,2}).
\end{equation}
The derivative is Wirtinger's $\partial_s$, holding $\bar s$ fixed.
For the second equality, the coefficient at $(0,0)$ is the product
of capped densities by \cite[\S4.2]{Surface}. Pairing with $\Omega$
therefore evaluates the capped density. Differentiate on $X$,
then transpose $L_2$ onto $\Omega$ by \cite[Theorem~5.1]{Hidden}.

\begin{theorem}[Logarithm in the full private block]\label{partner:thm}
In the setting above,
\begin{equation}\label{partner:coefficient}
 [b^2 T]K_b(X,Y)=\frac25 J(X)J(Y),\qquad
 [b^2 T^j]K_b(X,Y)=0\quad(j\ge2).
\end{equation}
Here $b^2$ means radial order two and spin $+2$. At spin $-2$
replace $b$ by $\bar b$ and take both reflected Ward derivatives.
Through order two there are no terms with $|\ell|>\rho$ and
there is no spin $1$ or $-1$ at order one.

On $V_{2,2}$ the entire nilpotent part $\mathcal N=\mathcal N_{2,2}$
has rank one and satisfies
\begin{equation}\label{partner:rank}
 -\mathcal N x=\frac25 B(\tau,x)\tau,\qquad \mathcal N^2=0 .
\end{equation}
For any cap $X$ with $J(X)\ne0$ put
$t_{\log}=-5[X]_{2,2}/J(X)$. Such caps exist, and
\begin{equation}\label{partner:state}
 (L_0-2)t_{\log}=\bL_0t_{\log}=\tau,\qquad
 L_2t_{\log}=-5\Omega,\qquad B(\tau,t_{\log})=-5 .
\end{equation}
Every other positive mode annihilates $t_{\log}$. Its pairing
with itself under propagation is
\[
 B(\ep^{-TH}t_{\log},t_{\log})
 =\ep^{-2T}\big(B(t_{\log},t_{\log})+10T\big).
\]
The reflected statements hold on $V_{2,-2}$.
\end{theorem}

The bulk coupling, usually denoted by $b$ and written here as
$b_{\rm bulk}$ to distinguish it from the sewing parameter, is
therefore $-5$. Vasseur, Gainutdinov, Jacobsen and Saleur
\cite[eqs.~(3), (6)--(8) and Table~I]{V} predicted this value.
For triangular sites Gandolfi
\cite[Proposition~10.5 and Theorem~14.1]{Gand} obtains a planar
partner from the product of the energy and a logarithmic scalar.
The normalization in \eqref{partner:state} also occurs in the
conditional square-bond calculation of \cite[\S12.5]{Sphere}.
Here four switches per rim calibrate the coefficient directly at
fixed site law, independently of that calculation.
The result concerns the state seen by the
private coefficients, including tests with handles. It leaves
room for additional semisimple states at the same grade and makes
no identification with a separately defined microscopic field
or choice of finite part.

\subsection{The deterministic change to round coordinates}

Fix two terminal records as in Section~\ref{sec:small}, with their
exterior joins and private demands. Write $A_b(R,S)$ for the
annular verdict averaged over the remaining fair sites in the
continuum law. Let $f_i$ be the centered disk charts of the two
records, $F_i=f_i^{-1}$ and $c_i=f_i'(0)>0$. The lists $u,v$
increase in their respective disk coordinates. In particular the
second list is reversed on passage to the common cylinder angles.
With $g$ now applied to a disk record, recall
\[
 J_u=\ii\sum_j\ep^{-2\ii u_j}\partial_{u_j}g(u),\qquad
 J_v=\ii\sum_j\ep^{-2\ii v_j}\partial_{v_j}g(v).
\]
The sum is zero on a constant rim. We claim that
\begin{equation}\label{partner:fixed}
 [b^2 T]A_b(R,S)=\frac25
       \big(\alpha^2c_1^2 J_u\big)\big(\beta^2c_2^2 J_v\big).
\end{equation}
The vanishing statements of Theorem~\ref{partner:thm} for
coefficients hold for these records as well.

Indeed, in the charts of Section~\ref{sec:lift} and
\cite[\S2.3]{Sewing}, the round parameter $Q$ and depth $M$ satisfy
\[
 Q=t c_1c_2\,a(t,\bar t),\qquad
 M=-\log|Q|=T-\log|\alpha\beta c_1c_2|-\log a(t,\bar t).
\]
Here $a$ is real analytic and positive with $a(0,0)=1$.
The changes of the two disk angles are real analytic in $t,\bar t$
and vanish at zero. Since $\arg Q=\arg t$, the spin-two monomial
in the round problem is $Q^2$.

The substitution at moving angles uses smoothness only
in the open chamber for the fixed pair of records. Each finite
round coefficient is smooth there. If there are no switches
there is no angular substitution. Otherwise average the
individual equations of \cite[Proposition~4.1]{Sewing} and test on
compact angular subsets of the open chamber. Test also against
smooth translates in $M$ and against the twist harmonics. Moving
derivatives to the tests permits termwise comparison by the
finite-order remainder of Section~\ref{sec:small}. Uniqueness of
exponential polynomials isolates each order and degree, since one
may choose the translate test with nonzero Laplace integral at
that order. The operator on a given coefficient has elliptic
angular principal part. The sources involve lower orders with
smooth kernel coefficients and the next higher polynomial degree
at the same order. Interior elliptic regularity, first in increasing
order and then in decreasing degree, gives the assertion.
Thus a Taylor expansion on a compact subchamber suffices.

A Taylor monomial of degree $k$ in $t,\bar t$ adds $k$ to the
order and changes the spin by at most $k$. This preserves
$|\ell|\le\rho$ through order two. The only lower orders that
could reach order two and spin two are zero and one. The constant
term $g(u)g(v)$ has no logarithm, and the order-one term of spin
one vanishes by Section~\ref{sec:small}. Hence only the term
$\frac25 Q^2 M J_uJ_v$ of Section~\ref{sec:resonance} contributes
to \eqref{partner:fixed}, with no higher power of $T$.

The first change of the angles could in principle give spin one
at order one from $g(u)g(v)$. In the Laurent formula of
\cite[\S\S2.2--2.3]{Sewing} the opposite disk enters as
$p_j(t/F_i(w))$, where $p_j$ is regular and vanishes at the origin.
Its first-order term is a multiple of $t/F_i(w)$, with at most
a simple pole at zero. The boundary displacement uses the negative
powers, their reflections and a constant. Thus its linear part
consists only of rotation and first harmonics, all of which
annihilate $g$ by Section~\ref{sec:small}. This proves the remaining
vanishing, also for the opposite spin.

For integration we use a separate estimate. The terminal minor
bound of Section~\ref{sec:small} gives the common finite expansion
and remainder for the already sewn records, uniformly in their
counts and gaps for fixed inner and outer bounds. A change from
the small positive offset product there to $\alpha\beta$ is a
fixed translation of depth and twist on a sufficiently late ray.
This avoids any need for uniform angular Taylor bounds as switches
approach each other.

\subsection{One product of exterior laws for both variations}

We need to compare the factors on the right of
\eqref{partner:fixed} with \eqref{partner:ward}. An integral for
a single scalar leaves the variation of the exterior laws
undetermined. We construct a common pair of measures,
keeping the two deformations independent throughout.

Choose the rings in \eqref{partner:surgery} strictly inside disks
protected from the exterior explorations. The transition moves
through an empty collar by analytic continuation of the flow and
its inverse on the intervening compact annulus, for sufficiently
small $s$. This is the change of ring in \cite[\S5.2]{Hidden}.
To track the cutoff explicitly, the new outward coordinate is
$\alpha/Z_s$. If we choose a new offset $\alpha'$, the corresponding
node coordinate is $(\alpha'/\alpha)Z_s$. The scale change cancels
the new offset in the plumbing. We may therefore use $Z_s Z'_r=t$
in the changed middle with the original $t=\alpha\beta b$.
The marked material stays fixed.

Let $R_s$ denote the disk record obtained from $R$ by this
transition, with labels and exterior joins unchanged. In the new
coordinate it is obtained by mapping the exterior of the ring by
$Z_s$ and filling the bounded inner component. Indeed $Z_s$ is
univalent outside a fixed small radius for sufficiently small $s$,
by the inverse $Z_{-s}$ on the corresponding overlap. At a rough
rim the arcs are transported as prime ends. All such disks have
common positive inner and finite outer bounds after shrinking the
parameter neighborhoods. Use $S_r$ for the second disk.

\begin{lemma}\label{partner:product}
For the fixed physical pair $X,Y$ there exist finite positive
measures $\mu_X,\mu_Y$ on the respective undeformed records such
that, for all sufficiently small $s,r$ and all sufficiently late
$T$ with arbitrary twist,
\begin{equation}\label{partner:mixture}
 K_b(X_2(s),Y_2(r))
    =\int A_b(R_s,S_r)\,\dd\mu_X(R)\,\dd\mu_Y(S).
\end{equation}
Each measure gives full mass to records with finitely many
switches, distinct whenever present.
\end{lemma}

\begin{proof}
We adapt the construction of \cite[\S\S7.1--7.3]{Sewing} for
one separating edge. Two features matter here. We include the
cap variations in the list of middle surfaces, and decide when
to restart the exposure on each side using only that side.

\paragraph{A finite list of middle surfaces.}
Take fixed radii
\[
 \max(|\alpha|,|\beta|)<a<r_0<v_*<v_0<u_0<R_0<1
\]
on each side. Start with the exterior down to radius $R_0$, peel
to $u_0$ and reserve the interval from $u_0$ to $v_0$ for further
trials, keeping the disk of radius $v_*$ protected. Place each
transition ring below $a$ and above the corresponding offset
modulus, with a buffered overlap.
First choose $|s|,|r|$ small so that the transitions and their
inverses are defined on these overlaps, then take $|t|$ small
enough that the two rings are disjoint in the sewn middle.

For a finite list of triples $(b,s,r)$ take one common exterior
mesh on each physical piece and a middle for each triple. The
middle extends to a sphere by completing the two disks with
their changed coordinates and plumbing in the interior. The two
old coordinate bands about radius $r_0$ are disjoint and persist
a little below the cuts. Prescribe both developments there by
\cite[Lemma~2.1]{Surface}, matching to the exterior grids on the
corresponding bands. The lemma permits overlapping planar
images of disjoint patches. Thus the same exterior sites can be
used for every triple, even though the middle surfaces depend
on all three parameters. Cut along lattice cycles in the bands.
All exterior exposures stay clear of the cuts.

\paragraph{The two marginal exposures.}
On either exterior require the necessary short open arms from
the marks in disjoint small mark disks. Weight by the reciprocal
one-arm normalizers and the frame factors. As in
\cite[\S7.2]{Sewing}, necessity uses the absence of singletons,
and the one-arm ratios bound the total weighted mass uniformly
for the fixed pieces. The two exterior site sets are disjoint
and these weights factor. At every fixed accuracy and mesh the
weighted histories therefore have a product law. Keep on each
side the actual partition of the marks and open terminals,
including marked components already completed. After the annular
experiment join the two exposed relations with its terminal
partition and test the resulting relation on the marks. This
last test includes the inequalities between the two pieces.
In particular we never condition either marginal on joint success.

Apply the peeling of \cite[Lemma~7.2]{Sewing} separately on the
two sides. The first count $n^0$ on either side has weighted
tail bounded by $C\exp(-c k^2)$ for $n^0\ge k$, using one fixed
buffered band. Given the histories, all remaining sites are
independent and fair. At fixed count and positive gap cutoffs,
the conditional comparison of \cite[Lemma~7.3]{Sewing} is uniform
on the finite list. We detail why the altered middle is allowed.
At fixed approximation of the developments, take any kernel
subsequence of the two caps, recording the angles and finite
labels as well. On the two unchanged overlaps the centered
charts and inverses converge smoothly on compact subsets.
Proposition~3.1 of \cite{Sewing} applies with the uniformization
of the \emph{actual} middle at this accuracy, including its finite
set of cone points. The compact annuli can be identified by
interpolating the chart changes to the identity inside the
overlaps. They then have smoothly converging complex structures
with both abstract rim coordinates fixed near the boundaries.
The Dirichlet solution with boundary values zero and one, its
energy and a locally normalized harmonic conjugate give convergence
of the modulus and angles. On improving the developments the
same argument yields the prescribed middle with disks $R_s,S_r$.
Thus a discrepancy bounded away from zero would persist along
a kernel subsequence with the same limiting round data and
separated switches, contrary to continuity of the annular law.
This proves the comparison with mesh limit first and chart
improvement second. Only finitely many terminal partitions enter
at bounded counts, so the error holds in total variation.

\paragraph{Keeping separated records without coupling the sides.}
Enumerate a countable dense list of triples in the indicated real
parameter range, treating complex parameters by their real and
imaginary parts. At stage $j$ use the first $j$ triples and require
errors below $1/j$ in the physical densities and the conditional
comparison, the latter for counts at most $j$ per side and gaps
at least $1/j$. Require also that changing switch vertices to edge
midpoints changes each gap by less than $1/j$. These are fixed
requirements when choosing chart accuracy and then mesh, by the
comparison and the vanishing cell diameter in
\cite[\S\S3.2 and~7.1]{Sewing}.

Work on one side at a fixed first count, with $K=\max(1,n^0)$.
Keep the inverse chart in compact convergence, a first angle,
successive gaps, colors, labels and the exposed relation.
Allowing gaps to vanish gives compact closure, by the two
radius bounds and normal families. The minimum gap, set to
$2\pi$ for a constant rim, is continuous on each such space.
Take a weak limit along a subsequence of these finite measures.
At positive continuity levels for the limiting minimum gap the
restrictions above the level converge weakly. Let the levels
decrease to zero slowly in successive blocks of indices. We may
ensure that the thresholds $\gamma_j$ satisfy
\[
 \gamma_j\ge 2/j,\qquad \gamma_j\longrightarrow0
\]
and that the kept measures converge to the restriction of the
limit to positive gaps. Indeed one can impose accuracy $1/m$ on
the first $m$ members of a dense family of continuous tests at
level $m$ before advancing the level. The midpoint change still
leaves gaps at least $1/j$.

On a rejected history restart on that side, advancing to the
next protected radius in steps $(u_0-v_0)/K$. If the count does
not drop, discard the history. The failure mass tends to zero
also for these moving thresholds. In the proof of
\cite[Lemma~7.2]{Sewing} the small gap is cut off by a crosscut
of length $O((\log(1/\gamma_j))^{-1/2})$ in the grid plane.
Survival without a drop sends an arm on fresh sites from a
covering disk, determined by the old transcript, to a distance
bounded below for fixed $K$. Enlarge this disk first to any
fixed small radius, take the mesh limit superior, then let that
radius tend to zero in the crossing bound. This gives vanishing
failure mass uniformly in the old history. At the new count
repeat the extraction and the choice of levels. There are at
most $K$ successful reductions, and no trial reaches $v_*$.

Take common diagonal subsequences for both sides, all first
counts and the finitely many trials at each count. The thresholds
are deterministic, and every decision on a sample uses only
the corresponding marginal history. Hence the joint retained
measures at fixed counts are products. They converge to products
of their weak limits by bounded mass and compactness. The first
count tails permit summation, giving the measures in the lemma
with zero mass on collisions. On every listed triple the
integrands are bounded and continuous at the retained limits.
For the continuity of the changed disk charts see the construction
immediately below. The uniform comparisons therefore prove
\eqref{partner:mixture} on the list. Continuity of the physical
density and bounded convergence on the right extend the equality
to the whole range.
\end{proof}

\subsection{The Ward derivative of a disk record}

Write $g_s(R)$ for the verdict when $R_s$ is filled by its own
disk, keeping all old terminal labels. We show
\begin{equation}\label{partner:recordward}
 \left.\partial_s g_s(R)\right|_{s=0}=\alpha^2 c_1^2 J_u .
\end{equation}
We need continuity in the records and a bound on the derivative
at small nonzero parameters too.

\paragraph{Dependence of the disk chart.}
Write $w=f(z)$ for the original centered chart and $c=f'(0)>0$.
Use a fixed smooth interpolation on a ring strictly inside the
protected disk to identify the old disk with the changed one.
In the $Z$ plane this identification is the identity near zero
and $Z_s(z)$ on the exterior of the ring. For example, multiply
$Z_s(z)-z$ by a radial cutoff equal to zero inside the ring
and one outside it. Smallness on the fixed overlap gives a
diffeomorphism. In $w$ the induced complex structure is a smooth
perturbation supported on a compact subannulus of $\mathbb D$.
Indeed Schwarz's lemma for $f$ on the protected disk bounds
$|w|$ away from one there, and the outer radius bound applied
to $f^{-1}$ bounds $|w|$ away from zero. This construction works
on the smooth abstract disk for any shape of the physical rim.

The normalized disk map is obtained from the Green function with
pole at zero, its local harmonic conjugates and the choice of
positive derivative at zero. Subtract a fixed cutoff logarithm near
the pole. The equation for the remainder is a smooth Dirichlet
problem with zero boundary values. On zero-boundary H\"older spaces
the Dirichlet operator has bounded inverse at the original
structure. Small perturbations preserve invertibility by the
Neumann series, giving smooth parameter dependence up to the
abstract boundary. Local conjugates recover the angles with the
chosen normalization. If the old inverse charts converge on
compacta then the charts and all their derivatives converge on
the fixed interpolation ring, so the same argument gives continuity
in the records. This proves the continuity used in
Lemma~\ref{partner:product}.

\paragraph{The angular field.}
On the unchanged exterior express the new centered chart in
the old variable $w$. Its first variation is holomorphic there
and continues to the disk except for a principal part at zero.
In fact, composing the new chart on the inner overlap with
$Z_s(z)=z-s\alpha^2/z+O(|s|^2)$ gives the term
$-s\alpha^2 f'(z)/z$ in addition to the regular chart variation.
Since $w=cz+O(z^2)$, the principal part is
\[
                   -s\alpha^2 c^2/w .
\]
On the unit circle the variation is tangent. Dividing by
$\ii w$ gives a real angular displacement with a specified
coefficient at frequency $-2$ and no frequencies below $-2$.
Reflection fixes frequency $+2$. Thus, modulo rotations and first
harmonics, the displacement at angle $u_j$ is
\[
 \ii s\alpha^2c^2\ep^{-2\ii u_j}
       +\overline{\ii s\alpha^2c^2\ep^{-2\ii u_j}} .
\]
The discarded fields annihilate $g$ as before. Applying
$\partial_s$ proves \eqref{partner:recordward}. The coordinate
on the other disk is its own increasing angle $v$, so the same
calculation there gives $\beta^2 c_2^2 J_v$.

On a common overlap $Z_{s-s_0}\circ Z_{s_0}=Z_s$ by squaring
and choosing the branch through the identity. We can therefore
repeat the calculation at each small base $s_0$, with its current
disk derivative and angles. The uniform bound on $J_u$ in
Section~\ref{sec:resonance} and the common inner radius bound
on the changed disks give a uniform bound on $\partial_s g_s$.
The reflected formula bounds $\partial_{\bar s}g_s$, hence both
real derivatives are bounded. These bounds are independent of
the number and separation of switches.

\subsection{Mixed differentiation and the paired state}

\begin{proof}[Proof of Theorem~\ref{partner:thm}]
First take $T$ to infinity in \eqref{partner:mixture}, keeping
both deformations fixed. Use capped factorization
\cite[\S4.2]{Surface} on the left and disk decoupling from
Section~\ref{sec:small} with bounded convergence on the right.
We obtain
\begin{equation}\label{partner:capped}
 g(X_2(s))g(Y_2(r))
   =\left(\int g_s(R)\,\dd\mu_X(R)\right)
    \left(\int g_r(S)\,\dd\mu_Y(S)\right).
\end{equation}
Apply $\partial_s\partial_r$ at zero. The two derivatives act on
separate factors and pass under the integrals by the bounds just
proved. It follows that
\begin{equation}\label{partner:mixed}
 J(X)J(Y)=
 \left(\int\alpha^2 c_1^2 J_u\,\dd\mu_X(R)\right)
 \left(\int\beta^2 c_2^2 J_v\,\dd\mu_Y(S)\right).
\end{equation}
This step works even when a capped value vanishes. We need only
the product, so there is no division by either marginal.
Now use \eqref{partner:mixture} at $s=r=0$. The uniform finite
remainder from Section~\ref{sec:small} permits integration of
\eqref{partner:fixed} and the coefficient exclusions. Equation
\eqref{partner:mixed} gives \eqref{partner:coefficient}.

For $x=[X]_{2,2}$ and $y=[Y]_{2,2}$ the linear coefficient of
\eqref{partner:polynomial} is $-B(\mathcal N x,y)$. We have
therefore proved
\[
 B(-\mathcal N x,y)=\frac25 B(\tau,x) B(\tau,y) .
\]
The projected caps span and the opposite caps separate the
whole finite block by \cite[\S5.1]{Hidden}. This gives the
operator formula in \eqref{partner:rank}. The vacuum grade is
one-dimensional because its pairing factors as $g(X)g(Y)$
and the empty pair gives one. At central charge zero,
\[
 B(\tau,\tau)=B(\Omega,L_2 L_{-2}\Omega)
             =4B(\Omega,L_0\Omega)=0 ,
\]
so $\mathcal N^2=0$.

For a nonzero pairing, take the spherical cap $X$ with two distinct
marks $p_1,p_2$ in one private block in the inner $\zeta$-disk,
with translation frames. As in \cite[\S5.6]{Hidden}, the outward
flow extends across that disk. It moves the marks and acts on
their frames with holomorphic weight $h_{\rm m}=5/96$. With $C>0$
the sphere two-point constant of \cite[Theorem~1.1]{Surface},
\begin{align*}
 J(X)&=\sum_{i=1}^2
       \big(p_i^3\partial_{p_i}+3h_{\rm m}p_i^2\big)
             C|p_1-p_2|^{-5/24}\\
     &=h_{\rm m}(p_1-p_2)^2 C|p_1-p_2|^{-5/24}\ne0 .
\end{align*}
This proves the rank assertion.

For any $X$ with nonzero pairing the specified $t_{\log}$ satisfies
$\mathcal N t_{\log}=2\tau$ and $B(\tau,t_{\log})=-5$.
Since $L_0-\bL_0=2I$, both zero-mode deviations in
\eqref{partner:state} equal $\tau$. The vector $L_2t_{\log}$
is in the vacuum line, and its coefficient there is
$B(L_{-2}\Omega,t_{\log})=-5$ by transposition.
The other positive modes with index at most two, namely
$L_1,\bL_1,\bL_2$, have target grades $(1,1),(1,3),(0,4)$
respectively. All are absent by the coefficient exclusions and
separation. Higher indices have negative target order.
Finally the linear coefficient of the self-pairing is
$-2B(\tau,t_{\log})=10$. Reflection exchanges the two chiralities
and proves the other statements.
\end{proof}
\section{Orders, spins and logarithmic degrees}\label{sec:arithmetic}

The round expansion uses an angular operator whose spectrum depends
on the two switch counts. The counts in a surface observable can
be arbitrarily large. We will bound the degree of the polynomial in
depth using only the order of the term. The key constraint comes from
the equations for the individual switches at each increase in degree.

Use the graph of \cite[\S1.1]{Sewing}, with closed Riemann surfaces
at the vertices, disjoint closed unit coordinate disks with extended
charts at all half-edges, and distinct framed marks with disjoint
disks clear of the sewing disks. The graph is finite and may have
loops, parallel edges and several components. Use the intrinsic
critical triangular site density of an exact open partition without
singletons, taking the mesh limit at each fixed set of nonzero
parameters. On edge $e$ use the physical parameter
$\exp(-T_e+\ii\theta_e)$ with $T_e>0$. The joint coefficients
of \cite[Theorem~1.3 and \S4]{Surface}, in the physical convention
of \cite[Theorem~1.1 and \S8.3]{Sewing}, multiply
\begin{equation}\label{arithmetic:terms}
 \prod_e \ep^{-\lambda_e T_e+\ii s_e\theta_e} T_e^{j_e}.
\end{equation}
In particular the depth is the entire log length of the sewing.
If one inserts the auxiliary sphere of \cite[\S4.2]{Surface},
a simultaneous depth $t$ and twist $\psi$ give $T_e=2t+\log 64$
and $\theta_e=2\psi$ modulo $2\pi$. The orders and frequencies
in~\eqref{arithmetic:terms} are half the simultaneous ones.

We also use the joint blocks of \cite[Theorem~2.1 and Lemma~3.2]{Hidden}
for $k\ge1$ pairs of disks between a row and a column. The two sides
can be disconnected. Each private block has at least two marks and
each shared name occurs on at least one mark on each side. Names
are matched in order and unequal shared counts give zero. We allow
all shared counts, with strictly positive initial lengths on both
sides. Write $\mathcal H$ for the joint Hilbert space. For additional
lengths $t_i\ge0$ and twists $\theta_i$ the action on a joint block
with projection $\Pi$ is
\begin{equation}\label{arithmetic:block}
 S(t)R(\theta)\Pi
   =\ep^{-\lambda\cdot t+\ii s\cdot\theta}
        \exp\Big(-\sum_{i=1}^k t_iN_i\Big)\Pi ,
\end{equation}
where the $N_i$ are commuting nilpotents.

The numerical families (ii) and (iii) below occur in the formulas
of Doyon and Cardy \cite[(3.28), (3.40)--(3.41)]{DoyonCardy}.
At $\kappa=6$, with $N=n$ and $R=0$, take their $Q=0$ and
momentum parameter $s_0/n$ for (ii), and $Q=k'$ and parameter
$(2r-n)/6$ for (iii). This comparison concerns the formulas.
Our conclusion is a necessary restriction on the measured
coefficients. It does not imply that every pair on the list occurs.

\begin{theorem}[Restrictions in one sewing coordinate]\label{arithmetic:support}
In each coordinate of a nonzero coefficient
of~\eqref{arithmetic:terms} and of a nonzero joint block
in~\eqref{arithmetic:block}, the order and spin have the form
\begin{equation}\label{arithmetic:shifts}
 (\lambda,s)=(\lambda_0,s_0)+(a+b,a-b),
 \qquad a,b\in\Z_{\ge0}.
\end{equation}
The possible starting pairs are contained in the following list.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $(0,0)$ or $(5/48+l/2,0)$ with $l\in\Z_{\ge0}$.
\item $\big((n^2-1)/12+3s_0^2/n^2,s_0\big)$ with $n\ge2$ even and
$s_0\in\Z$.
\item $\big((u^2+v^2-1)/12,uv/6\big)$ with
\[
 u=n+3k',\qquad v=2r-n,\qquad uv/6\in\Z ,
\]
where $n\ge2$ is even and $k'\ge1$, $1\le r<n$ are integers.
\end{enumerate}
There are absolute constants $C,c>0$ such that
\begin{equation}\label{arithmetic:bounds}
 |s|\le\lambda+\tfrac1{12},\qquad
 j\le C\sqrt{1+\lambda},\qquad
 \operatorname{ind} N_i\le 1+C\sqrt{1+\lambda_i}.
\end{equation}
Here $j$ is the power of depth in the chosen coordinate and the
index is the least positive power giving zero. Through order
$\Lambda\ge0$ the list with shifts is finite. Each order has reduced
denominator at most $C(1+\Lambda)$, and two distinct orders differ by
at least $c(1+\Lambda)^{-2}$.
\end{theorem}

The list gives necessary conditions. It can be used without
deciding which entries have nonzero coefficients in a given test.
We first prove the restrictions for a round test, then follow the
terms through the cap maps and the limit over exterior configurations.

\subsection{Where the degree can increase}

Fix the two counts and a terminal test, and include every test
obtained from it by successive losses of adjacent pairs. In the
round cylinder use modulus $M$ and angles increasing in the same
direction on both rims. Spin $s$ means multiplication by
$\ep^{\ii s\theta}$ upon rotation of the second rim by $\theta$.
Common rotation invariance makes the first spin $-s$. If either rim
is empty of switches then $s=0$.

For each test take the series of Section~\ref{sec:round} for
$U=hF$, with the smooth auxiliary gauge removed. Write
$P_{\lambda,s}(M)$ for the $L^2(\nu)$-valued polynomial of spin $s$
at order $\lambda$, so its contribution is
$\ep^{-\lambda M}P_{\lambda,s}(M)$. At fixed counts there are
finitely many terms through any bounded order. We can compare
coefficients after testing against the angular heat core and also
in the interior equations with smooth compactly supported tests.
Indeed spatial derivatives then act on the tests. In the lift with
$\xi=\ep^{-M/L}$ and independent logarithm $Z$ the growth on smaller
$\xi$-disks is $O_\ve(\ep^{\ve |Z|})$ for every $\ve>0$, also after
a fixed derivative on slightly smaller sets. Cauchy's estimate
with $\ve<1/L$ separates the next radial power on $Z=M$ from the
preceding polynomial. This is the diagonal uniqueness argument
of Section~\ref{sec:round}.

Call a nonzero $P_{\lambda,s}$ at a specified test a node, and
write $d$ for its degree. At zero total count the labels lie
in (i), with $d=0$, by the free annulus formula
of Sun, Xu and Zhuang \cite[Theorem~1.1]{SXZ} as applied in
\cite[Lemma~4.5]{Sewing}. For positive total count give a node
the following possible predecessors, always omitting zero polynomials.
\begin{enumerate}
\item At the same test take order $\lambda-q$ and spin $s'$ with
\begin{equation}\label{arithmetic:increments}
 q\in\Z_{>0},\qquad |s-s'|\le q,\qquad s-s'\equiv q\pmod 2 .
\end{equation}
\item At a test obtained by one loss take the same $\lambda,s$.
\end{enumerate}

These choices cover every source in the weak heat equation
\cite[\S5.1, (5.6)--(5.8)]{Sewing} and every regular kernel in the
individual equations \cite[Proposition~4.1]{Sewing}. In fact the
regular kernels on the same and opposite rims, respectively, have
the series
\[
 4\sum_{\ell,p\ge1}\ep^{-2p\ell M}\sin(\ell x),
 \qquad
 4\sum_{\ell\ge1,\,p\ge0}\ep^{-(2p+1)\ell M}\sin(\ell x)
\]
in the difference $x$ of the two angles. The first leaves spin
unchanged and the second changes it by $\pm\ell$. Angular derivatives
and multiplication by $h$ commute with both rim rotations.
For a loss, the transpose of the source operator inserts the same
angle $y$ twice in the specified gap, integrating with weight
$(2/N)\prod_j|\ep^{\ii y}-\ep^{\ii x_j}|^2$ over that gap. The product
is over the survivors on the affected rim. Translating the gap and
$y$ together proves equivariance for each rotation, also for the two
full-circle integrals when the last pair on a rim is lost. We need
no matching of cyclic characters across a loss.

Let $D$ be the largest predecessor degree, taking $D=-1$ if there
are no predecessors. By coefficient comparison the heat equation
at this node, with $P=P_{\lambda,s}$, reads
\begin{equation}\label{arithmetic:equation}
 (\partial_M+H-\lambda)P=G,\qquad \deg G\le D
\end{equation}
in the dual of the domain of the angular operator $H$ with its
graph norm. For a heat eigenvector of eigenvalue $\mu\ne\lambda$
the scalar operator $\partial_M+\mu-\lambda$ preserves the degree
of any nonzero polynomial. At $\mu=\lambda$ it differentiates.
Completeness of the heat eigenvectors therefore gives $d\le D+1$.
If $d>D$, the coefficient $P_d$ of $M^d$ is in the $\lambda$
eigenspace. We call this step a \emph{rise}, including $d=0$ when
$D=-1$. For every switch $i$ the same degree comparison in the
interior equation gives
\begin{equation}\label{arithmetic:individual}
 \left(3\partial_i^2+
   \sum_{j\ne i}\cot\!\left(\frac{x_j-x_i}{2}\right)\partial_j
 \right)(h^{-1}P_d)=-\lambda h^{-1}P_d ,
\end{equation}
where the sum runs over the rim of $i$. All regular terms have
degree below $d$.

Trace back from any node, choosing a predecessor of maximal degree
whenever one exists. A step decreases the order by at least one
or removes two switches, hence the path is finite. Its first node
in forward order has zero switches or is a rise. In this direction
both $\lambda+s$ and $\lambda-s$ have nonnegative even integer
increments. The final degree is at most the number of rises.
We now restrict the labels at those steps.

\subsection{At most two frequencies at a rise}

Choose a nonempty rim and write $n$ for its size. On this rim put
$C_{ij}=\cot((x_i-x_j)/2)$. Conjugating the operator on the left
of~\eqref{arithmetic:individual} by $h=\ep^{-W/3}$ gives the
operator
\begin{equation}\label{arithmetic:conjugate}
 3\partial_i^2+\sum_{j\ne i} C_{ij}(\partial_i-\partial_j)
                 -\frac{n^2-1}{12}.
\end{equation}
In fact $W_i=\partial_i W=\tfrac12\sum_{j\ne i}C_{ij}$ and
$W_{ii}=-\tfrac14\sum_{j\ne i}(1+C_{ij}^2)$. The scalar term is
\[
 W_{ii}+\tfrac13 W_i^2-\tfrac13\sum_{j\ne i} C_{ij}W_j.
\]
The squares $C_{ij}^2$ cancel. Each unordered pair $j,k$ distinct
from $i$ contributes
$\big(C_{ij}C_{ik}-(C_{ij}-C_{ik})C_{jk}\big)/6=-1/6$.
Including $-(n-1)/4$ gives the constant in~\eqref{arithmetic:conjugate}.

We use the maximal frequency argument of
\cite[\S7.5, proof of Lemma~7.5]{Sphere} on each active rim.
By the spectral description of Section~\ref{sec:round}, $P_d$ is
a finite sum of terms which, in each cyclic character, are symmetric
Laurent polynomials on each rim times its character phase. Project
onto a nonzero component for the two cyclic actions, omitting any
empty rim. Cyclic relabelling permutes the equations, so the
projection still satisfies all of them. On the chosen rim the phase
shifts each frequency by the same $\ell/n$ with $\ell\in\Z$.
The equations, after removing the phase and clearing denominators,
are Laurent polynomial identities since they hold in the chamber.

Let $p_1\ge\cdots\ge p_n$ be a maximal frequency orbit for dominance
at fixed sum, treating the other angles as parameters. Thus no other
orbit with nonzero coefficient has all ordered partial sums at least
as large and one strictly larger. For each $i$ we get the same
eigenvalue
\begin{equation}\label{arithmetic:endpoints}
 \lambda=\frac{n^2-1}{12}+3p_i^2+\sum_{j\ne i}|p_i-p_j|.
\end{equation}
To see this, put $z_j=\ep^{\ii x_j}$, so
$C_{ij}=\ii(z_i+z_j)/(z_i-z_j)$. A pair of interchanged monomials
with frequencies $A>B$ at $i,j$ has equal coefficients by symmetry.
Applying $\partial_i-\partial_j$ to their sum gives $\ii(A-B)$
times their difference. For the integer $k'=A-B>0$ use
\[
 \frac{z_i+z_j}{z_i-z_j}(z_i^{k'}-z_j^{k'})
    =z_i^{k'}+z_j^{k'}+
          2\sum_{a=1}^{k'-1}z_i^{k'-a}z_j^a .
\]
Each endpoint has coefficient $-(A-B)$ in the cotangent term.
Every interior transfer decreases dominance strictly after sorting.
It therefore cannot contribute to the chosen orbit. Equal
frequencies give zero. Comparing the same monomial for all $i$
proves~\eqref{arithmetic:endpoints}.

Take the second rim if nonempty and otherwise the first, so that
$\sum_i p_i=s$. The strictly convex function
$x\mapsto 3x^2+\sum_j|x-p_j|$ takes one value at every $p_i$.
There are at most two distinct $p_i$. In the constant case
$p_i=s/n$, giving family~(ii) with $s_0=s$. In the other case let
$A$ occur $r$ times and $B<A$ occur $n-r$ times. Subtracting
the equations at $A$ and $B$ gives
\[
 3(A+B)=2r-n,\qquad
 A=\frac{2r-n}{6}+\frac{k'}2,\qquad
 B=\frac{2r-n}{6}-\frac{k'}2 .
\]
Consequently, for $u=n+3k'$ and $v=2r-n$,
\[
 s=rA+(n-r)B=\frac{uv}{6},\qquad
 \lambda=\frac{n^2-1}{12}+3A^2+(n-r)k'
             =\frac{u^2+v^2-1}{12}.
\]
This gives family~(iii), since the spin of a full rim is integral.

We record two consequences for counting rises. First,
\eqref{arithmetic:endpoints} on each nonempty rim bounds its size
by $\sqrt{12\lambda+1}$, regardless of the other rim's size.
Second, at a rise we have
\begin{equation}\label{arithmetic:squares}
 12(\lambda\pm s)+1=w_\pm^2,\qquad
 w_\pm=
 \begin{cases}
 n\pm 6s/n & \text{in (ii)},\\
 u\pm v & \text{in (iii)}.
 \end{cases}
\end{equation}
In particular $\lambda\pm s\ge-1/12$ there. This inequality also
holds in (i). Along the path it persists by monotonicity. The
increments of $\lambda\pm s$ are twice nonnegative integers,
which gives~\eqref{arithmetic:shifts} from the first node.

For $\lambda\le\Lambda$, $n^2\le12\Lambda+1$ in (ii) and (iii).
The spin bound controls $s_0$ and the formula for $u$ bounds $k'$
in (iii). The shifts have $a+b\le\Lambda$. This proves finiteness.
In (ii) the denominator divides $12n^2$. The other two families
have denominator dividing $48$, and integral shifts preserve
denominators. Distinct rational numbers differ by at least the
reciprocal of the product of their reduced denominators.

\subsection{Counting the increases in degree}

Consider a path ending at order $\Lambda$ and set
$R=\sqrt{12\Lambda+1}$. Fix one sign in~\eqref{arithmetic:squares}.
All the corresponding $w^2$ at rises have the same fractional part,
since increments of $\lambda\pm s$ are even integers. Write
$|w|=a/b$ in lowest terms with $b>0$. The denominator of the
fractional part of $w^2$ is $b^2$, including $b=1$ for integers.
Thus $b$ is fixed along the rises for this sign. By
\eqref{arithmetic:squares}, $b\le R$. The numerator obeys
\[
  0\le a\le\sqrt{2}\,bR,
  \qquad w^2=12(\lambda\pm s)+1\le24\Lambda+2 .
\]
The size bound on a rim alone would give too small an interval
for $|w|$. For instance the candidate $n=2$, $s=1$ in (ii) has
$\lambda=1$ and $w_+=5>\sqrt{13}$.

The fractional part fixes $a^2$ modulo $b^2$, say to $c_0$.
For each residue $a_0$ modulo $b$ coprime to $b$ and satisfying
$a_0^2\equiv c_0\pmod b$, write $a=a_0+bq$. Then
\[
  2a_0 q\equiv(c_0-a_0^2)/b\pmod b .
\]
There are at most $\gcd(2,b)\le2$ classes of $q$ modulo $b$.
Each gives one class of $a$ modulo $b^2$, so the number of possible
numerators is at most
\[
 2b\big(1+\sqrt{2}\,R/b\big)=O(R).
\]
This also holds at $b=1$.

Both coordinates of $(\lambda+s,\lambda-s)$ are nondecreasing.
Thus the pair can change only $O(R)$ times along the subsequence
of rises. Between consecutive rises at an unchanged pair, at least
one pair of switches must have been deleted when following the path
backwards. At the last rise both counts are at most $R$. There are
at most $R$ deletions between it and the first rise, regardless of
the counts reached after the last rise. This bounds the number of
rises by $O(R)$ and proves the degree bound in~\eqref{arithmetic:bounds}
for the round expansion.

\subsection{From a round term to a physical term}

For the two capped disks use the independent variables of
Section~\ref{sec:lift}, absorbing any fixed positive prefactor in a
translation of $T$. Near zero in
$t_\pm=\ep^{-T\pm\ii\theta}$ the modulus and maps have the form
\[
 M=T-\log C(t_+,t_-),\qquad
 g_1=\mathrm{id}+\delta_1,\qquad
 g_2=\mathrm{id}+\theta+\delta_2 .
\]
The second list has been reversed to use common cylinder angles.
Both $\delta_i$ and $\log C$ are analytic in $t_+,t_-$ alone and
$\delta_i(0,0)=0$.

In the angular pullback of a round coefficient of spin $s$, remove
the second rotation first. This gives the factor
$\ep^{\ii s\theta}$ exactly. For real maps this follows from the
definition of spin, since all the same-rim chord weights are invariant
under the rotation. It holds for the Taylor coefficients in the
perturbations by the pullback identities of Section~\ref{sec:maps}.
In $L^2$ one can differentiate at the rotation pair
by testing against smooth functions and transferring the derivatives
to them. The remaining angular derivatives have no explicit dependence
on $\theta$. For a power $M^j$ the accompanying scalar factor becomes
\[
 \ep^{-\lambda T+\ii s\theta}
 \exp(\lambda\log C)\,(T-\log C)^j .
\]
Thus neither the angular variations nor the translation of the
logarithm increases the degree. A Taylor monomial $t_+^a t_-^b$
adds precisely $(a+b,a-b)$ to the order and spin. These shifts
compose by addition. For zero switches the same conclusion follows
directly from the free crossing series of Sections~\ref{sec:round}
and~\ref{sec:lift}.

For a fixed bound on the initial counts, the two clocks and the
updated terminal test can be sampled independently of $T,\theta$
on a sufficiently late ray. The maps and the final angles can
depend on one another. Section~\ref{sec:maps} gives absolute Taylor
majorants on the angular patches with a common exceptional null set,
and integrability under the clock laws. Thus the coefficient
identities just proved hold for the common pointwise versions
before evaluation at the random maps. Integration preserves them.
This proves the bounds for fixed records and for their finite
mixtures with bounded counts. They also hold in each coordinate
of products over distinct edges and of finite linear combinations
of these products.

\subsection{Removing the bound on the counts}

Here the relevant limit is a limit of functions. We extract a
finite set of orders by a smooth multiplier that is fixed throughout
that limit.

Use the approximations of \cite[\S\S7.2--7.4, (7.7)]{Sewing}
with all edges in their late ranges. They have the form
\begin{equation}\label{arithmetic:mixtures}
 F_h(T,\theta)=\int\sum_{(\pi_e)}
 J_\omega((\pi_e))\prod_e p_{e,\omega}(\pi_e)\,\dd\mu_h(\omega).
\end{equation}
Here $\mu_h$ is a finite discrete measure of histories, and
$p_{e,\omega}(\pi_e)$ is the probability of a specified terminal
partition at edge $e$ given its records. The indicator $J_\omega$
makes all exterior joins and then tests the prescribed partition.
In particular the test can relate different edges of a cycle.
The count bound is finite for each approximation and may increase
with $h$.

The proof of \cite[Proposition~7.1, \S7.4]{Sewing} gives a common
product of late domains with a small twist strip. On that product
the approximants satisfy
\begin{equation}\label{arithmetic:weight}
 |F_h(T,\theta)|\le C\prod_e
       \exp\!\big(C\log^2(2+|\Im T_e|)\big),
\end{equation}
where $C$ can depend on the graph data. They converge locally
uniformly to the physical density, by normality and uniqueness from
a dense real list. Fix $0<\gamma<1$ and translate each depth by
$T_e=d_e+z_e$ with $d_e$ sufficiently large. In $z_e$ the common
domain then contains a tube about $[0,\infty)$ together with
$\Re z_e>A+B|\Im z_e|^\gamma$ for suitable $A,B>0$. This follows
from the late threshold of the form
$\Re T_e>A_0+2\log(2+|\Im T_e|)$ there. The bound
\eqref{arithmetic:weight} meets the growth hypothesis of
\cite[Proposition~7.1]{Disk}.

Recall the contour operator from \cite[\S7.1, (7.5)]{Disk}
and \cite[\S8.1 and Lemma~8.2]{Sewing}. For an integer $m\ge3$ it is
\[
 Q_m f(y)=\frac1{2\pi\ii}\int_\Gamma f(z)K_m(z-y)\,\dd z,\qquad
 K_m(v)=\int_\R \ep^{vr}\varphi_m(r)\,\dd r .
\]
Here $\varphi_m$ is the smooth interval multiplier, equal to one
on $[0,m-2]$ and supported in $[-2,2m-1]$. The upward contour
$\Gamma$ is a graph over the imaginary axis with bounded slope
and real part $O(1+|\Im z|^\gamma)$ in the indicated domain.
On this contour for fixed $m$ and $y$ in a compact set,
the kernel is bounded by
\[
 C_m\exp\big(C_m(1+|\Im z|^\gamma)-c_m|\Im z|^\delta\big)
 \qquad(\gamma<\delta<1).
\]
This estimate and~\eqref{arithmetic:weight} allow passage to the
limit inside the product of the $Q_{m_e}$ for any fixed choices of
the integers.

For a real asymptotic expansion through arbitrarily large strict
cutoffs, the contour formula acts on each term by
\begin{equation}\label{arithmetic:contour}
 \ep^{-\lambda z+\ii s\theta} z^j
 \ \longmapsto\
 \ep^{\ii s\theta}(-\partial_\lambda)^j
       [\ep^{-\lambda y}\varphi_m(\lambda)] .
\end{equation}
Only a finite sum occurs on the right. For the approximants the
required asymptotics follow from Section~\ref{sec:maps}. Indeed,
after any strict cutoff one may take a larger cutoff and use Cauchy's
estimate in the lifted radial variable with arbitrarily small
exponential growth in the independent logarithm. On the diagonal
the tail then decays faster than the requested remainder and
the intervening finite terms satisfy the same remainder bound.
The constants in this argument can depend on the count bound.

Each transformed approximant belongs to a single finite-dimensional
space independent of $h$. In each coordinate take all the terms
of~\eqref{arithmetic:terms} allowed by the theorem through
$2m_e$, including all smaller polynomial degrees, and take products
across the edges. This suffices because derivatives falling on
$\varphi_m$ can only lower the degree in $y$.
The space is closed under pointwise limits on a product of real
intervals in depth and full twist circles. Indeed spins separate by Fourier
uniqueness, and distinct exponentials with polynomial coefficients
are independent on every interval by applying powers of
$\partial_y+\lambda'$ for the other orders $\lambda'$. Taking
products gives independence in all variables. Hence one can recover
all the coefficients by evaluation at a fixed finite set of points
with invertible evaluation matrix.

For the limiting density, \cite[\S\S8.3--8.4]{Sewing} identifies
the product of the contour operators by the same
formula~\eqref{arithmetic:contour} applied to the actual joint
coefficients in the translated variables. This uses the expansions
of the successive partial coefficients on the late real product
from \cite[\S4.3]{Surface}. Below $m_e-2$ the multiplier is one
and all its positive derivatives vanish, also at zero. Thus on the
product of these smaller ranges the original coefficients themselves
satisfy the restrictions, by uniqueness in the finite expansion.
One may now take the $m_e$ as large as desired. Translating back
preserves the bounds on polynomial degrees and leaves all labels
unchanged. This proves the graph assertion without a uniform bound
on the interpolation matrices or the absolute sums over counts.

\subsection{Joint blocks and the trace}

For a row $i(X)$ and a column $f(Y)$,
\cite[Lemma~3.2]{Hidden} identifies the polynomial of each joint
label in the additional lengths with
\[
 f(Y)\exp\Big(-\sum_i t_iN_i\Big)\Pi i(X).
\]
The identification uses the full independent lengths and twists,
so distinct joint labels remain separated even at equal total
order. The initial offsets merely translate the polynomials and
multiply by nonzero scalars. For a multi-index $\bm j$ the operator
coefficient is
\[
 \left(\prod_{i=1}^k\frac{(-N_i)^{j_i}}{j_i!}\right)\Pi .
\]
In particular the scalar coefficient of $t_i^j$ with all other
powers zero is
\[
 \frac{1}{j!} f(Y)(-N_i)^j\Pi i(X).
\]
If $N_i^j\Pi\ne0$, some such pairing is nonzero since the rows span
densely and the columns separate points. Taking $j=0$ detects the
label, and taking the largest possible $j$ gives the index bound.
This completes the proof of Theorem~\ref{arithmetic:support}.

In particular, for a smooth multiplier $p$ the jet needed in a
single coordinate of the windows of \cite[Theorem~3.1]{Hidden} is
bounded in order independently of all other coordinates. On the block,
\[
 p(\lambda_i I+N_i)
   =\sum_{0\le j\le C\sqrt{1+\lambda_i}}
          \frac{p^{(j)}(\lambda_i)}{j!}N_i^j .
\]
Here $p$ acts on the matrix $\lambda_i I+N_i$ whose negative
generates the length shifts in~\eqref{arithmetic:block}.

\begin{corollary}[Complex lengths and twists in the trace]\label{arithmetic:trace}
The trace series of \cite[Proposition~2.2]{Hidden},
\[
 \sum_{\alpha=(\lambda,s)}
   \dim(\Pi_\alpha\mathcal H)\,
             \ep^{-\lambda\cdot t+\ii s\cdot\theta},
\]
converges normally with every fixed mixed derivative on
$\Re t_i>|\Im\theta_i|$ for all $i$. It continues the trace of
$S(t)R(\theta)$ from strictly positive real lengths and real twists.
\end{corollary}

\begin{proof}
On a compact subset let $2\eta>0$ be a common lower bound for
$\Re t_i-|\Im\theta_i|$. The spin bound gives an exponential factor
bounded in absolute value by $C\exp(-2\eta\sum_i\lambda_i)$.
Each fixed derivative costs at most a polynomial in $1+\sum_i\lambda_i$,
absorbed by half the decay. The sum with multiplicities at common
real depth $\eta$ is finite by \cite[Proposition~2.2]{Hidden}.
\end{proof}

The multiplicities in this series are dimensions. Absolute convergence
of the operator expansion at fixed positive depth would require
control of the norms of the individual spectral terms.
\section{Continuation to arbitrary imaginary depth}\label{sec:vertical}

To sum over the number of switches we need to know how the angular
norm grows on a vertical line. In the gauge of
Section~\ref{sec:round} the potential contains products of kernels
from triples of switches. An elliptic addition formula turns these
products into a time derivative and terms from pairs. The derivative
cancels, leaving a potential of size $O(N\ep^{-\Re M})$. This linear
dependence on $N$ allows a Gaussian tail in the count to absorb the
cost of an arbitrarily long imaginary displacement.

\subsection{Three bounds}

Use the round test $F$ with absolute value of the terminal payoff
at most one, and write $U=hF$ as in Section~\ref{sec:round}.
Throughout this section we evaluate the lift on its physical
diagonal $\xi=\ep^{-M/L}$, $Z=M$. We write $\|\cdot\|_2$ for the
angular norm in $L^2(\nu)$. A test has \emph{zero deletion values}
if every test obtained by one isolated deletion vanishes identically.
This includes both faces on any rim carrying exactly two switches.

\begin{theorem}[Vertical lines on the round annulus]\label{vertical:round}
For $M=X+\ii Y$, $X\ge\delta>0$, the holomorphic continuation satisfies
\begin{equation}\label{vertical:general}
 \|U(M)\|_2\le
 C_\delta\exp\!\big(C_\delta N^2+C_\delta N\ep^{-X}|Y|\big)
               (2+|Y|)^{N/2+1}.
\end{equation}
For a test with zero deletion values,
\begin{equation}\label{vertical:zero}
 \|U(M)\|_2\le
 C_\delta\exp\!\big(C_\delta N^2+C_\delta N\ep^{-X}|Y|\big).
\end{equation}
The bounds hold for all counts and choices of terminal labels,
including fixed exterior identifications in the test.
\end{theorem}

For a prescribed pair $\omega$ of capped disks, let $f_\omega(T,\theta)$
be the expectation in the annulus sewn by $z_1z_2=\ep^{-T+\ii\theta}$.
Each cap contains $|z_i|<u_i$ and lies in $|z_i|<R_i$. Use the
centered charts with positive derivative and distinct switches on
each rim, with a prescribed color on any rim without switches.
Include the test in $\omega$ and let $N_0$ be the total initial count.
Allow the four geometric bounds to depend on $D$, which will count
the bands of fresh sites used at each end.

\begin{proposition}[A prescribed pair of caps]\label{vertical:caps}
There are $C,\sigma>0$ independent of $D$ and a threshold $A_D$
depending on the geometric bounds such that $f_\omega$ continues
jointly holomorphically to $\Re T>A_D$, $|\Im\theta|<\sigma$,
periodically in $\theta$. With $y=\Im T$,
\begin{equation}\label{vertical:record}
 |f_\omega(T,\theta)|\le
 C\exp\!\big(CN_0^2+CN_0\ep^{A_D-\Re T}|y|\big)
                (2+|y|)^{N_0/2+1}.
\end{equation}
This is uniform in the record, without a lower bound on the gaps.
\end{proposition}

Consider now a fixed finite graph $\mathcal G$ with a compact closed
Riemann surface at each vertex and pairwise disjoint closed unit
coordinate disks, with extensions, at all half-edges. Keep distinct
ordinary marks away from the disks. Use the intrinsic critical
triangular-site density $F_{\mathcal G}$ of an exact partition
without singletons, with the prescribed frames and the mesh limit
taken at fixed nonzero sewing parameters. We allow cycles, self-gluings,
parallel edges and disconnected graphs. Write $T_e,\theta_e$ for
the depth and twist of edge $e$. In the frame at mark $i$ choose
a small disk of radius $l_i$ with slack, disjoint from the others
and the end disks. As in \cite[\S1.1]{Sewing}, put
$D_0=C_0^{\#\mathrm{marks}}\prod_i l_i^{-5/48}$ for a sufficiently
large absolute $C_0$.

\begin{theorem}[Joint continuation on a finite graph]\label{vertical:graph}
Fix $d>0$. There are $A>d$, $\ve,\sigma,C>0$ such that
$F_{\mathcal G}$ extends jointly holomorphically to the product,
over the edges, of
\[
 \left\{T_e:\operatorname{dist}(T_e,[d,A+2])<\ve\right\}
        \ \cup\ \{T_e:\Re T_e>A\},
 \qquad |\Im\theta_e|<\sigma,\quad \theta_e\in\C/(2\pi\Z).
\]
For any choice of a set $E_{\rm l}$ of edges in the half-plane
and the remaining edges in the compact interval's neighborhood,
\begin{equation}\label{vertical:joint}
 |F_{\mathcal G}|\le C D_0
 \prod_{e\in E_{\rm l}}
 \exp\!\left(C\log^2(2+|\Im T_e|)
                 +C\ep^{-2\Re T_e}|\Im T_e|^2\right).
\end{equation}
The constants may depend on the graph, the fixed data and the
collars.
\end{theorem}

Propositions~5.1, 6.1 and 7.1 of \cite{Sewing} give estimates
in regions where the real part increases with the imaginary
displacement. The extra height-dependent exponential in
\eqref{vertical:joint} permits a fixed lower bound on the real
part. The conclusion concerns the continued scalar. Absolute
summation of its individual expansion terms would require further
control.

\subsection{Cancellation in the potential}

Put $q=\ep^{-M}$ and, for $k\ge1$, define
\[
 a_k=\frac{q^{2k}}{1-q^{2k}},\qquad
 b_k=\frac{q^k}{1-q^{2k}},\qquad A=2\sum_{k\ge1}k a_k .
\]
In this calculation $A$ denotes the series above. For a pair of
switches take $(u_0(x),d_k)=(\tfrac12\cot(x/2),a_k)$ on the same
rim and $(0,b_k)$ across rims. Set
\[
 f(x)=-2\sum_{k\ge1}d_k\frac{\cos(kx)}{k},
 \qquad v(x)=u_0(x)+f'(x).
\]
Thus $2v$ is the corresponding kernel in
\cite[Proposition~4.1]{Sewing}, with both angles measured in the
same cylinder direction. Primes denote angle derivatives and
$f_M=\partial_M f$. Each sum over pairs evaluates the indicated
function at the difference of the two angles, with its own choice
of rim type. In particular
\[
 W=\sum_{\substack{i<j\\i\sim j}}\log|\ep^{\ii x_i}-\ep^{\ii x_j}|,
 \qquad \varphi=\tfrac13\sum_{i<j} f(x_i-x_j),
\]
where $i\sim j$ means that the switches are on the same rim.
Recall the potential for $\ep^\varphi U$ from
Section~\ref{sec:round},
\[
 V=\varphi_M-\frac3N\left(
       \Delta\varphi+\nabla\varphi\cdot\nabla\varphi
          +\tfrac23\nabla W\cdot\nabla\varphi\right).
\]
All dot products in this formula are bilinear.

\begin{lemma}\label{vertical:potential}
For $N>0$ the potential is
\begin{equation}\label{vertical:pairs}
 V=-\frac4{3N}\sum_{i<j}f''(x_i-x_j)-\frac{N-1}{3}A .
\end{equation}
In particular $\|V\|_\infty\le C_\delta N\ep^{-\Re M}$ on real
angles for $\Re M\ge\delta>0$.
\end{lemma}

\begin{proof}
We first check the pair identity
\begin{equation}\label{vertical:pair}
 v'+v^2-u_0'-u_0^2=f_M+A.
\end{equation}
All Fourier computations on the real circles converge absolutely
after the cotangent is paired with the sines. On one rim use
\[
 \cot(x/2)\sin(kx)=1+\cos(kx)+2\sum_{j=1}^{k-1}\cos(jx).
\]
The constant terms on the left of \eqref{vertical:pair} for the
two types of pair are $2\sum_k(a_k+a_k^2)$ and $2\sum_k b_k^2$.
They coincide since $b_k^2=a_k(1+a_k)$. Both equal $A$ by interchanging
$k$ and $l$ in $\sum_{k,l\ge1}l q^{2kl}$.

For $k>0$ the same-rim cosine coefficient is
\[
 2k a_k+2a_k+4\sum_{j>k}a_j
       +4\sum_{i\ge1}a_i a_{i+k}-2\sum_{i=1}^{k-1}a_i a_{k-i}.
\]
Substituting
\[
 a_i a_{i+k}=a_k(a_i-a_{i+k})-a_{i+k},
 \qquad a_i a_{k-i}=a_k(1+a_i+a_{k-i})
\]
gives $4a_k(1+a_k)$. Across the rims the coefficient is
\[
 2k b_k+4\sum_{i\ge1} b_i b_{i+k}
                -2\sum_{i=1}^{k-1} b_i b_{k-i}.
\]
Here $b_i b_{i+k}=b_k(a_i-a_{i+k})$ and
$b_i b_{k-i}=b_k(1+a_i+a_{k-i})$, yielding $2b_k(1+2a_k)$.
These are the respective coefficients of $f_M$.

For a triple, write $w$ for $v$ on one rim. By the paired
cotangent series of Section~\ref{sec:maps},
\[
 w(z)=\lim_{p\to\infty}\frac12
           \sum_{j=-p}^{p}\cot\big((z+2\ii jM)/2\big).
\]
Its poles on $2\pi\Z+2\ii M\Z$ have residue one,
$w(z+2\pi)=w(z)$ and $w(z+2\ii M)=w(z)-\ii$.
At zero $w(z)=1/z+c z+O(z^3)$ with $c=-1/12+A$.
If $x+y+z=0$, then
\begin{equation}\label{vertical:triple}
 (w(x)+w(y)+w(z))^2+w'(x)+w'(y)+w'(z)=3c .
\end{equation}
Indeed with $y$ fixed away from poles the left side is elliptic in
$x$. At $x=0$ the sum inside the square is
$1/x+(c-w'(y))x+O(x^2)$ by oddness. The double pole cancels
and the limit is $3c$. Interchanging $x,z$ removes the other
possible pole. This proves the identity.

Use the three oriented differences around the triple. For a mixed
triple translate the points on the second rim by $\ii M$ before
taking differences. The same paired series gives
\[
 w(u+\ii M)=v_{\rm opp}(u)-\ii/2,\qquad
 w(u-\ii M)=v_{\rm opp}(u)+\ii/2
\]
for the opposite-rim kernel $v_{\rm opp}$. The constants cancel in
the cyclic sum and disappear under differentiation. Thus
\eqref{vertical:triple} holds with each difference taken on the
real circles and its own kernel $v$.

Put $P=W+3\varphi$. The contribution of a triple to
$\nabla P\cdot\nabla P$ is minus twice the sum of products of
cyclically adjacent kernels. By \eqref{vertical:triple} it is
$\sum_{\rm triple}(v^2+v')-3c$, summing over its three edges.
Subtract the formula at $q=0$, where the kernels are $u_0$.
By \eqref{vertical:pair} the difference is exactly
$\sum_{\rm triple} f_M$, since the three copies of $A$ cancel
$3(c+1/12)$. Each pair occurs in $N-2$ triples. The squares of
the individual pair contributions give another
$2\sum_{i<j}(f_M+A-f'')$ in the difference. We obtain
\[
 \nabla P\cdot\nabla P-\nabla W\cdot\nabla W
        =N\sum_{i<j} f_M+2\sum_{i<j}(A-f'').
\]
The two gradient terms in $V$ inside parentheses equal one ninth
of the left side. Using $\Delta\varphi=(2/3)\sum_{i<j}f''$ gives
\eqref{vertical:pairs}. The absolutely convergent series for
$f''$ and $A$ give the claimed uniform bound.
\end{proof}

\subsection{The cost of a vertical displacement}

\begin{proof}[Proof of Theorem~\ref{vertical:round}]
At a level with $k>0$ remaining switches, write $H$ for its angular
operator and $\mathcal G_H$ for its domain with norm $\|Hv\|_2$.
All lower levels include the appropriate changes of labels and
test. For $\mathcal Y=\ep^\varphi U$ the equation is
\[
  (\partial_M+H)\mathcal Y=V\mathcal Y+
         \sum_i\widetilde C_i\mathcal Y_i,\qquad
  \widetilde C_i=\ep^\varphi C_i\ep^{-\varphi_{\rm low}},
\]
where $i$ runs over cyclic gaps and the subscript $i$ denotes the
level after the corresponding deletion. Section~\ref{sec:round}
supplies holomorphy in angular $L^2$ for each fixed count on
$\Re M>0$. Thus the weak equation extends from the real axis by
holomorphic uniqueness, using the bounded multipliers and traces
on compact sets. We will use this continuation to justify the
integral equation without using a bound from the fixed-count
series.

Set $s=\min(1,\delta/2)$, put $x_0=X-s$ and consider segments
\[
 M_r=x_0+r z,\qquad 0\le r\le1,\qquad |z-(s+\ii Y)|<s/2 .
\]
All counts start at the same $x_0$. Along these segments
Lemma~\ref{vertical:potential} gives $\|V\|_\infty\le
C_\delta k\ep^{-X}$ at level $k$. We also have
\begin{equation}\label{vertical:slot}
 \|\widetilde C_i\|_{L^2(\nu_{\rm low})\to\mathcal G_H^*}
       \le \ep^{C_\delta k}.
\end{equation}
Indeed, in the bilinear transpose from \cite[\S5.1]{Sewing},
one inserts a repeated angle $t$ in the prescribed gap of the
survivor list $u$. With $\iota_i(u,t)$ denoting that insertion, the
extra multiplier inside the trace is
\[
  \exp\!\left(\varphi(M_r,\iota_i(u,t))
                         -\varphi_{\rm low}(M_r,u)\right).
\]
Every pair of survivors cancels. There remain $2(k-2)+1$ pairs,
including the pair of inserted angles. The series for $f$ bounds
each summand by $C_\delta$, even at coincidence. At $k=2$ the
same count applies to each full-circle insertion. The absolute
trace estimate of \cite[\S5.1]{Sewing}, from
\cite[Lemma~5.5]{Sphere}, now gives \eqref{vertical:slot}.

Use the convolution
\[
 (\mathcal K_z g)(r)=\int_0^r\ep^{-(r-t)zH}g(t)\,\dd t
\]
with the weight $\ep^{-\ell r}$ in both time norms, where
\[
 \ell=1+C_\delta^* N\ep^{-X}(2+|Y|)
\]
is common to every level. In $L^2$ of time and angle the norm of
$\mathcal K_z$ is at most $1/\ell$. From $L^2$ of time with values in $\mathcal G_H^*$
to the same solution space its norm is at most $1/\Re z$.
Indeed at eigenvalue $\mu$ the weighted kernel has integral at
most $(\ell+\mu\Re z)^{-1}$ in absolute value, and the graph dual
costs a factor $\mu$ in this estimate. Apply the scalar convolution
inequality and sum the squared estimates over the modes, as in
\cite[\S5.3]{Sewing}.

Testing against those modes gives
\[
 \mathcal Y(M_r)=\ep^{-rzH}\mathcal Y(x_0)
   +\mathcal K_z\left(zV\mathcal Y+
                   z\sum_i\widetilde C_i\mathcal Y_i\right)(r).
\]
Choose $C_\delta^*$ large enough that
$|z|\|V\|_\infty/\ell\le1/2$ for all $k\le N$. Inversion costs
at most two. Each deletion then costs at most
$2|z|\ep^{C_\delta k}/\Re z$. The free evolution costs at most
$\|\mathcal Y(x_0)\|_2\le\ep^{C_\delta k^2}$, since the test is
bounded on real data, $h^2\dd\nu=\ep^{2W/3}\dd^k x$, and
$|\varphi|\le C_\delta k^2$. At zero switches the formula in
Section~\ref{sec:round} is bounded on $\Re M\ge\delta/2$ by
absolute convergence of the product and its reciprocal factors.

Iterate in decreasing count. Each chain ends at a single datum
or the zero-switch term. It uses at most $N/2$ deletions, with
sum of the counts at these steps $O(N^2)$ and at most $k$ choices
at a step of size $k$. Removing the common weight once and then
the gauge gives
\[
 \left(\int_0^1\|U(M_r)\|_2^2\,\dd r\right)^{1/2}
 \le C_\delta\exp\!\big(C_\delta N^2+C_\delta N\ep^{-X}|Y|\big)
               (2+|Y|)^{N/2}.
\]

For the endpoint take concentric duration disks $B,B'$ about
$s+\ii Y$ of radii $s/4,s/2$. If
$1-\gamma<r<1$ with $\gamma=c_\delta/(2+|Y|)$ sufficiently
small, then $B\subset rB'$ and $r^{-2}\le4$. Apply submean to the
squared angular norm on $B$, change variables from a duration
in $B$ to $rz$ with $z\in B'$, and average in $r$. This gives
\[
 \|U(M)\|_2^2\le
 \frac{C_\delta}{\gamma}
 \int_{B'}\int_{1-\gamma}^1
       \|U(x_0+rz)\|_2^2\,\dd r\,\dd^2 z .
\]
The extra half power of $2+|Y|$ in norm fits
\eqref{vertical:general}. If every first deletion gives zero, only
the potential is present. At $z=s+\ii Y$ contraction of the free
semigroup and Gronwall's inequality give a factor at most
$\exp(C_\delta |z|N\ep^{-X})$ directly at the endpoint. Including
the initial norm and undoing the gauge proves
\eqref{vertical:zero}. The zero-switch formula covers $N=0$ in
both bounds.
\end{proof}

\subsection{A uniform neighborhood of the rotations}

We explain the angular estimate needed before applying the two
clocks. Write $G$ for two degree-one angular lifts, one on each
rim. There are fixed $X_*,\rho>0$ and a neighborhood $\mathcal V$
of the pairs of real rotations on a fixed analytic strip such that
for $M=X+\ii Y$ with $X>X_*$,
\begin{equation}\label{vertical:sup}
 \left\|\sup_{\substack{|M'-M|<\rho\\G\in\mathcal V}}
             |h(x)F(M',Gx)|\right\|_2
 \le C\exp\!\big(C N^2+C N\ep^{-X}|Y|\big)
                  (2+|Y|)^{N/2+1}.
\end{equation}
Here the integrand denotes the continuation from real data, with
the pointwise versions described below.

To prove \eqref{vertical:sup} reserve the last unit of duration for
motion of the angles, as in \cite[\S\S5.2--5.3]{Sewing}. Start at
$M-1$ with the data $U(M-1)$ at every count, using
\eqref{vertical:general} there with $\delta=1$. First take
$G=\mathrm{id}+a$ with maximum $C^3$ norm of the two displacements
at most $\eta$, and let $g_r=\mathrm{id}+ra$. Use a duration $z'$
in a fixed small disk about $1$. For real data pull the density
back as
\[
 u(r,x)=J_\nu(g_r)(x)\,U(M-1+r z',g_r x),
       \qquad J_\nu(g_r)\,\dd\nu=g_r^*(\dd\nu).
\]
For complex data we solve the transformed equation. In the dual
of the graph of $H$ the perturbation of $\partial_r+z'H$ from
the angular change, velocity and regular drift has norm from
angular $L^2$ at most
\[
 C(1+|z'|)\eta+C|z'|\ep^{-(X-1)} .
\]
Indeed the first bound is the graph estimate for the change of
coordinates of \cite[\S5.2]{Sewing}. The drift bound there uses
the regular kernel estimate of \cite[Proposition~4.1]{Sewing},
uniform in the imaginary part along this bounded step. The
transformed trace costs $\ep^{Ck}$ at count $k$ by the same
coordinate calculation, since the survivor Jacobians cancel
and only the inserted angle and its incident chords remain.
The transformed operators depend holomorphically on
finite-dimensional families of motions.

Choose $\eta$ small and $X_*$ large so the displayed perturbation
is bounded by $\Re z'/2$. Use the graph convolution estimate with
weight one. Each chain costs at most $\ep^{CN^2}$ and uses at
most one initial datum at some $k\le N$, or the bounded
zero-switch value. Consequently the height factor in
\eqref{vertical:general} enters once, evaluated at the remaining
count $k$. Replacing $k$ by $N$ and $X-1$ by $X$ costs only a
change in $C$.

For the endpoint apply the submean argument of
\cite[\S5.3]{Sewing} on the two disks for $z'$ and a single
complex scalar $w$ multiplying the whole displacement $a$, with
$w$ near $1$. Rescaling to time $r$ replaces $(z',w)$ by
$(rz',rw)$ by uniqueness. The disks have bounded centers and
fixed margins, so a fixed interval of $r$ near one suffices.
Applying submean first to finite angular projections and then
increasing the projections gives a constant cost in angular norm,
independent of the dimension of the motion family. The endpoint
factor $J_\nu(G)^{-1}h(x)/h(Gx)$ costs at most $\ep^{CN^2}$ by
the sine quotient bounds of \cite[\S5.2]{Sewing}. The result is
$h(x)F(M-1+z',Gx)$ for real data. The construction is holomorphic
in $M$ throughout the late half-plane and in $z'$ near one.
Equality with the construction at center $M-1+z'$ and duration
one follows by uniqueness from real parameters, shrinking the
half-plane by a fixed margin. The same argument identifies the
germ of Section~\ref{sec:maps}. Rotation centers are handled by a
real rotation of each angular list, preserving $h$ and $\nu$.

Finally put the supremum inside the norm as in
\cite[\S5.4]{Sewing} and Section~\ref{sec:maps}. A fixed finite
cover of the rotations suffices. On each patch use complex
coefficients in the real Fourier basis, of size at most
$\ve\ep^{-\sigma_0 j}$ at frequency $j$, with $\sigma_0>0$ fixed.
The larger Cauchy radii $\ve_0\ep^{-\sigma_0 j/2}$ fit in the
$C^3$ ball since $\sum_j(1+j)^3\ep^{-\sigma_0 j/2}<\infty$.
Take $0<\ve<\ve_0$ and halve the time radius as well.
The sum of the norms of the Taylor majorants is bounded by the
preceding estimate times
\[
 2\prod_{j\ge0}\left(1-(\ve/\ve_0)\ep^{-\sigma_0 j/2}\right)^{-4}
 <\infty .
\]
This gives \eqref{vertical:sup} and a pointwise holomorphic version
outside a common null set. For agreement between patches, use
balls of lift differences on a narrower strip, adjusting lifts
modulo $2\pi$. Intersections about real rotations are convex and
meet the real slice when nonempty. Holomorphic uniqueness there
and approximation by Fourier truncations give agreement in
angular norm, first at real times and then on the half-plane.
A countable cover by time disks and countable dense sets on the
overlaps give simultaneous pointwise agreement by continuity.
At fixed counts we can take the union of the exceptional sets
for the finitely many partition indicators. Interior continuity
on real data gives the physical evaluation simultaneously there.

\subsection{The two cap clocks}

\begin{proof}[Proof of Proposition~\ref{vertical:caps}]
Run the two independent disk clocks for time one, freezing an
exhausted rim. This is possible at large depth by
\cite[Lemma~2.1(ii)--(iii)]{Sewing}. Indeed in the normalized
disk the radial speed satisfies $|\dot w|\le3|w|$ while
$|w|\le1/2$, so sufficiently small initial disks remain protected
through time one. We take the depth threshold after choosing the
two protected radii. By \cite[Lemma~6.3]{Sewing}, on real data
\[
 f_\omega(T,\theta)=\mathbb E\big[F_{J'}(M,Gx)\big],
\]
where $x$ denotes the surviving disk angles, $J'$ the reduced test,
and $M,G$ the weld of the two evolved caps. The upper disk list
is reversed with its colors and labels, so its cylinder map is
$x\mapsto\theta-G_2(-x)$ if $G_2$ is its own increasing angle map.
The joint history of disk charts, angles and deletions has a law
independent of $T,\theta$.

Fix the rotation patches and time radius in \eqref{vertical:sup}
first. The two plumbing parameters
$\ep^{-T+\ii\theta},\ep^{-T-\ii\theta}$ tend uniformly to zero as
$\Re T\to\infty$ on any fixed twist strip. By
Section~\ref{sec:lift} and \cite[Lemma~2.1(ii)]{Sewing}, on a
sufficiently narrow fixed twist strip the maps $G$ lie in the
patches with room to spare once $\Re T>A_D$. The angular strip
width can be fixed before $D$. Here $|\Im\theta|$ accounts for
the imaginary translation on the second rim. We use the
holomorphic collar corrections $B_1,B_2$ of
Section~\ref{sec:lift} at the terminal caps. They vanish at zero
plumbing. By compactness for each fixed choice of the radii,
increase $A_D$ until $|B_1+B_2|\le1$ uniformly.

Let $c_i$ be the derivative at zero of the \emph{initial}
normalized chart of cap $i$. In active time $s_i\in[0,1]$ this
derivative becomes $c_i\ep^{s_i}$ by the radial equation
\cite[\S2.6]{Sewing}. Thus
\begin{equation}\label{vertical:center}
 M=T-\log(c_1c_2)-s_1-s_2-B_1-B_2 .
\end{equation}
For the prescribed record all terminal moduli lie within distance
three of the same center $T-\log(c_1c_2)$. The shift of the center
is real. Since $c_i\le1/u_i$, we can further increase $A_D$ to
arrange
\[
 \Re M\ge \Re T-A_D+X_*+10,\qquad
 |\Im M-\Im T|\le1 .
\]
Hence a bounded number of time disks of the radius in
\eqref{vertical:sup} suffices, independently of $D$, even on a
small neighborhood of the given parameters. The centers used in
this cover have imaginary parts $y+O(1)$. In
\eqref{vertical:sup} this shift costs at most $\ep^{C(N+1)}$ at
surviving count $N$. The real-part estimate gives the exponential
factor with $\ep^{A_D-\Re T}$ in \eqref{vertical:record}.

For each pair of deletion histories the marginal measure of $x$
is $h p\,\dd\nu$, with an exhausted rim contributing its history
probability on a point. By independence and
\cite[Lemma~6.2 and \S6.3]{Sewing},
\[
 \sum_{\rm histories}\|p\|_2\le C\ep^{CN_0^2}.
\]
If the relative order of the two lists of deletions is specified,
each resulting measure is dominated by the product measure for the
two lists. There are at most $2^{N_0/2}$ interleavings, which fit
the same estimate. On each such history $J'$ is fixed. Let $B(x)$
majorize the supremum of $|h(x)F_{J'}(M,Gx)|$ over the patches and
disks just chosen, by summing their pointwise majorants. Then
\[
 \int \frac{B(x)}{h(x)}\,h(x)p(x)\,\dd\nu(x)
        \le \|B\|_2\|p\|_2 .
\]
The inequality uses the angular marginal before observing the
terminal charts. It permits evaluation at the actual correlated
charts and angles. Since $N\le N_0$, summing this bound gives
\eqref{vertical:record} with both constants independent of $D$.
The same local majorants justify holomorphic integration.
Agreement on the real parameters and uniqueness give periodicity
and agreement with the continuation in Section~\ref{sec:maps}.
\end{proof}

\subsection{Summation over the exterior records}

\begin{proof}[Proof of Theorem~\ref{vertical:graph}]
We use the finite-list construction of \cite[\S\S7.1--7.3]{Sewing}.
We give the details of its application because different edges
may be continued to unrelated heights.

Choose for each edge a compact real range starting at $d$ or a
late ray, with all real twists. On the compact edges take the
collars with slack down to $d/2$. On each late edge put $D$
disjoint buffered bands of fixed ratio at each end and choose
the protected radii inside the bands. The depth threshold is
chosen last, to allow both a protected overlap and the unit clocks
of Proposition~\ref{vertical:caps}. For a finite list of real
tuples the matching collars of \cite[Lemma~2.1]{Surface} allow a
common preparation on the vertex surfaces. For each listed edge
parameter the middle annulus has separate developments $\zeta$
and $\ep^{-T_e+\ii\theta_e}/\zeta$ on the disjoint matching bands.

Expose the marked pieces, requiring the short arms in the mark
disks. These arms are necessary since there are no singletons.
With the frame and site normalizations their total weight is at
most $CD_0$ by \cite[Lemma~A.4]{Surface}. Peel the end disks and
retain the exposed joins. Conditional on a stopping transcript,
the unexamined annuli are disjoint samples of fresh fair sites.
For formal open terminal partitions $\pi_e$ let
$J_\omega((\pi_e)_e)$ indicate that the exposed joins and all
$\pi_e$, after equivalence closure and restriction to the marks,
give the prescribed partition. Here $\omega$ denotes the full
exterior record. This closure includes paths returning to an
annulus through other pieces, including at a self-gluing.

Write $E_{\rm c}$ for the compact edges. The approximating finite
measures $\mu$ on kept records have the joint bound
\begin{equation}\label{vertical:tail}
 \mu\{N_e\ge k_e\text{ for all }e\}
 \le C_D D_0
  \prod_{e\in E_{\rm c}}\ep^{-\alpha k_e^2}
  \prod_{e\in E_{\rm l}}\ep^{-\beta D k_e^2}.
\end{equation}
Here $N_e$ is the total switch count on edge $e$ before the analytic
clocks. The exponent $\alpha>0$ can be fixed using $d$ and $\beta>0$ is
independent of $D$. Indeed before any small-gap restart a total
of at least $k_e$ switches forces at least $k_e/4$ disjoint open
crossings of the preassigned bands on one end. The dominating
events on different edges concern disjoint fresh sites given the
initial exterior. Summing over end choices and applying
\cite[Lemma~7.2 and \S7.2]{Sewing} gives \eqref{vertical:tail}.
Successful restarts can only decrease the counts. This argument
precedes the test $J_\omega$ and permits arbitrary dependencies
among the exposed joins.

For each edge let $p_{e,\omega}(\pi_e)$ be the continued expectation
of the indicator of $\pi_e$ for its prescribed pair of caps.
The finite approximants are
\begin{equation}\label{vertical:mixture}
 H_\mu(T,\theta)=
 \int\sum_{(\pi_e)_e} J_\omega((\pi_e)_e)
                  \prod_e p_{e,\omega}(\pi_e)\,\dd\mu(\omega).
\end{equation}
The weights and records are common to the list. More precisely,
enumerate a countable dense set of real tuples. For its first $j$
members one can choose a count cutoff by \eqref{vertical:tail}
and then a positive gap cutoff by \cite[Lemma~7.2]{Sewing}
so the total discarded weight tends to zero with $j$ in mesh
limsup. At these fixed cutoffs \cite[Lemma~7.3]{Sewing} gives
uniform comparison in variation, taking the mesh limit at fixed
charts and tuples and then removing chart errors. On real data
telescoping the product of probability laws costs at most the sum
of the variation errors against $J_\omega$. The diagonal choice
of chart accuracies and meshes of \cite[\S7.3]{Sewing} therefore
gives finite measures $\mu_j$ with \eqref{vertical:tail} for which
$H_{\mu_j}$ tends to the physical density at every listed tuple.
Only the real parameters enter this preparation.

On compact edges \cite[Proposition~6.1(i)]{Sewing} gives
$|p_{e,\omega}(\pi_e)|\le C_\eta\ep^{\eta N_e^2}$ for arbitrary
$\eta>0$ by narrowing the complex neighborhood. On late edges
use \eqref{vertical:record}. There are at most $N_e/2+2$ open
terminals per edge, including the possible constant open rims.
Thus the number of formal partitions is at most
$C_\eta\ep^{\eta N_e^2}$ by $\Bell(k)\le k^k$ for $k\ge1$.
Choose $2\eta<\alpha$, then $D$ so that $\beta D>C+\eta+1$
for the quadratic coefficient of \eqref{vertical:record}. This
is possible before increasing the threshold $A_D$. Fix
$A>\max(d,A_D)$ large enough for the late preparation and take
the compact range through $A+2$. The complex neighborhood for
the compact bound may now be chosen.

Take absolute values in \eqref{vertical:mixture} and sum over
exact count tuples using \eqref{vertical:tail}. The compact factors
are bounded by convergent Gaussian sums. For a late edge put
$y=\Im T_e$, $v=\ep^{A_D-\Re T_e}|y|$ and $b_y=\log(2+|y|)$.
Up to fixed constants the remaining factor is at most
\[
 \sum_{k\ge0}\exp\!\left(-k^2+Ckv+(k/2+1)b_y\right)
       \le C'\exp\!\left(C'v^2+C'b_y^2\right)
\]
by completing the square. Absorb $\ep^{2A_D}$ into the
graph-dependent constant. This proves \eqref{vertical:joint}
uniformly for the approximants.

On each product of the stated ranges the finite sums are jointly
holomorphic. Normality gives a subsequential limit which agrees
with the physical density on the dense real list and hence on
the real product by continuity \cite[Theorem~A.1]{Surface}.
The one-variable identity theorem applied successively gives
uniqueness from real boxes. The depth domains overlap in a
connected set containing a real interval. Their product
intersections therefore give agreement for all choices of late
edges. Taking a common neighborhood and twist strip over the
finitely many choices proves the assertion.
\end{proof}
\section{Absolute sums for distinct through connections}\label{sec:through}

For a test that vanishes at every deletion, the angular evolution
stays at one pair of switch counts. We use this fact twice. It gives
a vertical bound with a cost at most linear in the switch count per
unit of imaginary depth. It also limits how far in the vertical
direction we have to go to separate all powers of the logarithm.
Together these estimates give an absolute sum that can be integrated
over arbitrarily large counts.

Fix a pair of capped records $\omega$ with $n,m$ switches,
$N=n+m$, and a test $\Phi$ of the open terminal partition with
$\|\Phi\|_\infty\le1$, including any fixed exterior identifications.
We require that \emph{each reduced test is identically zero}.
The reductions of \cite[Proposition~4.4]{Sewing} first restore an
isolated terminal for a disappearing open run, or join the two open
neighbors of a disappearing closed run, and only then impose the
exterior identifications. The requirement includes both faces when
there are two switches on a rim.

For example, put $r\ge2$ open runs on each rim, alternating with
closed runs. Require exactly $r$ distinct connections across the
annulus in a prescribed bijection, with no further identifications.
Losing an open run isolates one of the required terminals. Losing a
closed run identifies two that must be distinct. For a cyclically
compatible bijection and fixed separated starts this test has positive
expectation. In a round cylinder draw disjoint strips joining the
prescribed open arcs, with a strip joining closed arcs between each
successive pair. These strips can follow parallel sloping lines after
adjusting the endpoints within collars. Crossings of the indicated
colors suffice. Finitely many overlapping crossing boxes per strip,
the Russo--Seymour--Welsh bounds and positive association within
each strip give a positive lower bound as the mesh goes to zero.
Opposite colors use disjoint sites. The annular comparison
\cite[Proposition~3.1]{Sewing} transfers this example to the caps.
For the angular evolution of Fourier sums of cyclic matchings see
Gandolfi~\cite[Section~12, proof of Lemma~12.3]{Gand}.

Write $f_\omega(T,\theta)$ for the limiting expectation, with
plumbing parameter $\exp(-T+\ii\theta)$. At each fixed $N$ we have
the expansion of Sections~\ref{sec:lift} and~\ref{sec:maps},
\begin{equation}\label{through:expansion}
 f_\omega(T,\theta)
   =\sum_{\lambda,j,p} a_{\lambda j p} \ep^{-\lambda T}T^j\ep^{\ii p\theta},
 \qquad j\in\Z_{\ge0},\quad p\in\Z .
\end{equation}
Here $\lambda\ge0$ is radial order, $j$ is logarithmic degree and
$p$ is spin. The coefficients depend on the caps and the test.
We always take the triangular site mesh limit at fixed parameters
before varying the depth.

\begin{theorem}\label{through:sum}
On a compact interval $I$ with $\exp(-\min I)<u_1u_2$ there exist
$c,C>0$ depending only on $I$ and the protected and outer radii such
that, under the reduction hypothesis above,
\begin{equation}\label{through:bound}
 \sum_{\lambda,j,p}\ep^{c(\lambda+|p|)} |a_{\lambda j p}|
    \sup_{T\in I}\big|\ep^{-\lambda T}T^j\big|
       \le C\exp(C N^2).
\end{equation}
This holds for all distinct angles on each rim. The estimate holds
also for any fixed derivatives in depth and twist of the individual
terms at real twists, with adjusted constants and possibly smaller $c$.

For the late records of Section~\ref{sec:vertical} with $D$ buffer
bands, one can take the depth variable to be $z=T-A_D$, increasing
$A_D\ge0$ as needed for the cap bounds. On any compact interval in
$z>0$, the estimate in this variable, including its prefactor, then
has constants independent of $D$. For the original powers of $T$
on $T\ge A_D+2$, the prefactor may depend on $D$, with $c$ and the
coefficient of $N^2$ independent of $D$.
\end{theorem}

In particular, a common positive measure of records independent
of depth and twist, with
mass at $N\ge k$ bounded by $C_D\exp(-\beta D k^2)$, $\beta>0$
independent of $D$, admits termwise integration for sufficiently
large $D$ in the late range. Here the tests on the records must
satisfy the reduction hypothesis. This is the tail supplied by the
fresh bands in \cite[Section~7.2]{Sewing}. The assertion also allows
a factor $\exp(o(N^2))$ in the mass bound.

For $N=0$ the assertion follows from the constant tests and the
holomorphic factor of the free crossing in Section~\ref{sec:lift}.
In the translated coordinate one chooses $A_D$ so that
$\ep^{-A_D}/(u_1u_2)$ is uniformly small. The doubled Green
bound then puts the argument of the product in a fixed smaller disk
even on a fixed twist strip and at $\Re z=0$. Cauchy estimates give
the asserted uniformity. There are no logarithmic powers of positive
degree in this case. We take $N\ge2$ for the rest of the proof.

\subsection{A bound on vertical lines after changing the angles}

Fix $s$ with $\ep^{-s}<u_1u_2$. We first prove that for some
$\sigma>0$,
\begin{equation}\label{through:physical}
 |f_\omega(T,\theta)|\le C\exp\big(CN^2+CN|\Im T|\big),
 \qquad \Re T\ge s,\quad |\Im\theta|\le\sigma .
\end{equation}
This is a bound on the physical logarithm, where the exponential
and logarithmic variables in the lift vary together. We will need
the independent logarithm later to justify a maximization over all
orders.

Run the independent disk clocks of
\cite[Lemmas~6.2 and~6.3]{Sewing} for a common time $S\in(0,1]$
short enough to leave protected radii $u_i'$ with
$\ep^{-s+\sigma}<u_1'u_2'$ and some slack. Only the histories
without deletions contribute. We work first with their terminal
caps and estimate the pullback
\[
 U_g(M,x)=h(x)F(M,g(x))
\]
in $L^2(\nu)$ on the original angular chambers. The doubled Green
estimate of Section~\ref{sec:lift} gives $\Re M\ge\delta>0$ and
$|M-T|\le C$ uniformly. At real rotations of the two lists,
Section~\ref{sec:vertical} gives
\begin{equation}\label{through:start}
 \|U_g(M)\|_2\le C_\delta
 \exp\big(C_\delta N^2+C_\delta N\ep^{-\Re M}|\Im M|\big).
\end{equation}
Indeed rotations preserve $h$ and $\nu$, and there is no source
from a smaller count.

\paragraph{Choosing the path.}
The root variable of the fixed-count expansion has a denominator
$L$ that can depend on $N$. To use a common family of paths, vary
the doubled plumbing parameters themselves by
\[
 t_\pm(r)=r\exp(-T\pm\ii\theta_r),\qquad
 \theta_r=\Re\theta+\ii r\Im\theta,\qquad 0<r\le1.
\]
Write $M_r,g_r$ for the resulting modulus and maps. As in
Section~\ref{sec:lift}, carry both lifts back to the terminal
torus by the real-linear map
\[
 \mathcal L_r(w)=w+\ii(M-M_r)\frac{\Im w}{\Re M_r}.
\]
It fixes the horizontal period and sends $\ii M_r$ to $\ii M$.
Thus the curves remain admissible throughout. At $r=0$ the path
starts at real rotations. In fact $M_r-M=-\log r+O(1)$ and the
imaginary parts of the lifts on the circles are $O(r)$. The
real-linear formula extends to a smaller strip in the angular
argument by reflection.

To check the branch selected by Section~\ref{sec:maps}, put
$r=v^L$ for $0\le v\le1$ and interpolate the factor of
$\ii\Im\theta$ in $\theta_r$ between $v$ and $v^L$. The whole
homotopy lies in the strict bidisk. At each stage use the same
period identification with the terminal torus. Its correction
ratio stays bounded and the imaginary parts tend uniformly to
zero at $v=0$. The paths have the same endpoints, so local
uniqueness of the continued germs gives the same terminal branch.

With the $r$ parametrization the paths form a compact family on a
common smaller strip, independently of $N$. To see this, bound the
real twist modulo $2\pi$ and use compactness of the terminal caps
in kernel convergence. The unbounded imaginary part of $M$ enters
the angular kernels only modulo $2\pi$, and cancels in $M-M_r$
apart from bounded corrections. As $\Re M\to\infty$ the plumbing
tends to zero, giving the separate circle embeddings and the limiting
kernels. For fixed $r>0$ the correction ratio then tends to zero,
and the $O(r)$ bound at the other endpoint is uniform. Hence all
the kernel and divided difference estimates of
Section~\ref{sec:maps} hold on neighborhoods of these paths with
a common positive margin.

\paragraph{The cost of an angular motion.}
Use a line of maps $g$ with complex motion parameter $w$ in a unit
disk, with a fixed larger admissible disk as margin. We allow also
a small disk in $M$. In the notation of Section~\ref{sec:maps} the
two weak equations here read
\begin{equation}\label{through:weak}
 HU_g=B_r U_g-A\partial_M U_g,\qquad
 \partial_w U_g=B_v U_g,\qquad
 B_b=b\cdot\nabla+\tfrac13 b\cdot\nabla W .
\end{equation}
Here $r$ now denotes the regular drift in the transformed equation.
With $a_i=g'(x_i)$ on the appropriate rim, $A=N^{-1}\sum_i a_i^2$
and $v_i=(\partial_w g)(x_i)/a_i$. The components of $r,v$ and
their first two spatial derivatives are uniformly bounded, since
the pair sum in $r$ has the factor $1/N$. The scalar part of the
bilinear transpose
\[
 B_b^*=-b\cdot\nabla-(\operatorname{div} b+b\cdot\nabla W)
\]
and its first derivative in each coordinate cost $O(N^2)$ by the
same-rim divided differences. The bounds for $A$ and each first
derivative are $O(1)$. Their Taylor coefficients of order $j$ in
$w$ gain a factor $\rho^j$ with fixed $\rho<1$ by Cauchy's formula.

Let $R=(H+\Lambda)^{-1}$, $\Lambda\ge N^2$. On the eigenpolynomial
core the form identity and the weighted divergence formula of
\cite[Section~5.2]{Sewing}, from \cite[Lemma~5.7]{Sphere}, give
\begin{equation}\label{through:resolvent}
 \|R\|\le\Lambda^{-1},\qquad
 \|\nabla R\|\le C\sqrt{N/\Lambda},\qquad
 \|\nabla^2 R\|\le N/3 .
\end{equation}
The derivative norms use the Euclidean and Hilbert--Schmidt sums.
Indeed, for $D_\nu=\Delta+(4/3)\nabla W\cdot\nabla$ the divergence
identity bounds the squared Hessian norm by $\|D_\nu Rf\|_2^2$
because $-\nabla^2 W$ is nonnegative. The nonnegative constant
in $H=-(3/N)D_\nu+\mathrm{const}$ gives the last bound.

Write subscripts for motion coefficients. For $b=r,v$ it follows
that
\begin{align}
 \|R(B_b)_j\|+\|RA_0(B_v)_j\|
     &\le C\rho^j N/\sqrt{\Lambda},\nonumber\\
 \|R(B_r)_0(B_v)_j\|&\le C\rho^j N^2,\qquad
 \|RA_j\|\le C\rho^j/\Lambda .\label{through:operators}
\end{align}
For one derivative the transposed vector field costs $O(\sqrt N)$
times the gradient norm, and $N^2/\Lambda\le N/\sqrt\Lambda$.
For the product, transpose in reverse order on the core. The second,
first and zeroth order contributions are bounded, apart from
$C\rho^j$, by
\[
 N\|\nabla^2R\|+N^{5/2}\|\nabla R\|+N^4\|R\|
 \le C\big(N^2+N^3/\sqrt\Lambda+N^4/\Lambda\big).
\]
These core estimates extend in the weak equations as in
Section~\ref{sec:maps}.

Fix a target Taylor order $q\ge1$. Use nested $M$-disks with
a margin $c_1/q$ lost at each step, for a fixed total loss $c_1$.
Let $X_k$ be the supremum of the norm of the $w^k$ coefficient
$U_k$ on disk $k$. The second equation in \eqref{through:weak} gives
\[
 k U_k=\sum_{j<k}(B_v)_j U_{k-1-j}.
\]
In the first equation add $\Lambda U_k$ to both sides at order $k$
and apply $R$. In $R[\Lambda+(B_r)_0-A_0\partial_M]U_k$ use
the preceding substitution. Since $v$ is independent of $M$,
the derivative costs $Cq$ on the earlier coefficients. By
\eqref{through:operators} the resulting bound for $1\le k\le q$ is
\begin{align*}
 X_k &\le
 \frac{C(N\sqrt\Lambda+N^2+qN/\sqrt\Lambda)}{k}
      \sum_{j<k}\rho^j X_{k-1-j}\\
 &\hspace{8mm}{}+
 C\big(N/\sqrt\Lambda+q/\Lambda\big)
      \sum_{j=1}^k\rho^j X_{k-j}.
\end{align*}
Choose $\Lambda=D_0(N^2+q)$ with $D_0$ large and fixed. The
coefficient of the second sum times $\sum_{j\ge1}\rho^j$ is then
at most $1/2$. The running maximum through $k$ increases by a factor
at most $1+C'(N^2+N\sqrt q)/k$. Thus with
$K=\lceil C'(N^2+N\sqrt q)\rceil$ and $0<x<1$,
\[
 X_q\le X_0\binom{q+K}{q}
       \le X_0 x^{-q}(1-x)^{-K-1}
       \le X_0\exp(C_\ve N^2+\ve q)
\]
for each $\ve>0$, by first taking $x$ close to one and then using
$N\sqrt q\le a q+N^2/(4a)$ with $a$ sufficiently small. This sums
the motion series on any fixed smaller disk at cost $\exp(CN^2)$.
A finite number of such disks covers the paths, with the total
$M$-margin apportioned in advance. Starting with
\eqref{through:start} therefore gives the right side of
\eqref{through:physical} in angular norm on each terminal patch.

\paragraph{Integration over the clocks.}
For fixed $T,\theta$ the possible $M$ lie within bounded distance
of $T$. Use finitely many disks there and the analytic map patches
of Section~\ref{sec:maps}. The preceding bounds hold in arbitrary
finite spans of perturbations within a common $C^6$ ball, by applying
the line estimate in each direction. On a small analytic patch the
real Fourier coordinates of the map increments, now allowed complex
values, have moduli at most $\epsilon\ep^{-\eta k}$ at frequency
$k$. Choose $\epsilon_0>\epsilon$ with the larger polydisks of radii
$\epsilon_0\ep^{-\eta k/2}$ still inside the $C^6$ ball. Cauchy
estimates for the sum of absolute Taylor terms cost at most
\[
 \prod_{k\ge0}\big(1-(\epsilon/\epsilon_0)\ep^{-\eta k/2}\big)^{-4}
\]
for the two circle maps, and a constant for the time disk. Thus
the same bound holds for the $L^2$ norm of the \emph{pointwise}
supremum on the smaller patch. The series and agreement on
countable dense sets give the simultaneous versions of
Section~\ref{sec:maps}.

Let $B(x)$ be the resulting majorant, summed over patches. The
angular marginal on survival is $h p\,\dd\nu$ with
$\|p\|_2\le C\exp(CN^2/S)$ by \cite[Lemma~6.2]{Sewing} and
independence. The actual clocks evaluate $U_g/h$ at their own maps
and angles. Their integrated absolute value is at most
$\int Bp\,\dd\nu\le\|B\|_2\|p\|_2$, since restricting to any patch
only decreases the marginal. This proves \eqref{through:physical}
for the continuation of the clock average, without conditioning on
the terminal maps. The branch check and real agreement identify it
with \eqref{through:expansion}.

\paragraph{Uniform late constants.}
For $z=T-A_D$ take $s>0$ in the $z$ variable and use unit clocks.
By increasing $A_D$ we may keep $\Re M\ge4$ and use a fixed
neighborhood of the rotation pairs on a common strip as in
Section~\ref{sec:vertical}. To count the time disks, fix the
initial record and write $c_i^0$ for its normalized chart
derivatives at zero. The terminal derivatives are $c_i^0\ep^{s_i}$
where $0\le s_i\le1$ is the active duration
\cite[Section~6.2]{Sewing}. Increase $A_D$ further so that
$|B_1+B_2|\le1$ uniformly in the doubled weld of
Section~\ref{sec:lift}. This is possible by compactness for each
$D$ and vanishing at zero plumbing. Consequently
\[
 M=T-\log(c_1^0 c_2^0)-s_1-s_2-B_1-B_2
\]
lies in a disk of radius three about $T-\log(c_1^0 c_2^0)$.
The center shift is real. A bounded number of disks suffices
independently of $D$, and $|\Im M|\le|\Im T|+1$. Hence
\eqref{through:physical} in $z$ holds on $\Re z\ge s$ with a
common twist strip and all constants independent of $D$.

\subsection{How many logarithmic powers have to be separated?}

Decompose into characters of cyclic change of first label on each
nonempty rim. This is a sum of at most $(N+1)^2$ components. Each
is an average with phases of tests with the corresponding shifted
run colors and labels, so the bound \eqref{through:physical} applies
to each. Fix one component. Choose an active rim of size $k$ with
character $\ell$ in the convention of Section~\ref{sec:round}.
For the moment let $p$ denote spin on this rim in the round
expansion. For each residue $\alpha$ modulo one represented through
radial order $P$, let $m_\alpha$ be one plus the maximum logarithmic
degree there, over all spins and orders in that residue through $P$.

\begin{lemma}\label{through:multiplicity}
For both the round and the capped expansion of this component,
each nonzero order satisfies $\lambda\ge c_0N^2$ with absolute
$c_0>0$, and
\begin{equation}\label{through:budget}
 \alpha\in(12k^2)^{-1}\Z/\Z,\qquad
 \sum_\alpha m_\alpha\le C\sqrt{1+P}.
\end{equation}
These assertions also hold after a fixed real translation of depth.
\end{lemma}

\begin{proof}
At round order $\lambda$ the possible predecessors in the equations
for $U=hF$ have orders $\lambda-b$ for positive integers $b$ and
spins $p'$ with $|p-p'|\le b$. Indeed same-rim corrections have even
order and spin shift zero, and an opposite-rim frequency $l$ has
order $(2a+1)l$, $a\ge0$, with shift $\pm l$
\cite[Section~4, Proposition~4.1]{Sewing}. There are no terms from
deletions. The individual equations permute under cyclic change of
first label, and the averaged equation preserves the character.
Comparison is legitimate on the global heat core for the averaged
equation and on smooth interior tests for each tip, by the diagonal
uniqueness of Section~\ref{sec:round}.

Recall the rise argument of Section~\ref{sec:arithmetic}. Write $d$
for the degree at a nonzero node $(\lambda,p)$ and $d_*$ for the
largest degree among nonzero possible predecessors, with empty
maximum $-1$. When $d>d_*$ the top coefficient $U_d$ belongs to
the $\lambda$ eigenspace of $H$. If $d>d_*+1$, comparison one
degree lower gives $(H-\lambda)U_{d-1}=-dU_d$ weakly, impossible
by testing against $\overline{U_d}$ in the bilinear convention,
since $H$ is real and self-adjoint. Call $d=d_*+1$ a rise. Going backwards
through predecessors of maximal degree, the order drops at least
one at each step. The resulting chain has at least $d+1$ rises,
all in one residue. At its first rise the constant term of $H$
already bounds the order below by
\[
 \frac{n(n^2-1)+m(m^2-1)}{12N}\ge N^2/64 ,
\]
using that a nonempty rim has at least two switches.

At a rise the homogeneous tip equations for $U_d$ on this rim
have operators
\[
 3\partial_i^2+
 \sum_{j\ne i}\cot\big((x_i-x_j)/2\big)(\partial_i-\partial_j)
       -(k^2-1)/12
\]
with eigenvalue $-\lambda$, as derived in
Section~\ref{sec:arithmetic}. Take a maximal frequency orbit in
dominance order, with decreasing frequencies
$a_i\in\ell/k+\Z$, $\sum_i a_i=p$. The maximal orbit calculation
of \cite[Section~7.5]{Sphere} gives
\[
 \lambda=(k^2-1)/12+3a_i^2+\sum_{j\ne i}|a_i-a_j|,\qquad
 i=1,\ldots,k .
\]
Indeed each pair of swapped monomials contributes the absolute
difference at the endpoints of its range after negating the
operator, and only more balanced terms in between. Such inward
transfers cannot reach the maximal orbit. Subtraction across a
strict drop at $r$ yields $3(a_r+a_{r+1})=2r-k$, so there is at
most one drop.

If all frequencies equal $a=\ell/k+z_0$, $z_0\in\Z$, we have
\[
 \lambda=(k^2-1)/12+3a^2,\qquad
 12(\lambda\pm p)+1=(k\pm6a)^2 .
\]
For a drop of integer size $b>0$, put $v=2r-k$. The two values are
$v/6\pm b/2$, so $6\ell/k$ is integral and
\[
 6p=v(k+3b),\qquad 12\lambda+1=(k+3b)^2+v^2,\qquad
 12(\lambda\pm p)+1=(k+3b\pm v)^2 .
\]
This proves the residue restriction at rises and hence everywhere.

When $6\ell/k$ is nonintegral, only the constant case occurs.
There are at most $C\sqrt{1+P}$ choices of $z_0$ through order $P$.
Choose one maximal-degree chain for each residue. An order can
occur only once on a chain and belongs to only one residue, giving
the sum bound. When $6\ell/k$ is integral, there are at most twelve
residues. Along each chain read forwards, $\lambda\pm p$ are
nondecreasing. At successive rises the two nonnegative square
roots of $12(\lambda\pm p)+1$ are integers and their sum strictly
increases. Each is at most $\sqrt{24P+2}$ since both radicands
are nonnegative. This gives \eqref{through:budget} in this case too.

Finally, project the initial lists before taking the clock average.
On survival a cyclic relabeling relabels the Brownian motions and
the lifted angles, leaving the disk evolution unchanged. Neither
the drivers nor the maps depend on the color of the first run.
Reversing the upper list reverses the character index if necessary
\cite[Sections~6.1--6.2]{Sewing}. Every history with a loss has
zero contribution for every translate. Thus we average the projected
round law. The substitutions of Sections~\ref{sec:maps}
and~\ref{sec:arithmetic} add nonnegative integers to radial order
and translate the logarithm by a function analytic in the doubled
plumbing variables. They preserve the residue and cannot raise the
degree. The same holds for a fixed translation of depth.
\end{proof}

\subsection{Interpolation on a finite vertical segment}

Write $z=T$ or $z=T-A_D$ and fix $\theta$ in a smaller closed
strip. For one cyclic component write
\[
 f(z)=\sum_{\lambda,j} c_{\lambda j} \ep^{-\lambda z}z^j ,
\]
suppressing the dependence of $c_{\lambda j}$ on $\theta$. Denote
its truncation through order $P$ by $f_P$. We need an estimate for
all coefficients through $P$ using a segment of length $O(\sqrt P)$.

\begin{lemma}\label{through:interpolate}
For $P\ge1$ and $t\in\R$, with empty maximum zero,
\begin{equation}\label{through:finite}
 \max_{\lambda\le P,j}|c_{\lambda j}|\ep^{-t\lambda}
 \le \exp\!\big(C\sqrt{1+P}\log(2+P+|t|)\big)
       \max_{0\le y\le C\sqrt{1+P}} |f_P(t+\ii y)|.
\end{equation}
The constants are independent of the counts.
\end{lemma}

\begin{proof}
Suppose $f_P\ne0$ and set $J=\sum_\alpha m_\alpha$ for this
truncation. Translation $S$ by $2\pi\ii$ acts on a term of residue
$\alpha$ by $\omega_\alpha=\ep^{-2\pi\ii\alpha}$ times translation
of its polynomial. Thus $(S-\omega_\alpha)^{m_\alpha}$ kills that
entire residue by finite differences. To retain only $\alpha$, set
\[
 Q_\alpha(X)=\prod_{\beta\ne\alpha}
   \left(\frac{X-\omega_\beta}{\omega_\alpha-\omega_\beta}
   \right)^{m_\beta}
\]
and multiply by the Taylor polynomial of $1/Q_\alpha$ through
degree $m_\alpha-1$ at $\omega_\alpha$. The product $E_\alpha$
has degree less than $J$. It is one modulo
$(X-\omega_\alpha)^{m_\alpha}$ and zero modulo the corresponding
powers at all other roots. Hence $E_\alpha(S)f_P$ is the desired
partial sum.

Distinct roots have distance at least $\delta_0=c/(1+N)^2$ by
\eqref{through:budget}. The coefficient $\ell^1$ norm of
$Q_\alpha$ is at most $(2/\delta_0)^J$. On the disk of radius
$\delta_0/3$ about $\omega_\alpha$ each individual inverse factor
before raising to a power has modulus at most two. Cauchy's bound
for Taylor coefficients, followed by expansion of powers of
$X-\omega_\alpha$, therefore gives
\[
 \|E_\alpha\|_{\ell^1}\le\exp\big(CJ\log(2+N+J)\big).
\]

For $0\le y\le2\pi$, put $w_l=t+\ii y+2\pi\ii l$,
$0\le l<m_\alpha$. The values
$\omega_\alpha^{-l}(E_\alpha(S)f_P)(w_l)$ are the values at $w_l$
of the polynomial
\[
 \sum_{j<m_\alpha} w^j
    \sum_{\substack{\lambda\le P\\\lambda\equiv\alpha\bmod 1}}
             c_{\lambda j}\ep^{-\lambda(t+\ii y)}.
\]
Fewer than $2J$ translates are needed. Since the points are at
least one apart, the sum of coefficient norms of the Lagrange
basis is bounded by $J(1+|t|+2\pi(J+1))^J$, by multiplying the
linear factors in each numerator. This recovers each inner sum
at that cost. Multiply by $\ep^{\ii\lambda y}$ and integrate with
$\dd y/(2\pi)$ to isolate $c_{\lambda j}\ep^{-t\lambda}$, using
the integral frequency differences in the residue. Now
$N\le C\sqrt P$ and $J\le C\sqrt{1+P}$ by
Lemma~\ref{through:multiplicity}, which gives \eqref{through:finite}.
\end{proof}

\subsection{Absorbing the infinite tail}

Take $s$ strictly below the desired interval in $z$, retaining
strict clearance, or $s>0$ in the translated case. For fixed
$N,\theta$ the numbers $|c_{\lambda j}|\ep^{-s\lambda}$ are
bounded. Indeed in the lift of Section~\ref{sec:maps} use the
exponential variable on the circle of radius $\ep^{-s/L}$ and
the independent logarithm on the unit circle. In the translated
case substitute the factor $\ep^{-A_D/L}$ in the exponential
variable and add $A_D$ to the independent logarithm first. Cauchy's
formula gives the assertion, with no uniformity in $N$ needed here.
On the physical logarithm we have the separate uniform estimate
\eqref{through:physical}.

For $B\ge1$ put
\[
 g(v)=B\sqrt v\big(N+\log(\ep+v)\big),\qquad
 A=\max_{\lambda,j}|c_{\lambda j}|\ep^{-s\lambda-g(\lambda)} .
\]
This maximum exists since $g(v)\to\infty$ and there are finitely
many terms below each order. Assume $A>0$ and choose a maximizing
order $\lambda\ge c_0N^2$. Choose a large absolute integer $R$ so
that $R\lambda\ge1$ and
\[
 g(v)\le \frac{v}{8\lambda}g(\lambda)\qquad(v\ge R\lambda).
\]
Indeed for $v\ge\lambda$ the ratio to $g(\lambda)$ is at most
$\sqrt{v/\lambda}\,(1+\log(v/\lambda))$. In
\eqref{through:finite} take
\[
 P=R\lambda,\qquad t=s+\frac{3g(\lambda)}{4\lambda}.
\]
We have $|t|\le |s|+CB$ because $N\le C\sqrt\lambda$ and
$\lambda$ is bounded away from zero. Hence, for all sufficiently
large $B$ fixed after $R$, the exponent in
\eqref{through:finite} is at most $g(\lambda)/16$. Indeed it is
bounded by $C_{R,s}\sqrt\lambda\big(\log(\ep+\lambda)+\log(1+B)\big)$.

On the times used in \eqref{through:finite}, the modulus of the
tail $f-f_P$ is at most
\begin{equation}\label{through:tail}
 A\sum_{v>P} C\sqrt{1+v}\,
  \exp\!\left(g(v)-\frac{3v}{4\lambda}g(\lambda)\right)
  \big(1+|t|+C\sqrt{1+P}\big)^{C\sqrt{1+v}},
\end{equation}
where $v$ runs over radial orders and we used
\eqref{through:budget} for the degrees. The last power is at most
$\exp(g(v))$ for $B$ large, by the same logarithmic dependence on
$B$. The two exponential costs together with the damping are then
bounded by $\exp(-v g(\lambda)/(2\lambda))$. In each interval
$[r\lambda,(r+1)\lambda)$, $r\ge R$ integral, the residue lattice
gives at most $C(1+N)^2(1+\lambda)$ orders. Including the degree
factor costs at most $C(1+\lambda)^3(1+r)$ there. Thus
\eqref{through:tail} is at most
\[
 CA(1+\lambda)^3\sum_{r\ge R}(1+r)\ep^{-r g(\lambda)/2}
       \le A\ep^{-2g(\lambda)} .
\]
For the last inequality take $R\ge10$ and increase $B$, using that
$g(\lambda)$ dominates $\log(1+\lambda)$ uniformly and has a lower
bound proportional to $B$.

The left side of \eqref{through:finite} is at least
$A\exp(g(\lambda)/4)$. For the full function on the right,
\eqref{through:physical} gives $C\exp(CN^2+C_R N\sqrt\lambda)$.
Increase $B$ also to ensure $C_R N\sqrt\lambda\le g(\lambda)/16$.
Combining the estimates gives
\[
 A\ep^{g(\lambda)/4}
 \le \ep^{g(\lambda)/16}
       \left(C\ep^{CN^2+g(\lambda)/16}+A\ep^{-2g(\lambda)}\right).
\]
Absorbing the last term proves $A\le C\exp(CN^2)$. In particular,
at \emph{every} order,
\begin{equation}\label{through:coefficients}
 |c_{\lambda j}|\le C\exp\!\left(
    CN^2+s\lambda+B\sqrt\lambda\big(N+\log(\ep+\lambda)\big)
                         \right).
\end{equation}
All choices in this estimate are independent of the initial
fixed-count Cauchy bound.

\subsection{Summation and the return to the original depth}

For every $\ve>0$ the last term in the exponent of
\eqref{through:coefficients} is at most
$\ve\lambda+C_\ve(1+N^2)$ by Young's inequality and
$\log(\ep+\lambda)=o(\sqrt\lambda)$. The estimate holds on the
whole smaller twist strip. Fourier inversion on its two boundary
lines supplies an additional factor $\ep^{-\sigma'|p|}$ for some
$\sigma'>0$. On a compact $z$ interval the powers of $z$ cost
at most $\exp(C\sqrt{1+\lambda})$ by \eqref{through:budget}.
Choose $\ve,c$ sufficiently small compared with $\min I-s$
in the chosen variable and $c<\sigma'$. The remaining exponential
decay sums over spins, degrees and orders, since there are
$O((1+N)^2)$ orders per unit interval in one component. Summing
the at most $(N+1)^2$ components proves \eqref{through:bound}.
The same margins work on a small complex neighborhood after
shrinking $c$. Cauchy's formula applied term by term there gives
the derivative assertion.

For the late family take $s=1/2$ in the $z$ variable. All constants
in \eqref{through:coefficients} are independent of $D$ by the
record-dependent choice of centers in the vertical estimate.
To return to powers of $T$, expand $(T-A_D)^j$ and take absolute
values before combining like terms. The powers cost at most
$(|T|+A_D)^j$. For real $z=T-A_D\ge2$,
\[
 \log(1+T+A_D)\le\log(1+2A_D)+\log(1+z).
\]
Multiplying by $j\le C\sqrt{1+\lambda}\le C'\sqrt\lambda$,
the first term costs at most
$\lambda/8+C\log^2(1+2A_D)$ by Young's inequality. The second
costs at most $z\lambda/8+C$ since $\log^2(1+z)/z$ is bounded
on this ray. These costs fit within $(z-s)\lambda$ with fixed
positive slack, also on a sufficiently small complex neighborhood
of the ray. The same bound applies separately to each of the
$j+1$ binomial terms. Taking the supremum for each term thus costs
at most another factor $j+1$, absorbed by the remaining exponential
decay. This proves the asserted estimate for the original
powers and completes the proof of Theorem~\ref{through:sum}.

Finally, group a common measure of records by $N$. For $D$ with
$\beta D>C$ the resulting majorant is summable by the Gaussian
tail. At each order only finitely many counts can contribute by
Lemma~\ref{through:multiplicity}. For general terminal tests the
equations can import the characters of smaller rims through a
deletion. The bound on the sum of multiplicities in
\eqref{through:budget} used a single fixed rim size. Without it
the interpolation segment can be longer, and the vertical
continuation of Section~\ref{sec:vertical} alone gives no such
absolute sum for general marked observables.
\section{Sharp truncation as the cylinders lengthen}\label{sec:sharpness}

A smooth window can include many orders above its plateau. How much
does one lose by stopping at a specified order? For a cylinder of
length $\tau$, one can stop at $\lfloor e^{p\tau}\rfloor$ for any
$0<p<1/6$, with an error exponentially small in that cutoff. We use
the spacing in Section~\ref{sec:arithmetic} to measure the cost of
isolating a single coefficient. The cost can grow faster than
exponentially in the order. At the end of the section we give an
abstract example that realizes this growth scale.

\subsection{Two norms and the estimates}

Write $F$ for either of the following functions, using $\tau_i$ for
the depth in the $i$th variable and $\theta_i$ for its twist.
\begin{itemize}[leftmargin=*]
\item For the graph of \cite[Theorem~1.1]{Sewing}, take the intrinsic
density of a fixed exact partition without singletons in critical
triangular site percolation. The graph is finite and may include
loops, cycles, parallel edges and disconnected components. The
closed unit end disks in the normalization are disjoint with
extended charts, and the framed marks have separate disks away
from them. Here $\exp(-\tau_i+\ii\theta_i)$ is the physical sewing
parameter and $\|\cdot\|$ is absolute value.
\item For $k\ge1$ circles, take $F(\tau,\theta)=S(\tau)R(\theta)$
in the simultaneous realization of \cite[Theorem~3.1]{Hidden},
with all shared counts. Here $\tau,\theta$ are the additional
depths and twists of the translated matrix, with the positive
offsets of the caps kept in the states. We take $\|\cdot\|$ to be
the trace norm on this Hilbert space.
\end{itemize}
In both cases the mesh limit precedes variation of the parameters.
We use the sign convention $S(t)=e^{-tH}$ for a single radial
generator $H$.

In one variable write $C_{\lambda,s,j}$ for the coefficient of
$e^{-\lambda\tau+\ii s\theta}\tau^j$, suppressing the index of the
variable. The other variables can remain present in this coefficient.
For operators, on a joint block with the specified order and spin
in this variable, the coefficient acts by $(-N_i)^j/j!$ times
the propagation in the other variables, where the radial generator
is $\lambda I+N_i$. It vanishes on the other blocks. We will obtain
this operator in trace norm even when it has infinite rank.
For a full joint label the formula becomes
\begin{equation}\label{sharpness:joint}
 C_{\bm\lambda,\bm s,\bm j}
 =\left[\prod_i\frac{(-N_i)^{j_i}}{j_i!}\right]
                  \Pi_{\bm\lambda,\bm s},
\end{equation}
where $\Pi$ is the joint projection. The sign comes from using
positive depth for the polynomial variable.

Define the sharp truncation in one variable by
\[
 T_L F(\tau,\theta)=
 \sum_{\lambda\le L}\sum_{s,j}
      C_{\lambda,s,j}\,e^{-\lambda\tau+\ii s\theta}\tau^j .
\]
All spins and degrees at the endpoint are kept. Denote the operation
in variable $i$ by $T^{(i)}_L$.

\begin{theorem}[Sharp remainders]\label{sharpness:theorem}
Fix $d>0$. Uniformly for $\tau_i\ge d$ and real twists, for every
$\ve>0$ and every integer $L\ge2$ one has
\begin{align}
 \|C_{\lambda,s,j}\|
   &\le C_\ve\exp\big((6+\ve)\lambda\log(2+\lambda)\big),
                                           \label{sharpness:coeff}\\
 \|(I-T_L)F(\tau,\theta)\|
   &\le C_\ve\exp\big((6+\ve)L\log L-L\tau\big).
                                           \label{sharpness:rest}
\end{align}
The constants may depend on the fixed graph data or realization
and on $d$. In any subset of the variables the coefficient bound
holds with the product of the corresponding exponential factors.
In particular it bounds the trace norm of $\Pi_{\bm\lambda,\bm s}$
by taking all $j_i=0$ in \eqref{sharpness:joint}. For any nonempty
subset $I_0$ and independent integers $L_i\ge2$,
\begin{equation}\label{sharpness:mixed}
 \left\|\prod_{i\in I_0}(I-T^{(i)}_{L_i})F\right\|
 \le C_\ve\prod_{i\in I_0}
       \exp\big((6+\ve)L_i\log L_i-L_i\tau_i\big).
\end{equation}
Consequently, for $0<p<1/6$ and $L_i=\lfloor e^{p\tau_i}\rfloor$,
\begin{equation}\label{sharpness:rect}
 \left\|F-\prod_{i\in I_0}T^{(i)}_{L_i}F\right\|
 \le C\sum_{i\in I_0}\exp(-c e^{p\tau_i})
\end{equation}
as the indicated depths tend to infinity independently.
\end{theorem}

\subsection{The domain used for extraction}

The factor $6$ in the estimate comes from two costs on a contour
whose real part grows logarithmically with its height. We specify the
domain because restricting to a power of the height too early would
change the estimate. In the original depth variable put
\begin{align*}
 Y(z)&=2+|\Im z|,\qquad w(z)=\exp(C_*\log^2 Y(z)),\\
 \Omega_d&=\{z:\operatorname{dist}(z,[d,\infty))<\eta\}
             \ \cup\ \{z:\Re z>A+2\log Y(z)\}.
\end{align*}
For positive constants $A,C_*,\eta,\sigma$ chosen for the data,
$F$ extends holomorphically to the product of these domains and
$|\Im\theta_i|<\sigma$ in every twist. For a function of the
variables indexed by $J$ use the norm
\begin{equation}\label{sharpness:norm}
 \|f\|_{*,J}=
 \sup_{\substack{z_i\in\Omega_d,\ |\Im\theta_i|<\sigma\\ i\in J}}
 \frac{\|f(\bm z,\bm\theta)\|}{\prod_{i\in J} w(z_i)} .
\end{equation}
When $J$ is empty this is the original norm. The full norm of
$F$ is finite.

Indeed, for graph densities the proof in \cite[\S7.4]{Sewing}
bounds each long edge, before the restriction to a smaller region,
by a constant times
\[
 \sum_{k\ge0}\exp\big(-k^2+(k/2+1)\log Y(z)\big)
      \le C\exp(C_*\log^2Y(z))
\]
on precisely the logarithmic region, up to a fixed translation.
The bounds multiply for every choice of long and compact edges.
Take the compact intervals beyond the threshold at height zero
with slack, then take their thin neighborhoods. The overlap is
connected since reducing $|\Im z|$ preserves both regions and the
real overlap is an interval. Thus the same normal limit and
uniqueness argument retains the full logarithmic region.

For operators, the transition estimates of
\cite[\S\S9.4--9.5]{Sewing} and the proof in \cite[\S3.2]{Hidden}
give this same region and weight for the varying rim with the
others present. In that proof, separation places every finite
list of evaluations of a unit matrix element in the restriction
of a compact convex balanced family of holomorphic functions
with the stated envelope. Compactness for local uniform convergence
then gives a single extension on the whole logarithmic region.
Cauchy estimates on these matrix elements give holomorphy in
operator norm. The fixed translations change only $A$.
The two fixed Hilbert--Schmidt factors of
\cite[\S3.3]{Hidden} give the bound in trace norm for
$S((d/k)\id+(z_i-d)e_i)R(\theta_i e_i)$, with $\id$ the vector
of ones and $e_i$ a coordinate vector. Multiplying over $i$ and
using $\|AB\|_1\le\|A\|_1\|B\|_1$ gives \eqref{sharpness:norm}
for the full propagator. We can shrink the tube and twist strip
uniformly over the finitely many factors.

\subsection{Isolating an order and a polynomial degree}

We recall the random intervals of \cite[\S\S3--4]{Products}
and the contour method of \cite[\S\S13.2, 13.4]{Sphere}, in the
form of \cite[\S7.1]{Disk} and \cite[\S8.1]{Sewing}.
Let $V_0$ be a sum of independent uniforms on $[0,a_k]$,
where $a_k$ is proportional to $1/(k\log^2(k+1))$ for $k\ge1$
and $\sum_k a_k=1$. Take independent $U,V_1,V_2,\ldots$ with
the laws of $V_0-2$ for $U$ and $1+V_0$ for each $V_i$, $i\ge1$.
Put
\[
 \varphi_n(r)=\mathbb P\{U\le r\le U+V_1+\cdots+V_n\},
 \qquad K_n(z)=\int_{\R}e^{rz}\varphi_n(r)\,\dd r .
\]
The interval lies in $[-2,2n-1]$ and contains $[0,n-2]$ for
$n\ge2$. Writing $G(z)=\mathbb E e^{zU}$ and
$B_0(z)=\mathbb E e^{zV_1}$ gives
$K_n(z)=G(z)(B_0(z)^n-1)/z$. For $0<\alpha<1$ and $x=\Re z$,
\begin{equation}\label{sharpness:decay}
 \begin{aligned}
 |G(z)|&\le C_\alpha\exp(\max(-x,-2x)-c_\alpha |z|^\alpha),\\
 |B_0(z)|&\le C_\alpha\exp(x+\max(x,0)-c_\alpha |z|^\alpha).
 \end{aligned}
\end{equation}
In fact each uniform contributes at most
$e^{a_k\max(x,0)}\min(1,2/(a_k|z|))$. For large $|z|$ the first
$\lfloor |z|^\alpha\rfloor$ minima are at most $1/2$.
Fourier inversion gives smoothness of $\varphi_n$.

Fix a candidate order $\lambda$ from Section~\ref{sec:arithmetic}.
Distinct orders through $\lambda+1$ are separated by at least
$c/(2+\lambda)^2$. We may therefore take
$\delta=c_0(1+\lambda)^{-2}$ with $c_0>0$ small enough that
$[\lambda-3\delta,\lambda+6\delta]$ contains no other order.
Define
\begin{align*}
 \psi(r)&=\varphi_4(1+(r-\lambda)/\delta),\\
 B(z)&=\int_\R e^{rz}\psi(r)\,\dd r
        =\delta e^{(\lambda-\delta)z}K_4(\delta z),\\
 \mathcal B_j(z)&=\frac{e^{\lambda z}}{j!}(-\partial_z)^j
                                  [e^{-\lambda z}B(z)] .
\end{align*}
The $\mathcal B_j$ are the transforms of
$\psi_j(r)=\psi(r)(\lambda-r)^j/j!$. The chosen interval contains
the support of $\psi_j$, and $\psi$ is one near $\lambda$.
Thus for every candidate $\rho$ and $k\ge0$,
\[
 \left.(-\partial_r)^k\psi_j(r)\right|_{r=\rho}
       =\mathbf 1_{\rho=\lambda}\mathbf 1_{k=j}.
\]
This also treats order zero, since the multiplier is defined on
both sides of the origin.

For $x=\Re z\ge2$, uniformly in $j$,
\begin{equation}\label{sharpness:kernel}
 |\mathcal B_j(z)|\le C_\alpha\delta
       \exp\big((\lambda+6\delta)x-c_\alpha(\delta|z|)^\alpha\big).
\end{equation}
Indeed \eqref{sharpness:decay} gives this bound for $B$ for $x\ge1$,
using boundedness of $K_4$ on the unit disk when $\delta|z|\le1$.
On the unit circle about $z$ apply this estimate to
$e^{-\lambda z}B(z)$ with the argument varied on the circle.
Cauchy's inequality cancels $j!$, and the remaining real growth
on the circle costs only $e^{6\delta}$.

Take the upward contour $\Gamma_0$ given by
$\Re z=A'+2\log Y(z)$ with $A'>\max(A,2)$. We claim
\begin{equation}\label{sharpness:extract}
 C_{\lambda,s,j}=\int_0^{2\pi}e^{-\ii s\theta}
 \left(\frac{1}{2\pi\ii}\int_{\Gamma_0}
         F(z,\theta)\mathcal B_j(z)\,\dd z\right)
                                      \frac{\dd\theta}{2\pi}.
\end{equation}
The integrals converge in the indicated norm by
\eqref{sharpness:norm} and \eqref{sharpness:kernel}.

For graph scalars, first sew all other edges at fixed real
parameters. The end disks of the remaining edge are intact.
The real expansion through arbitrary strict cutoffs is then
\cite[Theorem~1.3 and \S4.2]{Surface}. We use physical orders and
spins, after the conversion of \cite[\S8.3]{Sewing}.
For clarity we give the contour displacement of
\cite[proof of Proposition~7.1]{Disk} for the present multiplier.
Choose $0<b<\gamma<\alpha$ and put
\[
 Z(w)=A_1+w+D(1+w)^b,\qquad \Re w\ge0,
\]
with the principal power. Choose $D>0$, then $A_1$ large enough
that $Z(\ii\R)$ lies to the right of $\Gamma_0$. This is possible
since $\Re(1+w)^b\ge\cos(\pi b/2)|1+w|^b$. The curves
$Z(H+\ii\R)$, $H\ge0$, are upward graphs since $\Re Z'\ge1$,
and move right at fixed height with speed $|Z'|^2/\Re Z'$.
On moving first to $Z(\ii\R)$, the horizontal segments contribute
zero in the limit by \eqref{sharpness:kernel}, since their real
parts are $O(1+|\Im z|^b)$.

Subtract the real expansion through a strict cutoff
$P>\lambda+6\delta$ and denote its remainder by $R_P$.
In the closed right half-plane,
\[
 |R_P(Z(w))|\le C_P\exp\big(-P\Re Z(w)+C_P(1+|w|)^\gamma\big).
\]
To see this, apply the maximum principle in the two quadrants to
$R_P(Z(w))\exp(PZ(w)-(1+w)^\gamma)$. The real boundary uses
the remainder estimate, and on the imaginary boundary the
undamped logarithmic growth is $O_P(1+|w|^b+\log^2(2+|w|))$
by the reality of the orders. Interior growth is at most
exponential in $|w|$, so one may first damp by
$\exp(-\epsilon e^{\mp3\pi\ii/8}w^{3/2})$ in the upper and lower
quadrants respectively and send $\epsilon\downarrow0$.
Moving the remainder integral to $Z(H+\ii\R)$ and sending
$H\to\infty$ now gives zero. Indeed $|Z(w)|$ is comparable to
$|w|$ at infinity, $\gamma<\alpha$ absorbs the growth in the
remainder, and $P>\lambda+6\delta$ absorbs the real exponential.
The same bounds dispose of the connecting segments for each
fixed $H$.

For the finite sum move back to the vertical line $\Re z=2$,
using \eqref{sharpness:kernel} and $b<\alpha$. Fourier inversion
sends $z^k e^{-\rho z}$ to $(-\partial_r)^k\psi_j(\rho)$.
The final twist integral selects the spin, proving
\eqref{sharpness:extract}. For successive scalar extractions
one uses the real expansions of partial coefficients on the
product of sufficiently large real depths
\cite[\S4.3]{Surface}, \cite[\S\S8.3--8.4]{Sewing}.
For any subset of retained edges, sew the others first and apply
Section~\ref{sec:arithmetic} to this smaller graph. This gives the
same support bounds for the partial extraction.
The integral of each new coefficient extends holomorphically in
the remaining variables by product domination. Uniqueness from
the real product identifies these extensions in any order.

In the operator case restriction to a fixed joint block commutes
with the trace-norm integral. There the expansion is a finite
exponential polynomial, and the vertical-line calculation applies
directly. The blocks span densely by \cite[Theorem~3.1]{Hidden}.
This proves the asserted characterization in one variable and,
on repeating the integrals, \eqref{sharpness:joint}. In particular
the integration in the actual depths removes any need to invert
a translation of the polynomial coefficients.

\subsection{Cost of extraction and comparison with the sharp sum}

\begin{proof}[Proof of Theorem~\ref{sharpness:theorem}]
Use $M$ for the norm \eqref{sharpness:norm} on the variables still
present. All estimates below are linear in $M$. We take the output
norm with the remaining weights, so the bounds also apply when
those variables are complex.

On $\Gamma_0$ the arc length element is at most $C|\dd Y|$
on each half of the contour. By \eqref{sharpness:kernel}
the cost of \eqref{sharpness:extract} is at most
\[
 M e^{O(1+\lambda)}
 \int_2^\infty Y^{2\lambda+12\delta}
       \exp\big(C_*\log^2Y-c_\alpha(\delta Y)^\alpha\big)\,\dd Y .
\]
Here we used $\delta\le1$ and adjusted constants for bounded
$Y$. If $\delta Y\le1$, use $\log Y\le\log(1/\delta)$ directly.
For $\delta Y>1$ write $\log Y=\log(\delta Y)+\log(1/\delta)$
and absorb $2C_*\log^2(\delta Y)$ in half the decay, up to a
constant. The total extra factor is at most
$\exp(O_\alpha(1+\log^2(1/\delta)))$.
For $q=2\lambda+12\delta$, substitute $v=\delta Y$ and bound
the remaining integral by
\[
 \delta^{-(q+1)}\int_0^\infty v^q e^{-c'_\alpha v^\alpha}\,\dd v
 =\delta^{-(q+1)}
   \frac{\Gamma((q+1)/\alpha)}
        {\alpha(c'_\alpha)^{(q+1)/\alpha}} .
\]
The logarithm of the dilation factor is
$4\lambda\log(2+\lambda)+O(1+\lambda)$, since the isolating
interval has width of order $(1+\lambda)^{-2}$.
By Stirling's bound the remaining factor costs
$(2/\alpha)\lambda\log(2+\lambda)+O_\alpha(1+\lambda)$
on the logarithmic scale. Taking $\alpha$ sufficiently close to
one proves \eqref{sharpness:coeff}. Iteration proves its product
version by the absolute convergence of the integrals in distinct
variables.

For the remainder set
\[
 a=6+\ve/4,\qquad h=6+\ve/2,\qquad A_\ve=6+\ve .
\]
Use \eqref{sharpness:coeff} with exponent $a$. There are
polynomially many terms through $L$ by the spacing, spin and
degree bounds of Section~\ref{sec:arithmetic}. For
$d\le\tau\le h\log L$, convexity on $0\le\lambda\le L$ gives
\[
 \begin{aligned}
 a\lambda\log(2+\lambda)-\lambda\tau
 &\le\max\{0,aL\log(2+L)-L\tau\}\\
 &\le L(h\log L-\tau)+O(L).
 \end{aligned}
\]
The powers of depth cost at most
$\exp(C\sqrt L\log(2+\tau))$. The slack $A_\ve-h$ absorbs this
cost, the term count and the $O(L)$ in the exponent. The bound
for $F$ itself follows by real evaluation in \eqref{sharpness:norm}.
This proves \eqref{sharpness:rest} in this range.

At larger $\tau$ it is important that the exponents of all
discarded terms exceed $L$. To see them in a finite sum,
use the contour operation of \cite[\S8.1]{Sewing} before its
Taylor extrapolation. In physical depth it is
\[
 Q_n F(\tau,\theta)=\frac{1}{2\pi\ii}
   \int_{Z(\ii\R)} F(z,\theta)K_n(z-\tau)\,\dd z .
\]
Choose $Z$ as above so $Z(\ii\R)-d$ is a contour for the
translated variable in a power region contained in $\Omega_d-d$.
By \cite[(8.6)]{Sewing}, for $\tau-d$ sufficiently large,
\begin{equation}\label{sharpness:window}
 \|Q_n F-F\|\le CM\exp\big(Cn-(n-2)(\tau-d)\big)
\end{equation}
in the norm with the remaining weights. Only the analytic bound
is needed, so we can apply the scalar estimate to every functional
of norm at most one on trace class, as in \cite[\S3.4]{Hidden}.

The exact finite sum for this contour is
\begin{equation}\label{sharpness:jets}
 Q_n F(\tau,\theta)=
 \sum_{\lambda\le2n}\sum_{s,j}C_{\lambda,s,j}e^{\ii s\theta}
    (-\partial_\lambda)^j[e^{-\lambda\tau}\varphi_n(\lambda)] .
\end{equation}
For the graph scalar this follows from \cite[\S\S8.3--8.4]{Sewing},
or by the same displacement as for \eqref{sharpness:extract}
with a strict cutoff above $2n$. Translation by $d$ gives the
product rule on $e^{-d\lambda}e^{-(\tau-d)\lambda}\varphi_n(\lambda)$,
retaining all the derivatives of the window. For operators, restrict
to the dense block span as in \cite[\S3.4]{Hidden} and use
\eqref{sharpness:extract}. The identity extends to complex values of
the other variables by uniqueness, since the integrals and the
finite sum are holomorphic in them.

Take $n=L+3$. For large $L$ and $\tau\ge h\log L$,
\eqref{sharpness:window} suffices for $F-Q_n F$, since
$n-2=L+1$. The plateau of $\varphi_n$ leaves exactly the desired
terms at orders $\lambda\le L$. For the terms above $L$ we use
\begin{equation}\label{sharpness:deriv}
 \sup_{n\ge2}\|\varphi_n^{(r)}\|_\infty
          \le \exp(C(r+1)\log(r+2))\qquad(r\ge0).
\end{equation}
For $r=0$ use $0\le\varphi_n\le1$. Its first derivative is the
density of $U$ minus that of $U+V_1+\cdots+V_n$. Both Fourier
transforms are bounded by $C\exp(-c|y|^{1/2})$ by
\eqref{sharpness:decay}, since the added characteristic functions
have modulus at most one. Inverting with the factor $|y|^{r-1}$
costs at most $C c^{-2r}\Gamma(2r)$ for $r\ge1$, as required.

Using $j\le C\sqrt L$ for $L<\lambda\le2n$, the product rule,
\eqref{sharpness:coeff} and \eqref{sharpness:deriv} bound each
remaining term by
\[
 CM\exp\big(a\lambda\log L+O(L)
                +C\sqrt L\log(2+\tau)-\lambda\tau\big).
\]
Here $\lambda\log(2+\lambda)\le\lambda\log L+O(L)$, and the
binomial sum and derivative costs are $\exp(O(\sqrt L\log L))$.
Since $L$ is an integer and the denominator of $\lambda$ is at
most $CL$, we have $\Delta=\lambda-L\ge c/L$.
Consequently, for $\tau\ge h\log L$,
\[
 C\sqrt L\log(2+\tau)-\Delta(\tau-h\log L)
       \le C'\sqrt L\log L .
\]
Indeed the maximum is at the endpoint or at
$2+\tau=C\sqrt L/\Delta\le C'L^{3/2}$. Writing
$a\lambda\log L-\lambda\tau$ as
\[
 aL\log L-L\tau-(h-a)\Delta\log L-\Delta(\tau-h\log L)
\]
gives \eqref{sharpness:rest} on summing the polynomially many
terms and absorbing the extra costs in $A_\ve-a$. For each of
the finitely many small $L$ use a fixed $n>L+2$ in
\eqref{sharpness:window} at large depth. In the remaining finite
sum each $\lambda>L$ has a positive gap, which absorbs its
polynomial. On the bounded interval left over, enlarge the constant.

Finally, integrals in different variables commute by
\eqref{sharpness:norm} and the decay of their kernels. Applying a
real evaluation or a coefficient integral in another variable
therefore preserves \eqref{sharpness:jets}, with the same operation
applied to its coefficients. These properties pass by linearity to
a difference $I-T^{(i)}_{L_i}$. Thus the proof just given applies
again with $M$ replaced by the bound already obtained in the norm
of the remaining variables. Induction gives \eqref{sharpness:mixed}.
Choose $\ve$ with $(6+\ve)p<1$. Each error factor at
$L_i=\lfloor e^{p\tau_i}\rfloor$ is then at most
$\exp(-c e^{p\tau_i})$ for large $\tau_i$. Expanding the product
of $T^{(i)}_{L_i}=I-(I-T^{(i)}_{L_i})$ gives
\eqref{sharpness:rect}.
\end{proof}

\subsection{An abstract obstruction at fixed depth}

The estimate \eqref{sharpness:coeff} permits growth on the scale
$\exp(c\lambda\log\lambda)$. In the following example, many
admissible grades lie within an interval of length two. Their
combined propagation is small even though individual projection
entries reach this scale.

\begin{proposition}\label{sharpness:example}
There is a strongly continuous contraction semigroup $S(t)$ on a
Hilbert space with a simple vacuum, a gap on its complement and
commuting unitary rotations $R(\theta)$. Its joint grades are
finite dimensional, span densely and have separating projections.
The radial generator is diagonalizable on their algebraic sum, with the
orders and spins allowed by Section~\ref{sec:arithmetic}.
This sum carries two commuting Virasoro actions of central charge
zero satisfying the zero-mode, shift and transpose rules of
\cite[\S5.1]{Hidden}.

For every $d>0$, $S(z)R(\theta)$ continues holomorphically in
trace norm with a uniform bound on $\Omega_d$ and a small twist
strip. The smooth windows of \cite[(7.8)]{Disk} recover the
propagator in trace norm uniformly for $t\ge d$ and real twists.
Nevertheless, at a sequence of spin-zero orders tending to infinity,
\begin{equation}\label{sharpness:lower}
 \|\Pi_{\lambda,0}\|_{\rm op}\ge \exp(c\lambda\log\lambda).
\end{equation}
For a fixed pair of probes the individual radial terms fail to
tend to zero at every fixed finite $t>0$, even after applying a
fixed positive shift to both probes.
\end{proposition}

\begin{proof}
We first find many admissible spin-zero grades in a short
interval. For $n=2^q$, $q\ge2$, write $R=n^2$ in this construction.
For every positive odd integer $s<R/4$ put
\[
 \mu_s=\frac{R-1}{12}+\frac{3s^2}{R},
 \qquad h_s=\frac{\mu_s+s}{2},\qquad
 h'_s=\frac{\mu_s-s}{2}.
\]
Use the algebraic direct sum over these choices of the tensor
products of the two charge-zero Verma modules of highest weights
$h_s,h'_s$. In each factor induce from a vector killed by the
positive modes, on which the zero mode acts by the given weight.
By the Poincar\'e--Birkhoff--Witt theorem, ordered monomials in
the negative modes form a basis, also at singular weights since
we take the full modules. For levels $a,b\ge0$ the dimension is
$p(a)p(b)$ with $p$ the partition function on integers. The order
and spin are $\mu_s+a+b$ and $s+a-b$. Include the product at
weights $5/96,5/96$ and a separate one-dimensional vacuum with
trivial actions. All these labels are on the list, and only
finitely many vectors of the chosen basis lie below each fixed
order, since $\mu_s\ge(R-1)/12$.

For spin zero take $b=a+s$. There is exactly one integer $a\ge0$
with $\lambda_s=\mu_s+s+2a\in[R,R+2)$, since $\mu_s+s<R$.
Select one basis vector there for each $s$. These $M=R/8$ orders
are distinct. Equality for $s,s'$ would give
$s^2\equiv(s')^2\pmod R$ since $3$ is invertible modulo $R$.
For distinct odd $s,s'$ one of $s-s',s+s'$ has exactly one
factor of two, and both are nonzero of absolute value less than
$R/2$. Their product cannot be divisible by the power of two $R$.

\paragraph{Hilbert space and transpose.}
Use a coordinate copy of the basis, with its vectors orthonormal.
On the $M$ selected coordinates, in any enumeration, change the
radial generator to
\[
 A_R=\operatorname{diag}(\lambda_1,\ldots,\lambda_M)
          -(R/2)U,\qquad U_{j,j+1}=1
\]
with all other entries of $U$ zero. The distinct diagonal values
give a similarity from the diagonal generator to $A_R$. Transport
both actions by this same similarity and leave the other
coordinates unchanged. The similarity is defined on the algebraic
sum, and preserves spin since all selected coordinates have spin
zero. Rotations still act diagonally.

Adjoin the restricted dual of the nonvacuum sum with the dual
coordinate basis orthonormal. On it let each mode $L_m$ act by
the matrix transpose of $L_{-m}$, and likewise for $\bL_m$.
Each change of coordinates involves only a finite group, and a
mode takes a fixed grade to a single shifted grade, with only one
possible source grade for each target. Finiteness of the grades
therefore makes the transposes well defined on finite support.
Reversal under transpose gives
$[L_{-m}^{\mathsf T},L_{-n}^{\mathsf T}]
   =[L_{-n},L_{-m}]^{\mathsf T}
   =(m-n)L_{-m-n}^{\mathsf T}$.
The two actions still commute. The sum and difference of their
zero modes give the radial and spin generators, so the two modes
of index $m$ shift $(\lambda,s)$ by $(-m,-m)$ and $(-m,m)$,
respectively.

Pair the two copies by evaluation in both orders, using zero on
each copy separately, and take the vacuum orthogonal to both with
square one. The resulting symmetric bilinear form $B$ is
continuous and separating on the Hilbert completion. It pairs
the two copies perfectly on each grade and transposes opposite
modes of the same chirality. The dual matrices on the selected
groups are $A_R^{\mathsf T}$. Every finite coordinate group is
spanned by its eigenvectors, hence the joint grades span densely.
The grade projections are bounded individually, since a fixed
grade occurs in only finitely many groups. They separate by
restriction to each group.

\paragraph{Propagation.}
Use $e^{-zA_R}$ on a selected group, its transpose on the dual,
and diagonal propagation elsewhere. For $x=\Re z\ge0$ the
iterated integral expansion about the diagonal yields
\begin{equation}\label{sharpness:tri}
 \|e^{-z A_R}\|_{\rm op}
    \le e^{-Rx}\sum_{k=0}^{M-1}\frac{(R|z|/2)^k}{k!}.
\end{equation}
The diagonal pieces together give $e^{-Rx}$ as an upper bound,
the ordered simplex has volume $1/k!$, and $M$ shifts give zero
even with diagonal factors between them. For real $z=t>0$ this
is at most $e^{-Rt/2}$, giving contraction and a gap off the
vacuum together with the diagonal entries. Strong continuity
at zero follows by density and contraction. For $|\Im z|\le x$
the bound is at most $\exp(-(1-1/\sqrt2)Rx)$.
In the region $x>A+2\log(2+|\Im z|)$ with $A$ large we have
$\log(1+|z|)\le x$. The sum in \eqref{sharpness:tri} is at most
$e^{R/2}(1+|z|)^M$. Since $M=R/8$, the exponent including the
prefactor is at most $-Rx+R/2+Mx\le-Rx/2$.

On a sufficiently small tube about $[d,\infty)$ and on this
logarithmic region the group bounds are summable even after
multiplication by $2M$ for trace norm. All these coordinates have
spin zero. For the diagonal entries use $|s|\le\lambda+1/12$ to
allow a small twist strip, leaving a positive depth $d'$ in the
decay. Their trace norm is bounded by a constant times
\[
 \left(1+\sum_R R e^{-d'(R-1)/12}\right)
 \prod_{\ell\ge1}(1-e^{-d'\ell})^{-2}.
\]
The product counts the ordered negative monomials in both factors.
Normal convergence proves trace-norm holomorphy and boundedness.

For every strict order cutoff $P>0$ the real expansion holds in
trace norm with error $O_P(e^{-Pt})$. Indeed, the groups with
$R>2P+2$ give a smaller tail by \eqref{sharpness:tri}, and the
remaining groups are finite in number and diagonalizable. For
the diagonal terms use trace summability at a fixed positive
time and the gap above $P$. Translate by $d$, restrict the
logarithmic region to a power region as in
\cite[Proposition~7.1]{Disk}, and apply that proposition to each
unit functional on trace class. All the continuation bounds are
uniform, also in real twist. Taking the dual supremum gives
smooth summation in trace norm at $d$. Multiplying by $S(t-d)$
gives uniform convergence for $t\ge d$.

\paragraph{One fixed matrix entry.}
The $(1,M)$ entry of $(wI-A_R)^{-1}$ is
\[
 \frac{(-R/2)^{M-1}}{\prod_{j=1}^M(w-\lambda_j)} .
\]
At each pole the absolute residue is at least $(R/4)^{M-1}$
because every difference of two orders has modulus less than two.
This residue is the corresponding projection entry. Other
occurrences of the same grade elsewhere leave that entry unchanged.
Since $M=R/8$ and $\lambda_j\in[R,R+2)$, this proves
\eqref{sharpness:lower}.

Take $v$ with coordinate $R^{-1}$ on the last vector of each
selected group, and $u$ with coordinate $R^{-1}$ on the first
dual vector of each corresponding group, zero elsewhere. Both
are square summable. The intervals $[R,R+2)$ are disjoint for the
different $R$, so for each selected pole
\[
 |B(u,\Pi_{\lambda,0}v)|\ge R^{-2}(R/4)^{M-1}.
\]
Even after multiplication by $e^{-t\lambda}$ this diverges along
the selected groups for any finite $t>0$. Yet $B(u,S(t)v)$
is bounded by $\|u\|\|v\|$ and nonnegative, since the iterated
integrals in \eqref{sharpness:tri} have positive shift factors
at real positive times. Replacing both $u,v$ by their images
under $S(d)$ inserts just $e^{-2d\lambda}$ in each coefficient
by transposition, leaving the divergence unchanged.
\end{proof}

Finite tensor powers give the same example for independent shifts
and rotations by using the vacuum in every other factor. The
construction tests the algebraic and analytic hypotheses above.
It supplies no realization by percolation, no geometric formula
for the modes and no consistency between different cuts. Thus the
upper and lower bounds agree in the scale $\lambda\log\lambda$
of their logarithms, with different constants. These arguments
leave absolute convergence at fixed positive depth for unrestricted
physical amplitudes undecided.
\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.


\begin{thebibliography}{99}
\bibitem{Aiz}
M. Aizenman.
On the number of incipient spanning clusters.
\emph{Nucl. Phys. B} \textbf{485} (1997), 551--582.
\arxiv{cond-mat/9609240v4}.

\bibitem{Disk}
Y. R. Pei.
\emph{Disk states and radial convergence for percolation on Riemann surfaces}.
Version~1. Zenodo, 2026. \DOI{10.5281/zenodo.25772370}.

\bibitem{DoyonCardy}
B.~Doyon and J.~Cardy.
Calogero--Sutherland eigenfunctions with mixed boundary conditions
and conformal field theory correlators.
\arxiv{hep-th/0611054v2} (2007).

\bibitem{Gand}
A. Gandolfi.
\emph{Towards a conformal field theory of critical percolation. V. Planar states and conformal reconstruction}.
\href{https://hexagonmath.org/2612.04259v1}{Hexagon 2612.04259v1}, 2026.

\bibitem{HeSaleur}
Y.~He and H.~Saleur.
A note on the identity module in \(c=0\) CFTs.
\arxiv{2109.05050v3} (2022).

\bibitem{Hidden}
Y. R. Pei.
\emph{Conformal symmetry and states invisible to disks in critical percolation}.
Version~1. Zenodo, 2026. \DOI{10.5281/zenodo.25772893}.

\bibitem{JS}
J. L. Jacobsen, H. Saleur.
\emph{Bootstrap approach to geometrical four-point functions in the two-dimensional critical \(Q\)-state Potts model: A study of the \(s\)-channel spectra}.
J. High Energy Phys. \textbf{01} (2019), 084.
\href{https://doi.org/10.1007/JHEP01(2019)084}{doi:10.1007/JHEP01(2019)084}.
\href{https://arxiv.org/abs/1809.02191v2}{arXiv:1809.02191v2}.

\bibitem{KS}
M.~Khristoforov and S.~Smirnov.
Percolation and $O(1)$ loop model.
\arxiv{2111.15612v1} (2021).

\bibitem{Macdonald}
I.~G. Macdonald.
\emph{Symmetric Functions and Hall Polynomials}.
Second edition. Oxford University Press, 1995.
\DOI{10.1093/oso/9780198534891.001.0001}.

\bibitem{OAVoronoi}
OpenAI.
\href{https://github.com/openai/math/blob/main/preprints/A-Pivotal-Amplitude-for-Voronoi-Percolation-from-Cardys-Formula-October-5-2026/voronoi-pivotal-amplitude.pdf}{\emph{A pivotal amplitude for Voronoi percolation from Cardy's formula}}.
Preprint, 5 October 2026.

\bibitem{Perc}
Y.~R. Pei.
\emph{The logarithmic stress partner of critical square-bond percolation}.
Version~4. Zenodo, 2026. \DOI{10.5281/zenodo.25603597}.

\bibitem{Products}
Y. R. Pei.
\emph{Convergent operator products for planar random-cluster connectivities}.
Version~3. Zenodo, 2026. \DOI{10.5281/zenodo.25593855}.

\bibitem{SXZ}
X. Sun, S. Xu and Z. Zhuang.
Annulus crossing formulae for critical planar percolation.
\arxiv{2410.04767v2}.

\bibitem{Sewing}
Y. R. Pei.
\emph{Radial expansions for critical percolation on graphs of Riemann surfaces}.
Version~1. Zenodo, 2026. \DOI{10.5281/zenodo.25772599}.

\bibitem{Sphere}
Y.~R. Pei.
\emph{The conformal field theory of critical random-cluster connectivities}.
Version~5. Zenodo, 2026. \DOI{10.5281/zenodo.25603596}.

\bibitem{Surface}
Y. R. Pei.
\emph{Critical percolation on Riemann surfaces and the effect of a thin handle}.
Version~1. Zenodo, 2026. \DOI{10.5281/zenodo.25772014}.

\bibitem{V}
R.~Vasseur, A.~M. Gainutdinov, J.~L. Jacobsen and H.~Saleur.
The puzzle of bulk conformal field theories at central charge \(c=0\).
\emph{Phys. Rev. Lett.} \textbf{108} (2012), 161602.
\arxiv{1110.1327v2}.

\bibitem{ZhanAnn}
D. Zhan.
\emph{Stochastic Loewner evolution in doubly connected domains}.
\arxiv{math/0310350v3}.
\end{thebibliography}
\end{document}